\documentclass[12pt,a4paper,english,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,amscd,mathtools}
\usepackage{booktabs,array,longtable,enumitem}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage[expansion=false]{microtype}
\allowdisplaybreaks[2]
\usepackage{needspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newtheorem*{maintheorem}{Theorem A}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Val}{Val}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}

\newcommand{\slm}{\mathfrak{sl}}
\newcommand{\Mat}{\operatorname{M}}
\newcommand{\UT}{\operatorname{UT}}

\title[Multilinear values in degrees four to six]{The L'vov--Kaplansky conjecture for multilinear polynomials of degrees four to six}
\author{Shengyong Pan}
\address{School of Mathematics and Statistics, Beijing Jiaotong University, Beijing, China}
\email{shypan@bjtu.edu.cn}
\date{}
\hypersetup{pdftitle={The L'vov-Kaplansky conjecture for multilinear polynomials of degrees four to six},pdfauthor={Shengyong Pan}}
\begin{document}
\begin{abstract}
Let $K$ be an algebraically closed field of characteristic zero.
We determine the images of ordinary multilinear polynomials of
 degrees four, five and six on matrix algebras. For $n\geq3$, a
nonidentity has image $\mathfrak{sl}_n(K)$ when its cyclic class is zero
and $M_n(K)$ otherwise. In these degrees the only nonzero identity
exception is the standard degree-six line on $M_3(K)$.
The proof starts with proper sextics and treats arbitrary sextics by
unit restrictions and local trace lifting. An image-preserving product
substitution then gives degrees four and five as consequences.
We also give cyclic and matrix lifting results applicable in arbitrary
degree. The finite calculations are given by explicit matrix-unit identities.
\end{abstract}
\maketitle

\tableofcontents

\section*{Introduction}
Let $K$ be an algebraically closed field of characteristic zero. For a
noncommutative polynomial $f$, write $\Val_n(f)$ for its set of values
on $M_n(K)$. The L'vov--Kaplansky conjecture asks whether this set is a
vector space whenever $f$ is multilinear. The question appears under
I.~V.~L'vov's name in \cite[Problem 1.98, p.~12]{Dniester1993}; a survey
of matrix polynomial images is \cite{Survey2020}.

For $2\times2$ matrices, Kanel--Belov, Malev and Rowen
\cite[Theorem 2]{KMR} proved the four possible images
$\{0\}$, $KI_2$, $\mathfrak{sl}_2(K)$ and $M_2(K)$.
The degree-three case was proved by Vitas \cite[Theorem B]{Vitas2026}.
In degree four, traceless containment for nonzero polynomials on
$M_n(K)$, $n\geq3$, was established by Buzinski and Winstanley
\cite{BuzinskiWinstanley2013}, with the correction in
\cite[Theorem 4.1]{FagundesCorrection2022}.
Tang's preprint \cite[Theorem 1.1]{Tang2026} gives a proof of
the degree-four conjecture under the same field assumptions. Its
quartic image classification agrees with the degree-four part of
Theorem A below. The methods share trace-pairing tests, scalar values
from clock-and-shift matrices, frozen-input linear maps, and cycle
and block constructions with exact minors. Tang's main route uses
traceful linear slices of codimension at most two to meet nonscalar conjugacy
classes \cite[Corollary 2.5]{Tang2026}, followed by quartic coefficient
reductions and transfer from sizes two and three. We first treat proper
sextics by studying local fibers and corrected trace terms at rank-one
square-zero values. Unit deletions give the ordinary sextic case, from
which degrees four and five follow by product substitution. The proof
of the proper-sextic theorem is independent of lower-degree image
classifications, including Tang's theorem.

Let $P_d$ be the ordinary multilinear component: every word contains
each of $x_1,\ldots,x_d$ once, with coefficients in $K$.
Let $\pi:P_d\to C_d$ identify words under cyclic rotation. Its
coordinates are the sums of coefficients in the cyclic orbits. Put
\[
 s_d(x_1,\ldots,x_d)=\sum_{\sigma\in S_d}\operatorname{sgn}(\sigma)
 x_{\sigma(1)}\cdots x_{\sigma(d)}.
\]
Our main result is the following.
\begin{maintheorem}\label{thm:main-intro}\label{thm:main}
Let $d\in\{4,5,6\}$, $f\in P_d$, and $n\geq3$. Define
\[
 I_{d,n}=\begin{cases}Ks_6,&(d,n)=(6,3),\\\{0\},&\text{otherwise}.\end{cases}
\]
Then
\[
 \Val_n(f)=
 \begin{cases}
 \{0\},&f\in I_{d,n},\\
 \mathfrak{sl}_n(K),&f\notin I_{d,n}\text{ and }\pi f=0,\\
 M_n(K),&\pi f\ne0.
 \end{cases}
\]
For $n=2$, the four image alternatives are determined by actual
identity, centrality and trace conditions, as specified in
Corollary~\ref{cor:small-sizes}.
\end{maintheorem}

Here the image is the set of single evaluations, not its linear span
or Zariski closure. In particular, dominance alone does not prove the
statement. We construct an open neighborhood of a nonzero rank-one
square-zero value and use conjugation and scalar multiplication to
recover every nonscalar target. Scalar targets in the traceful case
are obtained independently from a homogeneous matrix basis.

The paper is organized as follows. In Section~\ref{sec:preliminaries},
we fix notation and collect results on cyclic words, proper components
and local fibers. A polynomial is proper if every single unit deletion
annihilates it. The first two upper-triangular symbols divide the proper
sextics into a one-slot case, products of three commutators, and a mixed
two-slot case. Sections~\ref{sec:one-slot}--\ref{sec:proper-mixed} treat
these cases and prove Theorem~\ref{thm:proper-sextic-classification}.

In Section~\ref{sec:nonproper-complete}, we use this theorem and
image-preserving Lie substitutions to determine the values of proper
polynomials of lower degree. A maximal nonzero unit restriction of a
nonproper sextic is proper. Local trace lifting in the original inputs
then gives the ordinary sextic theorem. Replacing one input by a product
of fresh variables preserves the value set, so the degree-four and
degree-five classifications follow in Corollary~\ref{cor:degrees-four-five}.
This product substitution is distinct from the Lie substitutions used
for proper polynomials.

In Section~\ref{sec:short-tools}, we prove further lifting results
applicable in arbitrary degree. In Section~\ref{sec:checks}, we describe the finite
calculations as matrix-unit identities and parameter factorizations. The arguments for arbitrary
matrix size are given in the preceding sections.

\section*{Acknowledgments}
The author used ChatGPT, to help draft and revise the manuscript. The author is responsible
for the mathematical content of the paper.
This work is supported by the Beijing Natural Science Foundation (Grant Nos. 1262017, 1252011).

\section{Preliminaries}\label{sec:preliminaries}
Throughout the paper, $K$ is algebraically closed of characteristic zero.
All varieties and tangent spaces are over $K$. Put
$\mathcal H_n=\{A\in M_n(K):A_{ii}=0\}$ and
$\slm_n=\{A\in M_n(K):\tr A=0\}$.
We use $[A,B]=AB-BA$ and $\ad_A(B)=[A,B]$.
The space $P_d$ has basis the $d!$ words
$x_{\sigma(1)}\cdots x_{\sigma(d)}$, $\sigma\in S_d$.
For $f\in P_d$, set
\[
 \Val_n(f)=\{f(A_1,\ldots,A_d):A_i\in M_n(K)\}.
\]
The cyclic projection $\pi:P_d\to C_d$ identifies words under cyclic
rotation; its coordinates are the sums of the coefficients in the cyclic
orbits. A polynomial is \emph{traceful} on $M_n$ if its trace function is
not identically zero. A \emph{proper} multilinear polynomial is killed,
in the free algebra, when any one input is replaced by $1$. We denote
the proper subspace of $P_d$ by $\Gamma_d$. Properness implies invariance
under adding any scalar matrix to an individual input. This definition
agrees with the usual multilinear proper component described by products
of Lie commutators through the Poincar\'e--Birkhoff--Witt decomposition
\cite{Reutenauer}.

\subsection{Unit deletions and proper components}
For $d\geq2$, deletion of $x_i$ induces
$\partial_i:C_d\to C_{d-1}^{(i)}$, where the superscript means that
$x_i$ is omitted. For $f_i=f|_{x_i=1}$ one has
$\pi(f_i)=\partial_i\pi(f)$. The cyclic deletion kernel is
\[
 \mathcal K_d=\bigcap_{i=1}^d\ker\partial_i\subseteq C_d.
\]
It is distinct from the proper word space
$\Gamma_d=\bigcap_i\ker(f\mapsto f_i)\subseteq P_d$.

\begin{proposition}\label{prop:proper-pbw}
For a nonempty subset $B\subseteq[d]$, let $\mathcal L(B)$ denote the
multilinear free Lie component on the variables indexed by $B$.
Let $\Pi_{\ge2}(d)$ be the set partitions of $[d]$ without singleton
blocks. Symmetrized multiplication gives a natural $S_d$-module
isomorphism
\[
 \Gamma_d\cong
 \bigoplus_{\pi\in\Pi_{\ge2}(d)}\ \bigotimes_{B\in\pi}\mathcal L(B).
\]
For $\pi=\{B_1,\ldots,B_r\}$, this map sends a tensor of Lie elements
to $\frac1{r!}\sum_{\sigma\in S_r}\ell_{\sigma(1)}\cdots\ell_{\sigma(r)}$;
it is independent of the ordering of the blocks. Consequently, with
$b_0=1$,
\[
 b_d:=\dim\Gamma_d
 =\sum_{\pi\in\Pi_{\ge2}(d)}\prod_{B\in\pi}(|B|-1)!
 =d!\sum_{j=0}^d\frac{(-1)^j}{j!}.
\]
\end{proposition}
\begin{proof}
The free associative algebra is the enveloping algebra of the free Lie
algebra $\mathcal L$. In characteristic zero, PBW symmetrization is a
natural multigraded vector-space isomorphism
$\operatorname{Sym}(\mathcal L)\cong U(\mathcal L)$; see
\cite[Theorems 0.2 and 0.5; Section 0.4.3]{Reutenauer}. Its multilinear part is the
direct sum over all set partitions, including singleton blocks.

Deleting $x_i$ kills every Lie factor of length at least two containing
$x_i$. On a symmetrized product with singleton factor $x_i$, deletion
removes that factor: its $r+1$ possible positions change the coefficient
$1/(r+1)!$ into $1/r!$. Distinct remaining partition components are
independent by PBW. Hence the kernel of this deletion is precisely the
sum of components without singleton block $\{i\}$. Intersecting over
$i$ gives the asserted decomposition. Symmetrization commutes with
relabeling, proving equivariance.

For $|B|=r$, the multilinear Lie component has dimension $(r-1)!$.
Indeed, fix one variable innermost on the right. The corresponding
right-normed brackets span by Jacobi; their associative expansions have
distinct words ending in that fixed variable, proving independence.
This gives the partition sum. Separating singleton supports in the full
multilinear PBW decomposition gives
$d!=\sum_{j=0}^d\binom dj b_{d-j}$. Binomial inversion yields the
second formula.
\end{proof}

In degrees four and five the dimensions are $9$ and $44$. In degree six,
the block types $(6),(4,2),(3,3),(2,2,2)$ contribute respectively
$120,90,40,15$, giving $b_6=265$. These are coefficient-space
decompositions; they do not permit addition of independently attained
polynomial values.

\subsection{Detection by pairwise collisions}
\label{sec:collision-detection}

For $d\ge3$ and $i<j$, let $C_d^{(ij)}$ be the space spanned by
cyclic words in which $x_i,x_j$ have been replaced by one letter $D$.
The substitution defines a \emph{collision map}
\[
 \rho_{ij}:C_d\longrightarrow C_d^{(ij)}.
\]
It preserves total degree, although it reduces the number of distinct
variables.

\begin{proposition}
\label{prop:collision-kernel}
Let $d\ge3$ and let $G$ be any connected graph on $[d]$. Then
\[
 \bigcap_{\{i,j\}\in E(G)}\ker\rho_{ij}
 =
 \begin{cases}
  \{0\},&d\text{ even},\\
  K\,\pi(s_d),&d\text{ odd}.
 \end{cases}
\]
In particular, this one-dimensional subspace is contained in
$\mathcal K_d$ whenever $d$ is odd.
\end{proposition}

\begin{proof}
Fix $\tau=(ij)$.  A cyclic word with two occurrences of $D$ has exactly
two distinct multilinear lifts, interchanged by $\tau$.  They are
distinct because at least one other letter occurs exactly once: a
rotation fixing that letter cannot interchange the two labelled
occurrences of $D$.  Consequently, $\ker\rho_{ij}=\{\xi\in C_d:\tau\xi=-\xi\}$.
The edge transpositions of a connected graph generate $S_d$:
conjugating an edge transposition along a path produces the transposition
between its endpoints. Thus the common kernel is the subspace on which
every permutation acts by its sign.

The action of $S_d$ on the cyclic-word basis is transitive.  The
stabilizer of $\pi(x_1\cdots x_d)$ is generated by the
$d$-cycle $(1\,2\,\cdots\,d)$.  In a sign eigenvector, all coefficients
are determined by one coefficient; this is consistent precisely when
the sign is trivial on that stabilizer.  Since the sign of a $d$-cycle
is $(-1)^{d-1}$, there is no such nonzero vector in even degree, and
there is at most one independent such vector in odd degree.  For odd
$d$, each cyclic orbit contributes $d$ equal signed terms to
$\pi(s_d)$, so this class is nonzero and spans the common
kernel.

Finally, for odd $d$, we perform direct grouping according to the position of $x_i$ to get
\[
 s_d(x_1,\ldots,x_{i-1},1,x_{i+1},\ldots,x_d)
 =(-1)^{i-1}s_{d-1}(x_1,\ldots,\widehat{x_i},\ldots,x_d).
\]
The cyclic class of the even-degree polynomial on the right is zero:
cyclic rotation reverses its alternating sign.  Every deletion of
$\pi(s_d)$ therefore vanishes.
\end{proof}

\begin{proposition}\label{prop:tree-word}
Let $d\ge3$. Write $\Gamma_d\subseteq P_d$ for the common kernel of all
unit deletions. This is distinct from the cyclic deletion kernel
$\mathcal K_d\subseteq C_d$. For a connected graph $G$ on
$[d]$, let $S_{ij}$ be the word substitution $x_i=x_j=D$. Then
\[
 \bigcap_{\{i,j\}\in E(G)}\ker S_{ij}=Ks_d,
 \qquad
 \bigcap_{\{i,j\}\in E(G)}\ker(S_{ij}|_{\Gamma_d})=
 \begin{cases}Ks_d,&d\text{ even},\\0,&d\text{ odd}.\end{cases}
\]
Thus both this result and Proposition~\ref{prop:collision-kernel}
require only the $d-1$ edges of a spanning tree.
\end{proposition}
\begin{proof}
A word containing two copies of $D$ has exactly two multilinear lifts,
exchanged by $(ij)$. Hence $S_{ij}f=0$ if and only if $(ij)f=-f$.
The edge transpositions generate $S_d$, and its action on the multilinear
word basis is free and transitive. The common kernel is therefore the
one-dimensional alternating subspace $Ks_d$. Grouping the terms of
$s_d$ by the position of $x_i$ gives
\[
 s_d|_{x_i=1}=
 \begin{cases}0,&d\text{ even},\\
 (-1)^{i-1}s_{d-1}(x_1,\ldots,\widehat{x_i},\ldots,x_d),&d\text{ odd}.
 \end{cases}
\]
The insertion signs alternate, with sum zero in even degree and one
in odd degree. The displayed free polynomial in odd degree is nonzero,
which proves the restriction to $\Gamma_d$.
\end{proof}

These are statements about free words and free cyclic classes.
A nonzero cyclic collision implies a traceful matrix specialization
only after the matrix identity quotient in
Proposition~\ref{prop:trace-all-degrees} has been checked.

\subsection{Trace, identities and hollow matrices}
\begin{proposition}\label{prop:trace-all-degrees}
For every $d\ge1$, rotation to the unique representative beginning with
$x_d$ defines a vector-space isomorphism
\[
 \Theta_d:C_d\longrightarrow P_{d-1},
 \qquad \Theta_d(\pi(x_dw))=w,
\]
where the target uses $x_1,\ldots,x_{d-1}$ and $P_0=K$.
Put $h_f=\Theta_d(\pi(f))$. Then
\[
 \tr f|_{M_n}\equiv0
 \quad\Longleftrightarrow\quad h_f\in\operatorname{Id}(M_n(K)).
\]
In particular, if $\mathcal T_{d,n}\subseteq C_d$ consists of
classes with identically zero matrix trace, then
\[
 C_d/\mathcal T_{d,n}\cong
 P_{d-1}/\bigl(P_{d-1}\cap\operatorname{Id}(M_n(K))\bigr).
\]
\end{proposition}
\begin{proof}
Every multilinear cyclic word contains $x_d$ exactly once, so rotation
gives the stated isomorphism. Cyclicity of trace gives
\[
 \tr f(A_1,\ldots,A_d)=
 \tr\bigl(A_dh_f(A_1,\ldots,A_{d-1})\bigr).
\]
Fix the first $d-1$ inputs and vary $A_d$. Nondegeneracy of the matrix
trace pairing shows that the right side vanishes for every $A_d$ exactly
when the displayed value of $h_f$ is zero. This proves the equivalence
and identifies the subspace defining the quotient.
\end{proof}

\begin{proposition}\label{trace-test}
For $1\leq d\leq6$, $f\in P_d$ and $n\geq3$, the identity
$\tr f\equiv0$ holds on $M_n$ if and only if $\pi f=0$.
There is no nonzero identity in these degrees when $n\geq4$, nor in
degrees at most five when $n=3$. The ordinary multilinear sextic
identity space of $M_3$ is $Ks_6$.
\end{proposition}
\begin{proof}
In Proposition~\ref{prop:trace-all-degrees}, the polynomial $h_f$ has
degree $d-1<2n$. The minimum-degree part of the
Amitsur--Levitzki theorem gives $h_f=0$ whenever it is an identity
\cite{AL}. The same bound excludes the asserted polynomial identities.
In size three, uniqueness of the multilinear identity in minimum degree
six gives $Ks_6$; see the recollection preceding Lemma 3.4 in \cite{DK}.
This characteristic-zero statement is unchanged by extension of the
coefficient field. Indeed, the multilinear identity space is the kernel
of the finite evaluation matrix on tuples of matrix units, with integer
entries. Its rank and the line spanned by the integral coefficient
vector of $s_6$ are the same over every characteristic-zero field.
\end{proof}

\begin{lemma}\label{lem:hollow}
Every traceless matrix over $K$ is similar to a hollow matrix.
For a diagonal $D$ with distinct entries and every integer $r\geq1$,
the restriction of $\ad_D^r$ to $\mathcal H_n$ is invertible.
\end{lemma}
\begin{proof}
We prove the first assertion by induction on $n$. A scalar traceless
matrix is zero. If $T$ is nonscalar, choose $v$ such that $v,Tv$ are
independent and a functional $\phi$ with $\phi(v)=1$ and $\phi(Tv)=0$.
In the decomposition $Kv\oplus\ker\phi$, the first diagonal entry is
zero and the complementary compression has trace zero. Induction makes
its diagonal zero. Finally,
$(\ad_D^rZ)_{ij}=(d_i-d_j)^r Z_{ij}$, which proves the second assertion.
\end{proof}

\subsection{Local fibers and polynomial values}
For an ordinary multilinear polynomial $f$ which is not central-valued,
put $V_f=\slm_n$ when $\tr f\equiv0$, and $V_f=M_n$ otherwise.
All open subsets below are Zariski open in this target vector space.

\begin{lemma}\label{local}\label{w6draft:geometry-local}
Let $V=M_n$ or $V=\slm_n$, and let $S\subseteq V$ contain zero and
be invariant under simultaneous conjugation and scalar multiplication.
If $V=M_n$, assume also that $KI\subseteq S$. If $S$ contains an open
neighborhood of a nonzero rank-one square-zero matrix in $V$, then $S=V$.
In particular this applies to the actual value set of an ordinary
multilinear polynomial with $V=V_f$: in the traceful case every scalar
matrix is an actual value.
\end{lemma}
\begin{proof}
An ordinary multilinear value set contains zero and is invariant under
simultaneous conjugation and scalar multiplication. To verify its scalar
condition in the traceful case, choose
clock and shift matrices $U,V$ with $UV=\zeta VU$, where $\zeta$ is a
primitive $n$th root of unity. The matrices $U^aV^b$ form a homogeneous
basis for the $(\mathbb Z/n)^2$ grading of $M_n$; every component has
dimension one, and only the degree-zero component $KI$ has nonzero trace.
Expand a nonzero-trace evaluation of $f$ multilinearly in this basis.
Some basis tuple has nonzero output trace. Every word at this tuple has
the same total degree, so the output is a nonzero scalar. Scaling one
original input gives every scalar. The same scalar-value argument is
recorded in \cite[Lemma 2.2]{Tang2026}.

Let $T$ be nonscalar. It has a similar representative
$B=\left(\begin{smallmatrix}u&v\\w&Z\end{smallmatrix}\right)$ with $v\ne0$:
otherwise every row covector would be an eigenvector for right
multiplication by $T$, forcing $T$ to be scalar. The polynomial curve
\[
 R(t)=\begin{pmatrix}tu&v\\t^2w&tZ\end{pmatrix}
 =t\begin{pmatrix}t^{-1}&0\\0&I\end{pmatrix}
 B\begin{pmatrix}t&0\\0&I\end{pmatrix}\quad(t\ne0)
\]
has a nonzero rank-one square-zero limit. If $T$ is traceless, the whole
curve is traceless. All nonzero rank-one square-zero matrices are
conjugate, so after a fixed conjugation $R(0)$ lies in the given open
neighborhood. Its inverse image contains a nonzero parameter $t$.
Undoing the scalar and conjugation gives $T$ as one actual evaluation.
The assumed scalar condition completes the proof when $V=M_n$.
In $\slm_n$ the only scalar is zero. This also proves the stated
ordinary multilinear application.
\end{proof}

\begin{corollary}\label{cert}\label{w6draft:geometry-cert}
Let $f:(M_n)^d\to V_f$ be ordinary multilinear, and let $f(a)=N$ be
nonzero rank-one square-zero. Either of the following suffices for
$\Val_n(f)=V_f$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $df_a$ is onto $V_f$;
\item $\dim\mathcal O_{f^{-1}(N),a}=dn^2-\dim V_f$.
\end{enumerate}
One may also use the differential of a simultaneous-conjugation
saturation of an actual restricted evaluation family, provided that its
image remains in the actual value set and has the required scalar targets.
\end{corollary}
\begin{proof}
A surjective differential between these smooth affine spaces makes $f$
smooth at $a$, hence open on a neighborhood~\cite{smooth}. In the second
case source and target local rings are regular and the source is
Cohen--Macaulay. Miracle flatness gives flatness at $a$~\cite{miracle}.
Restricting to the open flat locus~\cite{flatlocus}, openness of flat
morphisms locally of finite presentation gives a target neighborhood
\cite{flatopen}. A nonempty finite-type fiber over a $K$-point has a
$K$-point, so this is a neighborhood of actual values. Apply
Lemma~\ref{local}. The same smoothness argument applies to a saturated
restricted family; the final assertion includes explicitly the invariances
and scalar condition used in Lemma~\ref{local}.
\end{proof}

\begin{proposition}\label{higher-trace}
Let $h=\tr f$ and $g=f-(h/n)I$. Suppose that $f(a)=N$ is nonzero
rank-one square-zero and $dg_a$ is onto $\slm_n$. Then $f$ is flat at
$a$ if and only if $h$ is nonzero in the local ring of $g^{-1}(N)$ at
$a$. Either condition implies $\Val_n(f)=M_n$.
\end{proposition}
\begin{proof}
The local ring $R=\mathcal O_{g^{-1}(N),a}$ is a regular local domain
of dimension $dn^2-n^2+1$. Since $h(a)=0$, a nonzero $h|_R$ is a
nonunit nonzerodivisor, and $\dim R/(h)=dn^2-n^2$. If $h|_R=0$,
this dimension instead remains $dn^2-n^2+1$. The fiber of $f$ is cut
out in this smooth fiber by $h=0$. Miracle flatness and the dimension
formula for a flat local map give the equivalence. Corollary~\ref{cert}
gives actual surjectivity. Completion is faithfully flat, so one may
detect nonvanishing by a formal expansion on the smooth fiber.
\end{proof}

In particular, put $K_a=\ker dg_a$ and choose a linear right inverse $R_a$
of $dg_a$. The formal implicit function theorem gives
$\phi(u)=a+u+O(u^2)$ with $g(\phi(u))=N$ for $u\in K_a$.
The relevant expression is $h(\phi(u))$, including these corrections.
If $dh_a=0$, its quadratic and cubic terms are respectively
\[
 \frac12d^2h_a(u,u),\qquad
 \frac16d^3h_a(u,u,u)
 -\frac12d^2h_a\bigl(u,R_a d^2g_a(u,u)\bigr).
\]
Thus a nonzero uncorrected cubic alone does not establish flatness.
All later leading-term arguments either retain this correction or prove
that every lower ambient trace derivative vanishes.

\subsection{The first two upper-triangular symbols}
Let
\[
 W_6=\Span\{[x_i,x_j][x_k,x_l][x_r,x_s]:
             \{i,j,k,l,r,s\}=\{1,\ldots,6\}\}.
\]
The order of the three factors is arbitrary. We use the classical
identity theorem for upper-triangular matrices: in characteristic zero,
the polynomial identity ideal of $\UT_r$ is generated as a $T$-ideal by
a product of $r$ commutators; see~\cite[Theorem 2.1]{UT}.

\begin{proposition}\label{filtration}
For $f\in\Gamma_6$, there are scalars $c_s(f)$, $1\leq s\leq6$, such that
\[
 f(D,\ldots,X_s,\ldots,D)=c_s(f)\ad_D^5X.
\]
Write $c(f)=(c_1(f),\ldots,c_6(f))$. Then $c(f)=0$ precisely when
$f$ is an identity of $\UT_2$. In this layer, evaluation on $\UT_3$
has the form $u^{\mathsf T}A(D)vE_{13}$, where $u,v$ collect the first
and second superdiagonal input entries and $A$ has zero diagonal.
Furthermore, $A=0$ precisely when $f\in W_6$.
\end{proposition}
\begin{proof}
Leave slot $s$ free and put all other slots at independent diagonal
matrices $D_i$. The coefficient of an entry $X_{rt}$ is multilinear in
the five pairs $(d_i(r),d_i(t))$. Adding a scalar to $D_i$ changes
neither the evaluation nor this coefficient, by properness. A linear
translation-invariant expression in that pair is a multiple of
$d_i(r)-d_i(t)$. Thus the coefficient is
$c_s\prod_{i\ne s}(d_i(r)-d_i(t))$. On the diagonal it is zero,
since a proper polynomial vanishes on commuting diagonal inputs.
Specializing all $D_i$ to $D$ gives the first formula.

In $\UT_2$, a nonzero word contains at most one strictly upper-triangular
input factor. Its remaining factors are diagonal. The displayed
one-edge coefficients therefore detect the whole value, proving the
$\UT_2$ assertion. When all of them vanish, a $\UT_3$ value requires
exactly a path $1\to2\to3$. Multilinearity puts its two edges in
distinct original slots and yields $u^{\mathsf T}A(D)vE_{13}$, with
zero diagonal in $A$. This symbol vanishes exactly when $f$ is a
$\UT_3$ identity. By the stated $T$-ideal theorem, the multilinear
component in the minimum degree six is spanned by the ordered products
of three commutators: substitutions of higher degree or multiplication
by nonconstant words would increase the degree. This is exactly $W_6$.
\end{proof}

\section{The one-slot case}\label{sec:one-slot}

\begin{theorem}\label{higher-uniform}
Let $f\in\Gamma_6$ and $c(f)\ne0$. For every $n\ge3$,
\[
 \Val_n(f)=\begin{cases}
 \slm_n(K),&\pi f=0,\\
 M_n(K),&\pi f\ne0.
 \end{cases}
\]
In the traceful case there is a repeated-diagonal, rank-one nilpotent
seed $a$ at which $dg_a$ is onto $\slm_n$ and the corrected trace germ
on $g^{-1}(f(a))$ has a nonzero leading term of some order $1\le r\le5$.
Here $g=f-n^{-1}(\tr f)I$. All coefficients of $f$ are allowed subject
only to $c(f)\ne0$ and the indicated cyclic condition.
\end{theorem}
\begin{proof}
Fix a slot $s$ with $c_s(f)\ne0$. The repeated-diagonal identity is
\[
 f(D,\ldots,X_s,\ldots,D)=c_s(f)\ad_D^5X.
\]
For $D$ with distinct diagonal entries this realizes every hollow matrix.
Similarity to a hollow matrix therefore gives $\slm_n\subseteq\Val_n(f)$.
Together with Proposition~\ref{trace-test}, this proves the trace-zero case.
Assume from now on that $\pi f\ne0$.

\emph{Step 1: a nonzero cyclic derivative and its first diagonal term.}
Rotate every word so that $x_s$ comes first, then remove $x_s$. This
produces a multilinear polynomial $G$ in the other five variables with
\[
 h=\tr f=\tr(x_sG),\qquad G\ne0.
\]
In the free algebra on $D$ and independent variables $Y_i$ ($i\ne s$), write
\[
 G((D+tY_i)_{i\ne s})=\sum_{q=0}^5t^qG_q(D;\boldsymbol Y).
\]
The constant term is zero: $G_0$ is a scalar multiple of $D^5$ and
$\tr(XG_0)=\tr(c_s\ad_D^5X)=0$ for every $D,X$. Also $G_5=G(\boldsymbol
Y)\ne0$. Let $r\in\{1,\ldots,5\}$ be the smallest index with $G_r\ne0$.

\emph{Step 2: the first term has a detectable off-diagonal value.}
The free polynomial $[D,G_r]$ is nonzero. Indeed the centralizer of the
single free generator $D$ is $K[D]$, whereas $G_r$ has positive total
$Y$-degree. The centralizer assertion follows directly by comparing words:
for homogeneous $P$ of positive degree, $DP=PD$ forces every word of $P$
to begin with $D$; removing that first
$D$ and repeating leaves only powers of $D$.

Moreover $[D,G_r]$ is not an identity of $M_n$ for $n\ge3$.
For $n\ge4$ its total degree six is less than $2n$. For $n=3$, use
also the uniqueness of the multilinear identity in minimal degree:
that degree-six space is $K s_6$; see \cite{AL} and the recollection
before Lemma 3.4 in \cite{DK}. If $r\le4$, choose a nonzero
multihomogeneous component of $[D,G_r]$. It has $D$-degree $6-r\ge2$.
Its complete polarization in $D$ is nonzero, is symmetric in the
new $D$ variables, and would be a multilinear degree-six identity.
It cannot be a nonzero multiple of the alternating $s_6$.
If $r=5$, $[D,G_5]$ is multilinear in six variables, but all its words
have $D$ first or last. Since $s_6$ has words with $D$ in an interior
position, it cannot be a multiple of $s_6$. This proves the assertion.

The nonvanishing locus of this commutator meets the dense open set where
$D$ has distinct eigenvalues. After simultaneous conjugation take $D$
diagonal. Then $G_r(D;\boldsymbol Y)$ has a nonzero off-diagonal entry.
Relabel the basis so that one such entry is $(b,1)$, $b\ne1$.
Choose $z_2,\ldots,z_n$ all nonzero with
\[
 X=\sum_{j=2}^nz_jE_{1j},\qquad
 \tr\bigl(XG_r(D;\boldsymbol Y)\bigr)\ne0.
\]
This is possible because the displayed trace is a nonzero linear form
in the $z_j$. Let $a_s=X$ and $a_i=D$ for $i\ne s$. Then
\[
 f(a)=N=c_s\sum_{j=2}^nz_j(d_1-d_j)^5E_{1j}
\]
is nonzero rank-one square-zero, with every indicated row entry nonzero.

\emph{Step 3: the leading trace tensor survives restriction to the fiber.}
Minimality of $r$ gives $d^kh_a=0$ for $0\le k<r$.
To see this for arbitrary source variations, expand $h=\tr(x_sG)$:
a term varying $k$ slots other than $s$ comes from $G_k$; a term
also varying slot $s$ comes from $G_{k-1}$. Repeated variations of a
single slot are zero by multilinearity. The same expansion, with the
chosen $\boldsymbol Y$, shows that $C=d^rh_a\ne0$.

Let $W$ be spanned by all slot-$s$ variations and simultaneous
conjugation tangents $v_H=([H,a_i])_i$.
The restriction $dg_a|_W$ is onto $\slm_n$: slot-$s$ variations give
all hollow matrices, and the diagonal parts of $[E_{j1},N]$ give
nonzero multiples of $E_{jj}-E_{11}$ for every $j\ge2$.
Consequently $T_a(M_n^6)=\ker dg_a+W$.

The symmetric tensor $C$ annihilates $W$ in any argument.
For slot-$s$ directions this follows from $G_{r-1}=0$.
For conjugation directions differentiate
$dh_x(v_H(x))=0$ a total of $r-1$ times. Its leading term is
$C(v_H(a),\cdot,\ldots,\cdot)$; all remaining terms involve derivatives
of $h$ of order less than $r$ and vanish. This includes $r=1$ directly.
It follows that the restriction of $C$ to $(\ker dg_a)^r$ is still
nonzero: otherwise decomposition of each argument modulo $W$ would
make $C$ zero everywhere.

The fiber $Y=g^{-1}(N)$ is smooth at $a$. In formal coordinates on $Y$,
\[
 \phi(u)=a+u+O(u^2),\quad u\in\ker dg_a,
 \qquad h(\phi(u))=\frac1{r!}C(u,\ldots,u)+O(u^{r+1}).
\]
All lower ambient derivatives vanish, so corrections cannot change this
leading term. In characteristic zero a nonzero symmetric tensor has a
nonzero diagonal polynomial. Therefore $h|_Y\ne0$, and
Proposition~\ref{higher-trace} gives $\Val_n(f)=M_n$.
\end{proof}

\section{The four-parameter collision family}
\label{w6draft:four:w6draft:four-family}
\subsection{Statement and conventions}
Throughout $K$ is algebraically closed of characteristic zero.
For $D,E,A,B\in\Mat_n(K)$ set
\[
\begin{gathered}
 P=[D,E],\quad Q=[D,A],\quad R=[E,B],\\
 S=[D,B],\quad T=[E,A],\quad Z=[A,B],\\
 L=PZ+ZP-QR-RQ+ST+TS=s_4(D,E,A,B),\\
 C=P^2Z+ZP^2-QPR-RPQ+SPT+TPS,\\
 H_{\alpha,\beta,\gamma}(D,E,A,B)=\alpha PL+\beta LP+\gamma C.
\end{gathered}
\]

Define additionally
\[
\mathcal T=s_3(P,Q,R)+s_3(P,S,T),\qquad
\mathcal F_{\alpha,\beta,\gamma,\delta}
=H_{\alpha,\beta,\gamma}+\delta\mathcal T,
\]
where $s_3$ is the standard alternating polynomial in three variables.
\begin{theorem}\label{w6draft:four:classification}
For every $n\ge3$, the restricted value set of $\mathcal F$ on
$\det[D,E]\ne0$ is
\[
\begin{cases}
\{0\},& (\alpha,\beta,\gamma,\delta)=0,\\
\mathfrak{sl}_n(K),&\delta=0,\ \alpha+\beta+\gamma=0,
\ (\alpha,\beta,\gamma)\ne0,\\
\Mat_n(K),& (\alpha+\beta+\gamma,\delta)\ne(0,0).
\end{cases}
\]

\end{theorem}
We first prove the $\delta=0$, $\gamma\ne0$, traceful branch, then treat the remaining coefficient branches.

Matrix units $E_{ij}$ in the mathematical text are one based.
Jacobian row and column labels are zero based. All images below consist
of single actual evaluations. In particular, addition of unrelated
values is never used.

\begin{theorem}\label{w6draft:four:main}
If $\gamma\ne0$ and $\alpha+\beta+\gamma\ne0$, then for every $n\ge3$,
\[
 \{H_{\alpha,\beta,\gamma}(D,E,A,B):\det[D,E]\ne0\}=\Mat_n(K).
\]
\end{theorem}
Normalize $a=\alpha/\gamma$, $b=\beta/\gamma$ and write
$F=H_{a,b,1}$. Scaling $A$ removes the overall factor $\gamma$.
Thus the parameter domain is $a+b+1\ne0$.

\subsection{Smooth points and polynomial values}
\begin{lemma}\label{w6draft:four:open}
Suppose that for a fixed size $n$ the restricted map $F$ on
$\det P\ne0$ has a point with value a nonzero rank-one square-zero
matrix and differential of rank $n^2$. Then its image contains every
nonscalar matrix.
\end{lemma}
\begin{proof}
The Jacobian criterion makes the map smooth at the point, and a smooth
morphism is open. Consequently its image contains an open neighborhood
of the specified nilpotent value. The restricted image is invariant
under simultaneous conjugation and under scalar multiplication of $A$.
For every nonscalar target choose a similar representative
$W=\left(\begin{smallmatrix}u&v\\w&X\end{smallmatrix}\right)$ with $v\ne0$.
For $t\ne0$ define
\[
 R(t)=t\begin{pmatrix}t^{-1}&0\\0&I\end{pmatrix}
 W\begin{pmatrix}t&0\\0&I\end{pmatrix}
 =\begin{pmatrix}tu&v\\t^2w&tX\end{pmatrix}.
\]
Its value at zero is a nonzero rank-one square-zero matrix, hence
conjugate to the given value. After this conjugation the inverse image
of the open neighborhood is an open subset of $\mathbb A^1$ containing
zero, so it contains a nonzero $t$. Scale $A$ by $t^{-1}$ and undo the
conjugation. The condition $\det P\ne0$ is preserved.
\end{proof}

\begin{lemma}\label{w6draft:four:scalar}
For every $n\ge3$ and $a+b+1\ne0$, all scalar matrices are values of
$F$ with $P$ invertible.
\end{lemma}
\begin{proof}
Choose clock and shift matrices $U,V$ with $UV=qVU$, where $q$ is a
primitive $n$th root of unity. Put
\[
 D=U,\quad E=V,\quad A=U^{-1},\quad B=U^{-1}V^{-2}.
\]
Then $P=(1-q^{-1})UV$ is invertible. All products in $PL,LP,C$ have
total bidegree zero in $U,V$, so these three matrices are scalar.
Cyclicity of trace gives $\tr C=\tr PL=\tr LP$, hence they are equal.
Direct multiplication using $UV=qVU$ gives
\[
 PL=LP=C=-\frac{(q-1)^5(q+1)}{q^2}I_n.
\]
The coefficient is nonzero since $q\ne\pm1$. Thus $F$ is a nonzero
scalar at this tuple. Scaling $A$ gives every scalar, including zero.
\end{proof}

\subsection{The three base sizes}
All Jacobians in this section have row-major output order. Their columns
are the entries of $D,E,A,B$, in this order and each in row-major order.
Column lists are zero based. All minors use every output row.

\subsubsection{Size three}
Take
\[
 D=E_{12}+E_{23}+E_{21},\quad E=E_{21}+2E_{32},\quad
 A=E_{12},\quad B=E_{31}.
\]
Direct multiplication gives
\[
 P=\begin{pmatrix}1&0&0\\0&1&0\\-2&0&-2\end{pmatrix},\qquad
 PL=LP=0,\qquad C=-6E_{32}.
\]
Thus $P$ is invertible and the value is nonzero rank-one square-zero
for every $a,b$. Put $z=a+b+1$, $u=a-2b+1$ and $v=2a-b-1$.
The following five column lists give the indicated exact determinants:
\[
\begin{array}{c|l}
\text{columns}&\text{determinant}\\\hline
(1,2,5,9,11,13,18,27,29)&-31104\,b z(z+1)\\
(0,1,2,5,9,11,20,27,31)&-62208\,u z^2v\\
(0,1,2,5,9,11,20,27,29)&-124416\,b z^2v\\
(1,2,5,9,11,13,18,27,31)&-15552\,u z(z+1)\\
(1,2,5,9,11,13,20,27,29)&31104\,b z\,W(a,b)
\end{array}
\]
where $W(a,b)=2a^2+ab-5a-b^2-b+4$.
Suppose that $z\ne0$ and the first three determinants vanish. The
second and third imply either $v=0$ or $u=b=0$; the latter would give
$z=0$. Hence $b=2a-1$. The first determinant then gives
$b=0$ or $z+1=0$, leaving exactly
\[
 (a,b)=(1/2,0),\qquad (a,b)=(-1/3,-5/3).
\]
At the first point the fourth determinant is $-87480$; at the second
point the fifth is $276480$. Thus the Jacobian has rank nine for every
allowed parameter. The product rule in Section~\ref{w6draft:finite-data} specifies the full matrix. Lemmas~\ref{w6draft:four:open} and~\ref{w6draft:four:scalar} prove
Theorem~\ref{w6draft:four:main} in size three.

\subsubsection{Size four}
Put $J_4=E_{12}+E_{23}+E_{34}+E_{41}$ and take
\[
 D=\operatorname{diag}(0,1,2,3),\quad E=J_4,\quad A=E_{11},\quad B=E_{32}.
\]
Then $\det P=3$, $PL=LP=0$ and $C=E_{12}$, independently of $a,b$.
The columns
\[
 (1,2,4,5,6,7,8,11,20,36,37,38,46,50,52,62)
\]
give determinant
\[
 -8(3a+b)(b-1)(a+b-1)(a+b+1)(3a-b-1).
\]
Outside its zero locus the assertion follows. The allowed part of that
zero locus is contained in four lines. The exact gcds of specified
maximal minors on these lines, up to nonzero rational factors, are:
\[
\begin{array}{c|c|c}
 (a,b)&\text{gcd}&\text{remaining condition}\\\hline
 (x,1)&x+2&a+b+1=0\\
 (x,1-x)&1&\text{none}\\
 (x,3x-1)&x&a+b+1=0\\
 (x,-3x)&2x-1&a+b+1=0
\end{array}
\]
Every listed zero is excluded by $a+b+1\ne0$. Explicit minors and
their factorizations are given in Section~\ref{sec:boundary-factors}. Univariate gcd $1$ means that no common
zero is possible over any extension of $\mathbb Q$; the same observation
applies after deleting the trace-zero factor. This verifies every
parameter, not merely sampled rational values. The two preceding
lemmas prove the size-four assertion.

\subsubsection{Size five}
Put $J_5=E_{12}+E_{23}+E_{34}+E_{45}+E_{51}$ and take
\[
 D=\operatorname{diag}(0,1,2,3,4),\quad E=J_5+E_{35},\quad
 A=E_{11},\quad B=E_{32}.
\]
Here $\det P=4$, $PL=LP=0$, and $C=E_{12}$.
The columns
\[
\begin{gathered}
 (1,2,5,6,7,8,9,10,14,15,30,55,56,57,58,\\
 62,66,67,72,77,78,79,80,92,97)
\end{gathered}
\]
give determinant
\[
\begin{split}
 384b(4a+b)^2(b-1)(3b-2)(a+b-1)(a+b+1)\\
 {}\cdot(2a-5b+6)(3a-b-1).
\end{split}
\]
The boundary factorizations in Section~\ref{sec:boundary-factors} give
the following gcds, again up to nonzero rational factors:
\[
\begin{array}{c|c|c}
 (a,b)&\text{gcd}&\text{zeros with }a+b+1\ne0\\\hline
 (x,0)&(x-2)(x+1)&(2,0)\\
 (x,-4x)&(3x-1)(4x+1)^2&(-1/4,1)\\
 (x,1)&(x+2)(4x+1)^2&(-1/4,1)\\
 (x,2/3)&3x+5&\text{none}\\
 (x,1-x)&1&\text{none}\\
 (x,(2x+6)/5)&7x+11&\text{none}\\
 (x,3x-1)&x&\text{none}
\end{array}
\]
For both remaining points replace $E$ by
\[
 E'=J_5+E_{35}+E_{15}.
\]
The equations $\det P=4$, $PL=LP=0$ and $C=E_{12}$ remain true.
At $(a,b)=(2,0)$ the columns
\[
\begin{gathered}
 (1,2,5,6,7,8,9,10,14,15,30,52,55,56,57,\\
 66,67,72,77,78,79,80,83,90,97)
\end{gathered}
\]
give determinant $-17043554304$. At $(a,b)=(-1/4,1)$ the columns
\[
\begin{gathered}
 (2,5,6,7,8,9,10,14,15,22,30,52,55,56,57,\\
 58,66,67,72,77,78,80,90,97,98)
\end{gathered}
\]
give determinant $103950$. Hence every allowed parameter is covered.
As an additional check, the unmodified size-five seed has determinant $7776000$ in the first column list at $(a,b)=(-1,-1)$.

\subsection{The block argument in arbitrary size}
\begin{lemma}\label{w6draft:four:block}
Suppose that every matrix in sizes $r_1,\ldots,r_k$ is a value of
$H_{\alpha,\beta,\gamma}$ with $P=[D,E]$ invertible. If
$(\alpha+\gamma,\alpha+\beta,\beta+\gamma)\ne(0,0,0)$, the same
statement holds in size $r_1+\cdots+r_k$.
\end{lemma}
\begin{proof}
Write the target in block form $(W_{ij})$. For each diagonal block,
choose a tuple $(D_i,E_i,A_i,B_i)$ attaining $W_{ii}$ with $P_i$ invertible.
Take $D,E,B$ block diagonal. Since $H$ is linear in $A$, the map on each
rectangular entry $A_{ij}=X$ is independent of all other such entries.

Replace $D_i$ by $s_iD_i$ and $A_i$ by $s_i^{-2}A_i$. This keeps $W_{ii}$
unchanged, since the polynomial has degree two in $D$ and degree one in
$A$. Replacing $B_i$ by $B_i+c_iI$ also keeps $W_{ii}$ unchanged.
The resulting map on the $(i,j)$ block is
\[
 M_{ij}(X)+(c_j-c_i)K_{ij}(X),
\]
where $M_{ij}$ is independent of all $c_i$ and, with the scaled $P_i$,
\[
 K_{ij}(X)=(\alpha+\gamma)P_i^2X
 +(\alpha+\beta)P_iXP_j+(\beta+\gamma)XP_j^2.
\]
Before scaling, insert $P_i\mapsto s_iP_i$, $P_j\mapsto s_jP_j$.
If $\alpha+\gamma\ne0$, the top $s_i$-coefficient of
$\det K_{ij}$ is nonzero, because $X\mapsto P_i^2X$ is invertible.
If $\beta+\gamma\ne0$, use the top $s_j$-coefficient instead.
If both coefficients vanish, $\alpha+\beta\ne0$ and
$X\mapsto P_iXP_j$ is invertible. Thus every $\det K_{ij}$ is a
nonzero polynomial in the scaling parameters.

Choose the finitely many nonzero $s_i$ simultaneously outside these
zero sets. For these fixed choices, each
$\det(M_{ij}+(c_j-c_i)K_{ij})$ is a nonzero polynomial in the $c_i$,
with nonzero leading coefficient in $c_j-c_i$. Choose the $c_i$
simultaneously outside their zero sets. Each rectangular equation can
now be solved for the prescribed $W_{ij}$. The block diagonal $P$
remains invertible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w6draft:four:main}]
Sizes three, four and five were proved above. Every $n\ge6$ is a sum of
threes and fours: $6,7,8$ are the initial cases and adding three gives
all subsequent sizes. The three coefficients in Lemma~\ref{w6draft:four:block}
cannot all vanish unless $\alpha=\beta=\gamma=0$, in characteristic
zero. Apply the lemma. Finally undo the normalization by scaling $A$.
\end{proof}

\subsection{The remaining traceful two-coefficient pencil}
\begin{lemma}\label{w6draft:four:gamma-zero}
If $\alpha+\beta\ne0$, then $\alpha PL+\beta LP$ takes every value in
$\Mat_n(K)$ with $P$ invertible, for every $n\ge3$.
\end{lemma}
\begin{proof}
Normalize $\alpha=x$, $\beta=1-x$. The following seeds give exact
parameter coverage in sizes three, four and five. Write
$J_n=\sum_{i=1}^{n-1}E_{i,i+1}$ and
$E(w)=J_n^2+\sum_{i=1}^{n-1}w_iE_{i+1,i}$, and take $D=J_n$.
The two seeds in each size are as follows:
\[
\begin{array}{c|c|c|l}
n&w&A&B\\\hline
3&(1,4)&E_{13}&E_{11}+E_{32}\\
3&(5,4)&E_{13}&-E_{12}-E_{21}+E_{33}\\
4&(1,4,9)&E_{14}&-E_{11}+E_{24}-E_{32}-E_{43}\\
4&(2,9,28)&E_{14}&-E_{11}+E_{24}-E_{32}-E_{43}\\
5&(1,4,9,16)&E_{51}&-E_{11}-E_{41}-E_{42}+E_{52}-E_{55}\\
5&(2,9,28,65)&E_{51}&-E_{11}-E_{41}-E_{42}+E_{52}-E_{55}
\end{array}
\]
Their output values are, in the same order,
\[
\begin{gathered}
(10x-8)E_{13},\qquad (12-27x)E_{13},\\
(24x-30)E_{13}+(63-70x)E_{14},\\
(357x-399)E_{13}+(672-720x)E_{14},\\
(289x-17)E_{51},\qquad(4489x-134)E_{51}.
\end{gathered}
\]
Thus all outputs have rank at most one and square zero. The determinants
of $P$ in the three pairs are respectively
\[
(-12,20),\quad(-135,-7448),\quad(-1680,-639730).
\]
For each size, Section~\ref{sec:two-normalized-pencils} gives two
explicit full Jacobian minors, one at each seed, whose gcd is $1$.
Consequently every parameter has a seed with surjective differential.
The proof of Lemma~\ref{w6draft:four:open} applies to a nonzero rank-one output.
If a selected output is zero instead, smoothness gives an open
neighborhood of zero; every line through zero meets it away from zero,
so scalar multiplication gives all matrices directly.
Scalar targets are also supplied by the clock construction in
Lemma~\ref{w6draft:four:scalar}, whose value for the present pencil is nonzero.
Finally Lemma~\ref{w6draft:four:block} and the sums of sizes three and four give all
$n\ge6$. No limiting argument at $\gamma=0$ is used.
\end{proof}

\subsection{The trace-zero plane}
\begin{lemma}\label{w6draft:four:commutator-uniform}
For every $n\geq3$, the restricted image of
\[
 (D,E,A,B)\longmapsto [[D,E],s_4(D,E,A,B)]
 \qquad\text{on }\det[D,E]\ne0
\]
is $\mathfrak{sl}_n(K)$.
\end{lemma}
\begin{proof}
Put $P=[D,E]$ and $L=s_4(D,E,A,B)$. Choose
\[
\begin{gathered}
 D=\sum_{i=1}^{n-1}E_{i,i+1},\qquad
 E=\sum_{i=1}^{n-1}iE_{i+1,i},\\
 A=\sum_{i=1}^{n-1}iE_{i,i+1},\qquad
 B=\operatorname{diag}(0^2,1^2,\ldots,(n-1)^2).
\end{gathered}
\]
At this tuple,
\[
 P=I-nE_{nn},\qquad
 L=4\sum_{i=1}^{n-2}E_{i,i+1}-2(n-2)E_{n-1,n}.
\]
Consequently $\det P=-(n-1)\ne0$, and
\[
 [P,L]=-2n(n-2)E_{n-1,n}
\]
is nonzero, rank one and square zero. We prove that the differential
of $[P,L]$ at this same tuple is onto $\mathfrak{sl}_n$.

We compute the differential in the $A$ directions. Set
$w_i=i$ for $1\leq i<n$, $w_0=w_n=0$,
$b_i=(i-1)^2$, $t_i=2i-1$, and $p_i=w_i-w_{i-1}$.
With $D,E,B$ fixed and $A$ replaced by $U$, write
$T(U)=s_4(D,E,U,B)$, and write $\{X,Y\}=XY+YX$. The identity
\[
 T(U)=\{P,[U,B]\}-\{[D,U],[E,B]\}
                         +\{[D,B],[E,U]\}
\]
gives
\[
\begin{split}
 T(U)_{ij}={}&c_{ij}U_{ij}
 +w_j(t_j-t_i)U_{i+1,j+1}\\
 &+w_{i-1}(t_{j-1}-t_{i-1})U_{i-1,j-1},
\end{split}
\]
where out-of-range entries are zero and
\[
 c_{ij}=(p_i+p_j)(b_j-b_i)
 +w_{i-1}t_{i-1}+w_it_i-w_{j-1}t_{j-1}-w_jt_j.
\]
In particular this formula gives the displayed $L$ by substituting
$U=\sum iE_{i,i+1}$.
For $1\leq i<n$, set $c_i=c_{in}$. Then
\[
 c_i=-2(n-2)-(n-1-i)\bigl((n+2)i+n^2-n-4\bigr)
\]
is a strictly negative integer, hence is nonzero in characteristic zero.
Since $c_{ni}=-c_i$ and the upper-left $(n-1)$-block of $P$ is scalar,
the same band formula gives exactly
\[
 d_A[P,L](E_{in})=nc_iE_{in},\qquad
 d_A[P,L](E_{ni})=nc_iE_{ni}.
\]
Thus the differential contains every matrix unit joining the last
coordinate to the first $n-1$ coordinates.

Let $Z\in M_n$ annihilate the full differential under the trace pairing.
The preceding $A$ directions force both off-diagonal blocks of $Z$
relative to $K^{n-1}\oplus K$ to vanish; equivalently, $[Z,P]=0$.
For all variations of the original inputs, therefore,
\[
 0=\operatorname{tr}\bigl(Z\,d[P,L]\bigr)
   =\operatorname{tr}\bigl([L,Z]dP\bigr).
\]
The differential $dP=[dD,E]+[D,dE]$ is onto $\mathfrak{sl}_n$.
Indeed its trace-pairing annihilator is the common centralizer of $D,E$.
A matrix commuting with the regular nilpotent $D$ is a polynomial in
$D$. If it also commutes with $E$, it commutes with $P=I-nE_{nn}$;
its last column then forces every positive-degree coefficient of that
polynomial to vanish. The common centralizer is exactly $KI$.
It follows that $[L,Z]$ is scalar; as a traceless commutator it is zero.

All superdiagonal coefficients of $L$ are nonzero, so $L$ is regular
nilpotent. Its centralizer is $K[L]$. A polynomial in $L$ that also
commutes with $P$ has all positive-degree coefficients zero, by the
same last-column argument. Hence $Z$ is scalar. The annihilator of
the full differential is exactly $KI$, proving that its rank is $n^2-1$.

Smoothness supplies an open neighborhood of this rank-one square-zero
value in $\mathfrak{sl}_n$, still with $P$ invertible. The restricted
image is invariant under conjugation and scalar multiplication of $A$;
it contains zero by taking $A=0$. The rank-one degeneration argument
of Lemma~\ref{w6draft:four:open}, with target $\mathfrak{sl}_n$, now
gives every traceless matrix as a single actual value.
\end{proof}

\begin{lemma}\label{w6draft:four:tracezero}
If $\alpha+\beta+\gamma=0$ and $(\alpha,\beta,\gamma)\ne0$, then
\[
\{H_{\alpha,\beta,\gamma}(D,E,A,B):\det P\ne0\}
=\mathfrak{sl}_n(K)\qquad(n\ge3).
\]
\end{lemma}
\begin{proof}
Free cyclic-word expansion gives
$\tr(PL)=\tr(LP)=\tr C$, so the image is contained in
$\mathfrak{sl}_n$. If $\gamma=0$, the polynomial is a nonzero
multiple of $[P,L]$, so Lemma~\ref{w6draft:four:commutator-uniform}
gives the assertion in every size. We may therefore suppose
$\gamma\ne0$ and normalize $(\alpha,\beta,\gamma)=(x,-x-1,1)$. The three seeds used in the
preceding three-coefficient proof still have outputs $-6E_{32}$,
$E_{12}$, and $E_{12}$, respectively. Delete the last diagonal output
coordinate, identifying $\mathfrak{sl}_n$ with $K^{n^2-1}$.
Section~\ref{sec:two-normalized-pencils} gives respectively $2,2,4$
explicit maximal minors whose gcds are all $1$. For example, in size three the determinants are
\[
\begin{gathered}
-3456(x+1)(3x-1),\qquad -10368x(x+1),\\
-10368x(2x+3).
\end{gathered}
\]
Their lack of a common root is immediate. The factorizations and the exclusion of common roots in all three
sizes are given in Section~\ref{sec:two-normalized-pencils}.

Apply the proof of Lemma~\ref{w6draft:four:open} with target
$\mathfrak{sl}_n$ and rank $n^2-1$. The degeneration there remains
inside $\mathfrak{sl}_n$, since $\tr R(t)=t\tr W=0$.
Every nonzero traceless matrix is nonscalar in characteristic zero.
The value zero is obtained by taking $A=0$, keeping $P$ invertible.
This proves the base sizes.

For the block step first make the target hollow by similarity.
For completeness, a nonscalar traceless endomorphism has a vector $u$
with $u,Tu$ independent. Choose a complementary hyperplane containing
$Tu$; the first diagonal entry is zero and the complementary compression
still has trace zero. Induction makes its diagonal zero; a scalar
traceless compression is already zero. Thus every diagonal block of
sizes three and four has trace zero. Realize these blocks by the base
cases and solve the rectangular equations by Lemma~\ref{w6draft:four:block}.
Its coefficient condition holds for every nonzero
$(\alpha,\beta,\gamma)$. This proves the assertion in all larger sizes.
\end{proof}

\subsection{The branch with nonzero fourth coefficient}
Put
\[
\mathcal T=s_3(P,Q,R)+s_3(P,S,T),\qquad
\mathcal F_{\alpha,\beta,\gamma,\delta}
=H_{\alpha,\beta,\gamma}+\delta\mathcal T,
\]
where $s_3(U,V,W)=UVW+VWU+WUV-UWV-WVU-VUW$.
The formula for $\mathcal T$ is part of the specification of the family.

\begin{lemma}\label{w6draft:four:delta-bases}
For arbitrary $\alpha,\beta,\gamma$ and $\delta\ne0$, the restricted
image of $\mathcal F$ is $\Mat_4(K)$ in size four.
For every $n\ge2$ its restricted image contains all scalar matrices.
\end{lemma}
\begin{proof}
Set $B=A$ and write
\[
\Psi(D,E,A)=s_3([D,E],[D,A],[E,A]).
\]
Direct expansion gives $PL=LP=C=0$ and $\mathcal T=2\Psi$.
Thus the restriction is $2\delta\Psi$, independently of the first
three coefficients.

For size four use
\[
D=\begin{pmatrix}0&0&1&1\\0&1&0&0\\-1&0&-1&1\\0&0&1&0\end{pmatrix},
\quad E=\begin{pmatrix}0&-1&1&0\\1&0&1&0\\0&0&0&0\\-1&0&0&0\end{pmatrix},
\quad A=E_{24}.
\]
Then $\det P=3$ and $\Psi=E_{21}-E_{23}+2E_{24}$.
A full $16\times16$ differential minor of $\Psi$ is $-60$.
Section~\ref{sec:psi-four-kernel} gives the columns and proves their
independence by a sequence of homogeneous linear equations.
Since the differential of a restriction is a restriction of the full
differential, this gives a smooth rank-one square-zero value of
$\mathcal F$ for every $\delta\ne0$. The argument of
Lemma~\ref{w6draft:four:open} applies to $\mathcal F$, which is linear in $A$ and
therefore has a cone as its restricted image.

For scalar targets choose $UV=qVU$, $U^n=V^n=I$, and
$D=U$, $E=V$, $A=B=U^{-1}V^{-1}$. Exact multiplication yields
\[
\Psi(D,E,A)=\frac{3(q-1)^4}{q}I,
\qquad
\mathcal F(D,E,A,A)=\frac{6\delta(q-1)^4}{q}I.
\]
This is nonzero for a primitive $n$th root with $n\ge2$, and
$P=(1-q^{-1})UV$ is invertible. Scaling $B$ gives every scalar target,
including zero, while $P$ stays invertible.
\end{proof}

\begin{lemma}\label{w6draft:four:scalar-compression}
Every matrix of size $n\ge4$ is similar to a block matrix whose first
$2\times2$ diagonal block is scalar.
\end{lemma}
\begin{proof}
If the minimal polynomial has degree at least four, choose
$u,Tu,T^2u,T^3u$ independent. Let $U=\langle u,T^2u\rangle$ and
choose a complement containing $Tu,T^3u$. The compression is zero.
If the degree is three, take an invariant cyclic summand of dimension
three, a cyclic vector $u$ in it, and an eigenvector $w$ of eigenvalue
$\lambda$ in its invariant complement. The latter exists since $n\ge4$.
On $\langle u,w\rangle$ choose a complement containing
$Tu-\lambda u$; the compression is $\lambda I_2$.
If the degree is at most two, an eigenspace has dimension at least two:
this is immediate in the semisimple case, while for
$(T-\lambda I)^2=0$ the kernel has dimension at least $\lceil n/2\rceil$.
Any two-dimensional subspace of that eigenspace works.
\end{proof}

\begin{lemma}\label{w6draft:four:delta-block}
Suppose the diagonal blocks of a target have been attained by
$\mathcal F$ with the corresponding $P_i$ invertible. Then the off-diagonal
blocks can also be attained, provided $\delta\ne0$.
\end{lemma}
\begin{proof}
Use block diagonal $D,E,B$ and solve in the independent blocks of $A$.
If $(\alpha,\beta,\gamma)\ne0$, the proof of Lemma~\ref{w6draft:four:block}
still applies: central shifts of each $B_i$ do not change the
$\mathcal T$ contribution to any rectangular $A_{ij}$ equation, since
$R=[E,B]$ and $S=[D,B]$ remain unchanged.

It remains to treat the pure $\delta\mathcal T$ case. On diagonal blocks
replace $B_i$ by $B_i-r_iD_i$. This preserves $\mathcal T$, since
$R_i\mapsto R_i+r_iP_i$, $S_i$ is unchanged, and $s_3(P_i,Q_i,P_i)=0$.
Now shift $D_i$ by $d_iI$. These shifts also preserve all diagonal values.
For a rectangular block $X=A_{ij}$ the coefficient of $d_i-d_j$,
apart from the nonzero factor $\delta$, is
\[
K_{ij}(X)=P_iXR_j-R_iXP_j+[R_i,P_i]X+X[R_j,P_j].
\]
After the preceding shear this becomes
\[
K_{ij}^{(0)}(X)+(r_j-r_i)P_iXP_j.
\]
Since $P_i,P_j$ are invertible, its determinant is a nonzero polynomial
in $r_j-r_i$. Choose all $r_i$ simultaneously so that all these operators
are invertible. Then choose the $d_i$ outside the finitely many zero
sets of the full rectangular determinants, whose top coefficients are
nonzero. Solve all equations independently. The commutators $P_i$
have remained invertible throughout.
\end{proof}

\subsection{A flat point in size three}
\begin{lemma}\label{w6draft:four:delta-three}
Put
\[
 a=(D,E,A)=(E_{13}-E_{21},\ E_{12}+E_{31}-E_{33},\ E_{12}).
\]
Then $\det[D,E]=2$ and $\Psi(a)=-E_{32}=:N$.
The morphism $\Psi:M_3(K)^3\to M_3(K)$ is flat at $a$.
Consequently its image on $\det[D,E]\ne0$ contains a Zariski-open
neighborhood of $N$.
\end{lemma}
\begin{proof}
At this tuple we have
\[
 P=2E_{11}-E_{13}-E_{22}-E_{33},\qquad
 Q=E_{11}-E_{22},\qquad R=E_{32}.
\]
Direct multiplication gives $\det P=2$ and $\Psi(a)=N$.
Let $\pi:M_3\to K^8$ delete the $(2,3)$ coordinate and put
$\ell(Y)=Y_{21}+Y_{23}$. Then $(\pi,\ell)$ is a linear isomorphism.
Write $g=\pi\Psi$ and $h=\ell\Psi$.

We first show that $\operatorname{im}d\Psi_a=\ker\ell$.
Put $C_0=E_{12}+E_{32}$, so that $\ell(Y)=\tr(C_0Y)$.
The trace gradients of $\ell(s_3(P,Q,R))$ at this tuple, with respect
to $P,Q,R$, are respectively $0,0,C_0$. For example, the first is
\[
 [Q,R]C_0+C_0[Q,R]+QC_0R-RC_0Q,
\]
and the other two are obtained cyclically. Since
$[C_0,E]=[C_0,A]=0$, differentiation of $R=[E,A]$ gives $dh_a=0$.
Thus $\operatorname{im}d\Psi_a\subseteq\ker\ell$.
Conjugation equivariance gives
\[
 \mathcal O=[M_3,N]
 =\langle E_{12},E_{31},E_{32},E_{22}-E_{33}\rangle
 \subseteq\operatorname{im}d\Psi_a.
\]
Four further derivative values are
\[
\begin{array}{c|c}
 \text{input variation}&d\Psi_a\text{ of that variation}\\\hline
 \dot E=E_{13}&-2E_{22}-E_{33}\\
 \dot E=E_{23}&E_{13}\\
 \dot A=E_{11}&E_{11}-3E_{12}-E_{22}+3E_{31}\\
 \dot A=E_{23}&-E_{13}+E_{21}-E_{23}.
\end{array}
\]
Their classes form a basis of $\ker\ell/\mathcal O$: they supply
successively the remaining $E_{22},E_{33}$ direction, $E_{13}$,
the $E_{11}$ direction, and $E_{21}-E_{23}$. In the first step the
two diagonal coefficient vectors have determinant $-3\ne0$.
It follows that $d\Psi_a$ has rank eight and $g$ is smooth at $a$.

Consider the two triples
\[
\begin{split}
 u&=\left(\frac32E_{23},-E_{11}-\frac12E_{13},-E_{11}+E_{22}\right),\\
 v&=\left(-\frac{15}{8}E_{23},\frac{13}{8}E_{13}
                  +\frac12E_{23},\frac54E_{11}\right).
\end{split}
\]
Matrix multiplication gives
\[
\begin{gathered}
 \Psi(a+tu+t^2v)=N+t^3
 \begin{pmatrix}
 5/8&0&1/8\\3/2&-15/4&-1/2\\0&0&-5/2
 \end{pmatrix}+O(t^4),\\
 h(a+tu+t^2v)=t^3+O(t^4).
\end{gathered}
\]
Choose eight fixed linear input directions on which $dg_a$ is
invertible, and complete them to affine coordinates on $M_3^3$.
The formal implicit function theorem corrects these eight coordinates
by $O(t^3)$ to give a formal curve $\widehat a(t)$ with
$g(\widehat a(t))=g(a)$. Since $dh_a=0$, this correction changes
$h$ only by $O(t^4)$. Thus $h(\widehat a(t))=t^3+O(t^4)$.

The local ring of $g^{-1}(g(a))$ at $a$ is regular of dimension
$27-8=19$. The formal curve shows that $h$ is nonzero in its
completion, and hence in the local ring itself. Also $h(a)=0$.
This nonzero nonunit in a regular local domain cuts the dimension
down to $18=27-9$. Since $(\pi,\ell)$ is a target-coordinate
isomorphism, this quotient is the local fiber of $\Psi$ over $N$.
Miracle flatness~\cite{miracle} therefore implies that $\Psi$ is flat
at $a$. Restrict to its open flat locus and to $\det[D,E]\ne0$.
A flat morphism locally of finite presentation is open~\cite{flatopen},
so its image contains an open neighborhood of $N$.
Every nonempty fiber over a $K$-point has a $K$-point, since $K$ is
algebraically closed. This is therefore a neighborhood of actual values.
All displayed data and calculations are rational, so the argument
holds over every algebraically closed field of characteristic zero.
\end{proof}

\begin{proposition}\label{w6draft:four:delta-three-full}
For $n=3$ and every $\delta\ne0$, independently of $\alpha,\beta,\gamma$,
\[
\{\mathcal F_{\alpha,\beta,\gamma,\delta}(D,E,A,B):\det[D,E]\ne0\}
=M_3(K).
\]
\end{proposition}
\begin{proof}
On $B=A$, the first three summands vanish and
$\mathcal F=2\delta\Psi$. Lemma~\ref{w6draft:four:delta-three} puts an
open neighborhood of $2\delta N$ in the restricted image of
$\mathcal F$. This image is invariant under simultaneous conjugation
and under scalar multiplication, by scaling the independent input $B$.
The degeneration in the proof of Lemma~\ref{w6draft:four:open} therefore
gives every nonscalar target. The clock substitution in
Lemma~\ref{w6draft:four:delta-bases} gives every scalar target, also with
$P$ invertible.
\end{proof}

\begin{proposition}\label{w6draft:four:delta-all}
If $\delta\ne0$, then for every $n\ge3$,
\[
\{\mathcal F_{\alpha,\beta,\gamma,\delta}(D,E,A,B):\det P\ne0\}
=\Mat_n(K).
\]
\end{proposition}
\begin{proof}
The base sizes three and four are Proposition~\ref{w6draft:four:delta-three-full}
and Lemma~\ref{w6draft:four:delta-bases}.
For $n\ge5$, apply Lemma~\ref{w6draft:four:scalar-compression}.
The scalar block of size two is attained by the clock substitution
in Lemma~\ref{w6draft:four:delta-bases}; at $q=-1$ its value is
$-96\delta I_2$, and scaling $B$ supplies the prescribed scalar.
The complementary block of size $n-2\ge3$ is attained by induction.
All input commutators are invertible.
Lemma~\ref{w6draft:four:delta-block} supplies the rectangular blocks.
Undo the similarity of the target.
\end{proof}

\subsection{Proof of the classification}
\begin{proof}[Proof of Theorem~\ref{w6draft:four:classification}]
The zero coefficient vector gives the zero polynomial. When $\delta=0$
and $\alpha+\beta+\gamma=0$, Lemma~\ref{w6draft:four:tracezero} proves the stated
trace-zero image for every nonzero coefficient vector. When $\delta=0$
and the sum is nonzero, use Theorem~\ref{w6draft:four:main} if $\gamma\ne0$ and
Lemma~\ref{w6draft:four:gamma-zero} otherwise. Proposition~\ref{w6draft:four:delta-all} handles
$\delta\ne0$. All statements preserve $\det P\ne0$.
This includes every coefficient vector in size three as well.
\end{proof}

We have $\tr\mathcal T=3\tr(P[Q,R]+P[S,T])$.
The first trace functional $\tr(PL)$ changes sign under $A\leftrightarrow B$,
whereas $\tr\mathcal T$ is unchanged. Both are nonzero on $\Mat_n$
for $n\ge3$ by the two clock evaluations. Thus they are independent, and
the trace-zero locus is $\delta=0$, $\alpha+\beta+\gamma=0$.

The remaining parameter calculations are explicit in
Section~\ref{sec:two-normalized-pencils}; the size-four alternating
map is treated in Section~\ref{sec:psi-four-kernel}. The commutator
branch is covered by the uniform band calculation in
Lemma~\ref{w6draft:four:commutator-uniform}, and the size-three
alternating map by the normal cubic and flatness argument above.

\section{Cubic values with one common hollow basis}\label{w6draft:w6draft:common-cubics}
The following result on a common diagonal will be used in the collision
argument.

\begin{theorem}\label{w6draft:cubic}
Let $n\ge3$, and write
\[
\begin{gathered}
 q(x,y,z)=a xyz+b xzy+c yxz+d yzx+e zxy+\ell zyx,\\
 A=a+d+e,\qquad B=b+c+\ell.
\end{gathered}
\]
Then the set of single evaluations on three traceless matrices is
\[
 q(\slm_n^3)=
 \begin{cases}
 \{0\},&q=0,\\
 \slm_n,&q\ne0,\ A=B=0,\\
 M_n,&(A,B)\ne(0,0).
 \end{cases}
\]
Consequently the same classification holds for
\[
 F_q=q(P,Q,R),\qquad
 P=[x_1,x_2],\quad Q=[x_3,x_4],\quad R=[x_5,x_6].
\]
The same classification also holds for the shared-factor map
\[
 H_q(D,X,Y,Z)=q([D,X],[D,Y],[D,Z]).
\]
For every nonzero $q$, this map has an actual nonzero rank-one
square-zero value with differential onto $\slm_n$ if $A=B=0$, and onto
$M_n$ otherwise. Thus the common factor imposes no additional image
restriction for a cubic, in any size $n\ge3$.
\end{theorem}
\begin{proof}
Put $D=\operatorname{diag}(d_i)$ and $E=\operatorname{diag}(e_i)$.
The multiplier of the first-slot map on $E_{ij}$ is
\[
 p_{ij}=(a+b)d_je_j+c d_ie_j+e e_id_j+(d+\ell)d_ie_i.
\]
Here the coefficient $e$ in the third summand is the coefficient of $zxy$;
the subscripts distinguish the diagonal entries of $E$.
If this four-variable polynomial vanishes identically, then
$b=-a$, $c=e=0$, $\ell=-d$, so
\[
 q(x,y,z)=a x[y,z]+d[y,z]x.
\]
Its second-slot multiplier at $(D,X,E)$ is
$(a d_i+d d_j)(e_j-e_i)$, which is nonzero unless $a=d=0$.
Thus every nonzero $q$ has an active slot with a nonzero multiplier.
Relabel the variables so that this is the first slot, and relabel the
coefficients accordingly. This preserves the condition $A=B=0$.

For $n\ge3$, the projection from traceless diagonal matrices to any two
specified diagonal entries is onto $K^2$. Therefore each $p_{ij}$,
$i\ne j$, remains a nonzero polynomial after imposing
$\sum d_i=\sum e_i=0$. The product of these polynomials is nonzero on
the affine space of two traceless diagonal matrices. Choose $D,E$ there
with every $p_{ij}\ne0$. The first-slot map on hollow matrices is then
onto the hollow matrices, so hollow similarity gives
$\slm_n\subseteq q(\slm_n^3)$.
Cyclicity of trace gives
\[
 \tr q(X,Y,Z)=A\tr(XYZ)+B\tr(XZY).
\]
This proves the trace-zero case, including equality rather than just
containment. The reverse implication for trace vanishing follows by
using the triples $(E_{12},E_{23},E_{31})$ and
$(E_{12},E_{31},E_{23})$, all of whose entries are traceless.

Now assume $(A,B)\ne(0,0)$ and put $S=A+B$.
Let $X=\sum_{j=2}^nE_{1j}$. At the traceless input $(X,D,E)$ the value
\[
 N'=q(X,D,E)=\sum_{j=2}^np_{1j}E_{1j}
\]
is nonzero rank-one square-zero. The first-slot derivative contains every
hollow matrix. Simultaneous conjugation gives all $[H,N']$ in the
restricted differential image. Modulo hollow matrices, $H=E_{j1}$ gives
$p_{1j}(E_{jj}-E_{11})$. Hence this differential image contains $\slm_n$.
All these are legitimate tangent directions to $\slm_n^3$.

If $S\ne0$, additionally choose $D,E$ so that $d_1e_1\ne d_2e_2$.
This is a nonempty open condition on the same parameter space (for
example use diagonal entries $(1,0,-1,0,\ldots)$ for both matrices).
Variation of $X$ by $E_{11}-E_{22}$ has output trace
$S(d_1e_1-d_2e_2)\ne0$.
If $S=0$, then $A=-B\ne0$ and $\tr q=A\tr(X[Y,Z])$.
Additionally choose $e_1\ne e_2$; variation of $Y$ by $E_{21}$ has
output trace $A(e_1-e_2)\ne0$.
In either case the differential of
$q:\slm_n^3\to M_n$ has rank $n^2$ at $(X,D,E)$.
Smoothness produces an open image neighborhood of $N'$.
The conjugation-and-scaling argument in Lemma~\ref{w6draft:geometry-local} consequently
puts every nonscalar matrix in $q(\slm_n^3)$.

Scalars can be obtained explicitly. If $S\ne0$, let $T$ be the cyclic
permutation matrix of size $n$. The three matrices $T,T,T^{-2}$ are
traceless for $n\ge3$, commute, and have product $I$; their value is $SI$.
If $S=0$, choose Weyl matrices $U,V$ with $UV=\zeta VU$, where $\zeta$
is a primitive $n$th root of unity. The matrices $U,V,(UV)^{-1}$ are
traceless, the three cyclic words have value $I$, and the three reversed
words have value $\zeta^{-1}I$. Thus the value is
$A(1-\zeta^{-1})I\ne0$. Scaling one input gives every scalar.
This proves the restricted cubic classification.

Finally every traceless matrix is a commutator: after making it hollow
by similarity, fix a diagonal $H=\operatorname{diag}(h_i)$ with distinct
entries and solve $[H,Z]=C$ by $Z_{ij}=C_{ij}/(h_i-h_j)$ for $i\ne j$.
The three pairs of variables are disjoint, so the three commutators can
be prescribed independently in one six-tuple. Hence
$F_q(M_n^6)=q(\slm_n^3)$, as required for independent pairs.
The shared-factor assertion is proved after Lemmas~\ref{w6draft:common-pair}
and~\ref{w6draft:star-seed}; it needs compatible common-commutator inputs,
which are not furnished by three independent commutator realizations.
\end{proof}

\subsection{Compatible common-commutator lifts}
\begin{lemma}
\label{w6draft:common-pair}
Let $(a,b,c)\ne0$, $P=[D,E]$, $Q=[D,B]$, and
\[
 F=aP^2Q+bPQP+cQP^2,\qquad S=a+b+c.
\]
For every $n\ge3$, $F$ has a rank-one square-zero value with differential
onto $\slm_n$ if $S=0$, and onto $M_n$ if $S\ne0$.
Consequently its actual image is respectively $\slm_n$ or $M_n$.
\end{lemma}
\begin{proof}
First regard $P,Q$ as independent traceless inputs. Choose
$P=\operatorname{diag}(p_1,\ldots,p_n)$ generically subject to
$\sum p_i=0$. We require $p_i\ne0$, all $p_i^2$ distinct, and
\[
 k_{ij}=ap_i^2+bp_ip_j+cp_j^2\ne0\quad(i\ne j).
\]
These are nonempty open conditions: any two coordinates on the
trace-zero diagonal hyperplane are independent for $n\ge3$.
Put $Q=uv$, where $u=e_1$ and $v=(0,v_2,\ldots,v_n)$ with all
$v_j\ne0$. Then
\[
 F(P,Q)=N=\sum_{j=2}^nk_{1j}v_jE_{1j}.
\]
The $Q$ derivative gives every hollow matrix. Conjugation of $N$ gives
all traceless diagonal directions modulo the hollow matrices. If
$S\ne0$, a traceless diagonal variation of $Q$ also gives a nonzero
trace, since $\tr F=S\tr(P^2Q)$ and the $p_i^2$ are not all equal.
This proves the desired differential assertion for independent $P,Q$.

We realize this pair as common commutators so that
\[
 \kappa:(D,E,B)\longmapsto([D,E],[D,B])
\]
is a submersion onto $\slm_n^2$. Set $V=\ker v$ and choose
\[
 w_1=0,\quad
 w_2=\frac{-p_3}{v_2(p_2-p_3)},\quad
 w_3=\frac{p_2}{v_3(p_2-p_3)},\quad w_j=0\ (j\ge4).
\]
Thus $vw=1$ and $vPw=0$. Relative to $K w\oplus V$, the first diagonal
entry of $P$ is zero and its compression
$A=(I-wv)P|_V$ is traceless. Its characteristic polynomial is
\[
 \det(t-A)=(t-p_2-p_3)\prod_{j\ne2,3}(t-p_j).
\]
For generic $\boldsymbol p$ these roots are distinct. The vectors $u$
and $Pw$ are eigenvectors of $A$ with eigenvalues $p_1$ and $p_2+p_3$.
Also $\phi=vP|_V\ne0$ and $\phi(Pw)=-p_2p_3\ne0$.
Choose an eigenbasis of $A$ and apply the Fourier matrix of order
$n-1$. Its diagonal becomes zero. Both $u$ and $Pw$ now have all
coordinates nonzero. Generic rescaling of the eigenvectors makes
$\phi$ nonzero on every new basis vector. Moreover all off-diagonal
entries of $A$ are nonzero for generic eigenvalues: they are the
nonconstant Fourier coefficients of its generic trace-zero spectrum.
Consequently, in this basis, $P$ is hollow with every off-diagonal
entry nonzero, and $Q$ has only a first column, all of whose entries
below the diagonal are nonzero.

Take $D$ diagonal with any distinct entries in this basis, and solve
$[D,E]=P$, $[D,B]=Q$ entrywise. To verify smooth lifting, let
$(L,M)$ annihilate $d\kappa$ under the trace pairing. Variation of $E,B$
forces $L,M$ to commute with $D$, hence they are diagonal. Variation of
$D$ gives
\[
 [E,L]+[B,M]=0.
\]
The first row, using $E_{1j}\ne0$ and $B_{1j}=0$ for $j>1$, forces
all diagonal entries of $L$ to agree. The first column, using
$B_{j1}\ne0$, then forces all entries of $M$ to agree. Scalars are zero
in the dual of $\slm_n$, so $d\kappa$ is onto. Thus the preceding
differential assertion holds at a realization of the pair by common
commutators.

For $S=0$ the local characterization in $\slm_n$ gives the whole
trace-zero space. For $S\ne0$ it gives every nonscalar matrix. To include
scalars, take $P=\operatorname{diag}(1,\zeta,\ldots,\zeta^{n-1})$ and
$Q=P^{-2}$, where $\zeta$ is a primitive $n$th root. Both are traceless
for $n\ge3$ and $F(P,Q)=SI$. The same Fourier basis makes both hollow,
so they are common commutators with a regular diagonal $D$. Scaling
$B$ gives all scalars.
\end{proof}

\begin{lemma}
\label{w6draft:star-seed}
For every $n\ge3$ the polynomial
\[
 V(D,E,A,B)=s_3([D,E],[D,A],[D,B])
\]
has an actual nonzero rank-one square-zero value with differential rank
$n^2$.
\end{lemma}
\begin{proof}
Put $k=n-1$. In the lower $k\times k$ corner take
\[
 Y=\sum_{i=1}^{k-1}E_{i,i+1},\qquad
 Z=\sum_{i=1}^{k-1}z_iE_{i+1,i},\qquad
 H=[Y,Z]=\operatorname{diag}(h_i),\quad h_i=z_i-z_{i-1},
\]
where $z_0=z_k=0$. Embed them in $M_n$ with first row and column zero,
and put $X=\sum_{j=2}^nE_{1j}$. Choose the $z_i$ generically so every
$h_i\ne0$. Then $s_3(X,Y,Z)=XH=N$ is rank-one square-zero with every
entry of its first row outside the diagonal nonzero. A diagonal $D$
with distinct entries realizes $X,Y,Z$ independently as $[D,E]$,
$[D,A]$ and $[D,B]$.

For a hollow variation $U$ of $X$ the derivative is
\[
 L(U)=UH+HU+ZUY-YUZ.
\]
Its first row and column are arbitrary. On the $r$th upper diagonal in
the lower corner its matrix is tridiagonal, of size $k-r$, with
\[
 (L_r)_{ii}=h_i+h_{i+r},\qquad
 (L_r)_{i,i-1}=z_{i-1},\qquad (L_r)_{i,i+1}=-z_{i+r}.
\]
For $r\ge2$ this matrix is generically invertible. Indeed set
$z_i=t^i$. The diagonal entry has leading degree $i+r$ except at the
last position, where it has leading degree $k-1$ and negative leading
coefficient. In the tridiagonal determinant every adjacent transposition
has strictly smaller degree than the two corresponding diagonal terms.
Thus the diagonal product is the unique highest-degree term.
For $r=1$ the row sums vanish, while its upper-left minor of size
$k-2$ has a nonzero leading diagonal product. Hence its rank is $k-2$.
The nonzero upper and lower off-diagonal entries force both endpoints
of a left null vector to be nonzero. The lower diagonals have the same
ranks: the weighted transpose interchanging $Y$ and $Z$ intertwines $L$.

It remains to fill one cokernel direction on each first off-diagonal
of the lower corner. A variation of $Y$ by the last matrix unit in the
first column gives $-e_k xZ$ in that corner, where $x=(1,\ldots,1)$.
It has only a last row, zero diagonal, and nonzero last subdiagonal
entry. A variation of $Z$ by the first matrix unit in the first column
gives $e_1xY$, with only a first row, zero diagonal, and nonzero first
superdiagonal entry. These fill the two cokernels. All hollow matrices
are therefore in the differential image. Conjugation of $N$ supplies
all traceless diagonal directions. Finally, varying $Z$ by the second
matrix unit in the first column gives trace $3x_1=3\ne0$.
All these are permitted common-commutator variations or simultaneous
conjugation directions in the original inputs, so $dV$ is onto $M_n$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{w6draft:cubic}: shared-factor cubics]
Write $S=A+B$, with $A,B$ the two cyclic coefficient sums of $q$.
If all three pair identifications in $q$ vanish as polynomials,
polarization makes $q$ antisymmetric in every pair of variables.
Thus $q$ is a multiple of $s_3$. For a nonzero multiple,
Lemma~\ref{w6draft:star-seed} gives the asserted full-rank nilpotent point.

Otherwise relabel the cubic slots so that
\[
 J(P,Q)=q(P,P,Q)=a'P^2Q+b'PQP+c'QP^2\ne0.
\]
The sum $a'+b'+c'$ is $S$. Lemma~\ref{w6draft:common-pair} supplies an actual
common-commutator point $P=[D,E]$, $Q=[D,B_0]$, with nilpotent value
$N=J(P,Q)$, and the required differential if either $S\ne0$ or
$A=B=0$. Its tangent directions are also tangent directions of $H_q$
on the subspace where the first two commutator inputs agree.

The only remaining case is $S=0$ and $A=-B\ne0$.
Retain the smooth common-commutator realization from
Lemma~\ref{w6draft:common-pair}. Before its change of basis, $P$ is diagonal
with distinct entries and $Q=e_1(0,v_2,\ldots,v_n)$, all $v_j\ne0$.
Therefore $[P,Q]$ is nonzero rank-one nilpotent.
The common factor $D$ is regular semisimple, so
\[
 K=[[P,Q],D]\ne0:
\]
a matrix commuting with $D$ is diagonal in its eigenbasis and cannot
be nonzero nilpotent. At the actual shared-factor input
$(D,X,Y,Z)=(D,E,E,B_0)$ the value is already $N$.
The restricted map $J$ gives all $\slm_n$ tangent directions there.
Independently vary the first input $X$ by $L$. Cyclicity gives
\[
 \tr q([D,L],P,Q)
   =A\tr([D,L][P,Q])=A\tr(LK).
\]
This is a nonzero linear functional of $L$. Hence the differential of
$H_q$ at this same actual point is onto $M_n$. No separate realizations
of its trace and traceless parts have been combined.

The image of $H_q$ is conjugation invariant and conical, by scaling
one of $X,Y,Z$. The degeneration in Lemma~\ref{w6draft:geometry-local}, applied to
the obtained open neighborhood of $N$, therefore gives every
nonscalar target in $\slm_n$ or $M_n$, respectively.

For completeness all scalars in the traceful case have a common-factor
realization as well. Take a primitive $n$th root $\zeta$, the cyclic
shift $T$, and a diagonal $\Lambda$ with $T\Lambda=\zeta\Lambda T$.
Set
\[
 U=T,\qquad V=\Lambda T,\qquad W=(UV)^{-1}.
\]
Their cyclic offsets are $1,1,-2$, all nonzero modulo $n\ge3$.
Thus all three are hollow in this same basis. The cyclic cubic words
are $I$, and the reversed words are $\zeta^{-1}I$, giving
\[
 q(U,V,W)=(A+\zeta^{-1}B)I.
\]
At least one of the two distinct primitive roots $\zeta,\zeta^{-1}$
makes the coefficient nonzero when $(A,B)\ne(0,0)$.
For any regular diagonal $D$, solve $[D,X]=U$, $[D,Y]=V$ and
$[D,Z]=W$ entrywise. Scaling $X$ gives all scalars in one shared-factor
evaluation. Together with the trace-zero identity when $A=B=0$, this
completes the common-$D$ classification in every size $n\ge3$.
\end{proof}

\subsection{Values on hollow matrices in one basis}

\begin{corollary}
\label{w6draft:merge145:hollow:thm:cubic}
Let $n\ge3$ and $V_n=\{A\in M_n:A_{ii}=0\text{ for every }i\}$.
For a nonzero multilinear cubic $g$, the similarity saturation of
$g(V_n^3)$ is $\slm_n$ if $g$ is identically traceless, and $M_n$ otherwise.
In particular every traceless target is similar to one actual value on
three matrices hollow in the same basis.
\end{corollary}
\begin{proof}
Apply the shared-factor construction in Theorem~\ref{w6draft:cubic}.
Its proof gives a smooth nonzero rank-one nilpotent value with the
common input $D$ regular semisimple: this is explicit in
Lemmas~\ref{w6draft:common-pair} and~\ref{w6draft:star-seed}.
Restricting the input space to the open locus where $D$ is regular
semisimple preserves smoothness and hence the image neighborhood.
This restricted image remains conjugation invariant and conical,
with scaling performed in $X$, not in $D$. The local degeneration
therefore gives every nonscalar target in the appropriate space.
The scalar construction in the proof of Theorem~\ref{w6draft:cubic} also uses
regular diagonal $D$. Diagonalizing $D$ makes each of
$[D,X],[D,Y],[D,Z]$ hollow in one common basis. Conversely, any three
hollow matrices have these three commutator realizations for any
fixed regular diagonal $D$. This proves precisely the stated saturated
image, including the scalar targets in the traceful case.
There is no reliance on an ordinary unrestricted cubic image theorem.
\end{proof}

\begin{corollary}\label{w6draft:merge145:hollow:cor:delta3}
For any fixed regular diagonal $D$ and $n\ge3$, the similarity saturation
of $g([D,A],[D,B],[D,C])$ has the same full-target classification.
\end{corollary}
\begin{proof}
For fixed regular diagonal $D$, the map $\ad_D:V_n\to V_n$ is an
isomorphism. Apply the preceding corollary; simultaneous similarity
conjugates all inputs, including $D$.
\end{proof}

\section{Double collisions and products of three commutators}
\subsection{Repeated variables and coefficient detection}
\begin{proposition}\label{w6draft:repetition:dominance}
Let $W$ be an $S_m$-submodule of the multilinear free associative
component or its cyclic-word quotient, and write
\[
 W=\bigoplus_{\lambda\vdash m}S^\lambda\otimes M_\lambda.
\]
For a partition $\mu\vdash m$ and a set partition $\mathcal P$ of
type $\mu$, let $T_{\mathcal P}$ identify the variables in each block
of $\mathcal P$. Then
\[
 \bigcap_{\mathcal P\text{ of type }\mu}\ker T_{\mathcal P}
 =\bigoplus_{\lambda\not\unrhd\mu}S^\lambda\otimes M_\lambda,
\]
where $\lambda\unrhd\mu$ denotes dominance of partitions.
\end{proposition}
\begin{proof}
Let $H_{\mathcal P}$ permute the variables within the blocks of
$\mathcal P$, and let
$e_{\mathcal P}=|H_{\mathcal P}|^{-1}\sum_{h\in H_{\mathcal P}}h$.
Complete polarization, separately in the repeated letters, gives
\[
 T_{\mathcal P}(w)=0\quad\Longleftrightarrow\quad
 e_{\mathcal P}w=0.
\]
Substitution and polarization descend to cyclic words, so this
argument applies to both stated spaces. The intersection over all
conjugates is an $S_m$-submodule. On a simple module $S^\lambda$ it
is the whole module precisely when
$(S^\lambda)^{H_{\mathcal P}}=0$, and is zero otherwise. By Young's
rule this invariant space has dimension $K_{\lambda\mu}$, which is
nonzero precisely when $\lambda\unrhd\mu$; see \cite{merge:Fulton}.
The group algebra acts trivially on the multiplicity factor.
Equivalently, its two-sided ideal generated by $e_{\mathcal P}$ is
the whole matrix algebra on each detected simple factor. The same
conclusion therefore holds with arbitrary multiplicities.
\end{proof}

\subsection{Arbitrary mixtures of three pair commutators}
\label{w6draft:sec:W6}
Write $W_6$ for the span of the ninety ordered products of three disjoint
pair commutators. The result of this section applies to one arbitrary
linear combination of all ninety products. Define
\[
 \mathcal K=\bigcap_{\sigma}\ker(R_\sigma|_{W_6}),
 \qquad R_\sigma P=P(D,D,E,E,A,B),
\]
where $\sigma$ runs over the forty-five choices of two disjoint pairs,
with the remaining variables relabelled $A,B$.

\begin{theorem}
\label{w6draft:W6-mixed}
For every $P\in W_6$ and $n\ge3$, the actual image is
\[
 \Val_n(P)=\begin{cases}
 \{0\},&P=0\text{ or }(n=3\text{ and }P\in Ks_6),\\
 \slm_n(K),&\pi P=0\text{ and }P\text{ is not an identity of }M_n,\\
 M_n(K),&\pi P\ne0.
 \end{cases}
\]
All coefficients across the fifteen pairings and six factor orders
are arbitrary. The double-collision kernel satisfies
\[
 \dim\mathcal K=11,\quad\pi\mathcal K=0,\qquad
 \mathcal K\simeq 2S^{(2,1,1,1,1)}\oplus S^{(1,1,1,1,1,1)}.
\]
Its last summand is $Ks_6$: it is an identity for $n=3$, and every
nonzero member has image $\slm_n$ for $n\ge4$.
\end{theorem}
The proof uses Lemmas~\ref{w6draft:common-pair} and~\ref{w6draft:star-seed}, together
with the collision constructions below. No image assertion is inferred
by adding separately obtained polynomial values.

We repeatedly use the following parameter observation. Suppose $F_t$ is
polynomial in $t$ and its matrix inputs, $F_0(a)=N$, and $d(F_0)_a$ is
onto a target vector space. The map $(t,x)\mapsto(t,F_t(x))$ is smooth at
$(0,a)$. Restrict its source to the open set of surjective matrix
Jacobians. Its image contains an open neighborhood of $(0,N)$, hence
contains $(t,N)$ for some $t\ne0$. Thus $F_t$ has an actual full-rank
point over $N$. The original map therefore has such a point if, for $t\ne0$, $F_t$
is obtained from it by invertible input transformations
and invertible output transformations fixing $N$.

\begin{lemma}
\label{w6draft:fifteen}
Every double collision of a member of $W_6$ lies in the span
\[
 \mathcal W=\langle P^2Z,PZP,ZP^2,\ \operatorname{perm}(P,Q,R),\
                         \operatorname{perm}(P,S,T)\rangle,
\]
with $P,Q,R,S,T,Z$ as in Theorem~\ref{w6draft:four:classification}. Every traceful member of
$\mathcal W$ has an open image neighborhood of a rank-one square-zero
matrix. Every nonzero trace-zero member has image $\slm_n$.
Both assertions hold for all $n\ge3$.
\end{lemma}
\begin{proof}
The displayed spanning property follows by listing the three possible
pairing types after the collision: two $P$ factors and $Z$, or one each
of $P,Q,R$, or one each of $P,S,T$. This is a fifteen-dimensional space.
For precision, write its coefficients as $a_0,a_1,a_2$ and $b_\tau,c_\tau$
for $\tau=123,132,213,231,312,321$.
The four substitutions $A=D,E$ and $B=D,E$ are common-factor cubics from
Lemma~\ref{w6draft:common-pair}. Their joint polynomial kernel is exactly
\[
 H=\alpha PL+\beta LP+\gamma C+\delta\mathcal T+\eta\mathcal U,
 \qquad \mathcal U=s_3(P,Q,R)-s_3(P,S,T).
\]
This assertion requires only coefficient elimination. The three
coefficients of each substituted cubic, with an irrelevant overall sign
suppressed in the third row, are
\[
\begin{array}{c|ccc}
 A=D&a_0-c_{132}-c_{312}&a_1-c_{123}-c_{321}&a_2-c_{213}-c_{231}\\
 A=E&a_0+b_{123}+b_{213}&a_1+b_{132}+b_{231}&a_2+b_{312}+b_{321}\\
 B=D&a_0+b_{132}+b_{312}&a_1+b_{123}+b_{321}&a_2+b_{213}+b_{231}\\
 B=E&-a_0+c_{123}+c_{213}&-a_1+c_{132}+c_{231}&-a_2+c_{312}+c_{321}
\end{array}
\]
Setting these entries to zero gives
$\alpha=(a_0+a_1-a_2)/2$, $\beta=(a_1+a_2-a_0)/2$,
$\gamma=(a_0+a_2-a_1)/2$, and two free alternating coefficients
$\delta+\eta$, $\delta-\eta$. This proves the stated kernel expression directly. It is
five-dimensional: the three trace functions of $PL,\mathcal T,\mathcal U$
are independent (as verified by the trace-coordinate matrix below),
while the coefficients of $DEDEAB$ and $DEDAEB$
separate $PL-LP$ and $C-PL$ by the matrix
$\left(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\right)$.
The same argument also verifies independence of the fifteen spanning products.

If all four polynomial substitutions vanish, use this kernel expression.
The first four terms are invariant under $E\mapsto E+tD$, while
\[
 \mathcal U(D,E+tD,A,B)=\mathcal U(D,E,A,B)+2tV(D,E,A,B).
\]
For $\eta\ne0$, Lemma~\ref{w6draft:star-seed} and the parameter observation
applied to $\varepsilon H(D,E+\varepsilon^{-1}D,A,B)$ give a full-rank
nilpotent point for $H$. For nonzero $\varepsilon$ the factor
$\varepsilon$ is absorbed by the invertible substitution $B\mapsto\varepsilon B$.
For $\eta=0$, Theorem~\ref{w6draft:four:classification} applies.
The trace-zero kernel members have $\eta=\delta=0$ and
$\alpha+\beta+\gamma=0$, so that theorem also proves their assertion.

Suppose now that one substituted polynomial is nonzero. If $H$ is
trace zero, the corresponding common-factor cubic is nonzero and trace
zero; Lemma~\ref{w6draft:common-pair} supplies every traceless target in the
image of $H$. If $H$ is traceful and one substitution is traceful, the
same lemma supplies a full-rank nilpotent point. It remains to consider
traceful $H$ for which all four substitutions are trace zero and at
least one is a nonzero polynomial. Relabel so that
\[
 J(D,E,B)=H(D,E,D,B)\ne0.
\]
This is a trace-zero common-factor cubic.

The five independent trace coordinates of $\mathcal W$ are
\[
 \tau_0=\tr P^2Z,\quad\tau_1=\tr PQR,\quad\tau_2=\tr PRQ,
 \quad\tau_3=\tr PST,\quad\tau_4=\tr PTS.
\]
Their independence can be checked by rotating $A$ to the front and
reading the coefficients of the remaining words
$DDEEB$, $DEDEB$, $DEDBE$, $DEBDE$, $DBDEE$. Their coefficient matrix is
\[
 \begin{pmatrix}
 0&0&-1&0&0\\ -1&0&1&0&0\\ 0&0&-1&1&0\\
 0&-1&0&-1&0\\ 0&0&0&0&1
 \end{pmatrix},\qquad\det=1.
\]
Write $h=\tr H=\sum k_i\tau_i$. The four trace-zero substitutions give
\[
 k_0+k_1+k_2=0,\qquad k_0-k_3-k_4=0.
\]
Let $K$ be the cyclic derivative with respect to $A$, so $h=\tr(AK)$.
Direct cyclic rotation gives
\[
 K=k_0[B,P^2]+k_1[RP,D]+k_2[PR,D]+k_3[PS,E]+k_4[SP,E].
\]
Choose the nilpotent seed for $J$ from Lemma~\ref{w6draft:common-pair}, retaining
its smooth lift, a hollow dense $P$, and a regular diagonal $D$ in the
common basis. Here $S=[D,B]$ is the rank-one matrix denoted $Q$ in that
lemma. The eigenvalues of $D$ remain freely selectable.

Put $\theta=k_0+k_1-k_3$. Replacing $E$ by $E+\lambda D$ leaves $P,S$ and the map $J(D,E,B)$ unchanged and changes $K$ by
\[
 \lambda\theta[[S,P],D].
\]
If $\theta\ne0$, this coefficient is nonzero: $[S,P]$ is a nonzero
rank-one nilpotent, and cannot commute with the regular semisimple $D$.
Thus one can arrange $K\ne0$ without changing the nilpotent value of $J$.

If $\theta=0$, the trace is a linear combination
$h=a\tr(PL)+b\tr\mathcal T$, with $(a,b)\ne(0,0)$.
Replacing $B$ by $B+\mu D^2$ still leaves $S$, hence $J$, unchanged.
The coefficient added to $K$ is
\[
 \mu\{a([D^2,P^2]+2[PDP,D])+3b[D,[D,P^2]]\}.
\]
It is nonzero for a generic choice of the diagonal entries $d_i$ of $D$.
Indeed the $(i,j)$ entry of the first summand, without $a$, is
\[
 (d_i-d_j)\sum_\ell(d_i+d_j-2d_\ell)P_{i\ell}P_{\ell j}.
\]
For $a\ne0$, choose distinct $i,j,\ell$; dense hollowness of $P$ makes
the coefficient of $d_\ell$ nonzero, while the second summand depends
only on $d_i,d_j$. For $a=0$, the simple spectrum of $P^2$ prevents it
from commuting with $D$: otherwise $P$, a polynomial in $P^2$, would be
both diagonal and hollow. Thus the second summand is nonzero. In either
case choose $\mu$ so that $K\ne0$. These diagonal shifts preserve the
smooth-lift first-row and first-column conditions of
Lemma~\ref{w6draft:common-pair}.

Return directly to the actual point $(D,E,A,B)=(D,E,D,B)$.
Its value is $J(D,E,B)=N$. Varying $D,E,B$ with $A=D$ gives all
$\slm_n$ tangent directions from $J$. An independent $A$ variation
$L$ has output trace $\tr(LK)$, which is nonzero for some $L$.
Consequently $dH$ at this same point is onto $M_n$.
This proves the remaining case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w6draft:W6-mixed}]
The ninety products form a basis: a word has a unique decomposition
into its ordered adjacent pairs, and each product has eight disjoint
word terms. As an $S_6$-module this is the multilinear part of
$(\bigwedge^2 V)^{\otimes3}$. The Pieri rule gives
\[
 W_6\simeq S^{(3,3)}\oplus2S^{(3,2,1)}\oplus3S^{(2,2,1,1)}
 \oplus S^{(3,1,1,1)}\oplus S^{(2,2,2)}
 \oplus2S^{(2,1,1,1,1)}\oplus S^{(1^6)}.
\]
Apply Proposition~\ref{w6draft:repetition:dominance} with pattern $(2,2,1,1)$.
In the displayed decomposition only $(2,1^4)$ and $(1^6)$ fail to
dominate this pattern. Thus the joint kernel consists exactly of
these summands. Their dimensions are $5$ and $1$, so
$\dim\mathcal K=2\cdot5+1=11$.

For completeness, its trace vanishing also has a direct cyclic-word
explanation. Modulo cyclic permutation of the three factors there are
thirty formal products. Each cyclic word of length six appears in
exactly two products, obtained by the two possible parities of adjacent
pair cuts. Their coefficient matrix is a signed incidence matrix on
thirty vertices. The graph is connected: the pair swaps and a one-place
cyclic shift generate $S_6$. Its kernel is therefore at most one-dimensional;
the alternating $s_6$ supplies that kernel. Equivalently, the trace
quotient is the cyclic-factor coinvariant space modulo $Ks_6$.
The elementary symmetric/exterior Pieri decompositions
\[
 \operatorname{Sym}^3(\bigwedge^2 V)
   =S_{(3,3)}V\oplus S_{(2,2,1,1)}V\oplus\bigwedge^6V,
 \qquad
 \bigwedge^3(\bigwedge^2 V)
   =S_{(3,1,1,1)}V\oplus S_{(2,2,2)}V
\]
then identify that quotient as
$S^{(3,3)}\oplus S^{(2,2,1,1)}\oplus S^{(3,1,1,1)}\oplus S^{(2,2,2)}$.
In particular $\pi\mathcal K=0$ and the cyclic rank is $5+9+10+5=29$.

If $\pi P\ne0$, some double collision $H$ has nonzero cyclic projection:
otherwise polarization in the trace quotient and the preceding Young
rule would put its cyclic class in a zero joint kernel. Such an $H$ has
an open image neighborhood at a rank-one nilpotent by
Lemma~\ref{w6draft:fifteen}. Its image is contained in that of the original
multilinear $P$. The local characterization, including its multilinear
scalar lemma, gives $\Val_n(P)=M_n$.
If $\pi P=0$ and $P\notin\mathcal K$, some double collision is nonzero
and trace zero. Lemma~\ref{w6draft:fifteen} gives $\slm_n$ in the image of $P$;
trace vanishing gives equality. Finally $S^{(1^6)}=Ks_6$ is an identity
of $M_3$ by Amitsur--Levitzki. The following subsections complete
$\mathcal K$ in size three and in every larger size.
\end{proof}

\subsubsection{Completion of the residual module in size three}
\label{w6draft:sec:residual3}
In this subsection only, index the variables by $0,\ldots,5$.
Let $\operatorname{Alt}_5$ mean the unnormalized signed sum over
permutations of $x_1,\ldots,x_5$, leaving $x_0$ fixed, and put
\begin{align*}
 F_1&=\operatorname{Alt}_5[x_0,x_1][x_2,x_3][x_4,x_5],\\
 F_2&=\operatorname{Alt}_5[x_2,x_3][x_0,x_1][x_4,x_5],\\
 F_3&=\operatorname{Alt}_5[x_2,x_3][x_4,x_5][x_0,x_1],\\
 A&=F_1-F_3,\qquad B=2F_2-F_1-F_3.
\end{align*}
Set $A_0=A$, $B_0=B$, and $A_s=-(0\ s)A$, $B_s=-(0\ s)B$
for $s>0$. These elements have
\[
 \sum_{s=0}^5A_s=\sum_{s=0}^5B_s=0,\qquad
 \mathcal K=\langle A_s,B_s:0\le s\le5\rangle\oplus Ks_6.
\]
To prove this basis description, observe that alternation
in five variables kills every double collision. The orbit of each
alternant is a quotient of the sign-twisted six-point permutation module.
The full alternating projections of $F_1,F_2,F_3$ agree, so $A,B$
have no sign component; the displayed sums vanish. Each nonzero orbit
therefore affords $S^{(2,1^4)}$. The two $S_5$-alternating vectors $A,B$
are linearly independent: their coefficients at the words $012345$ and
$120345$ are respectively $(4,-4)$ and $(0,8)$. They therefore generate
two different copies of that irreducible module. Together with $s_6$
their dimension is eleven, equal to $\dim\mathcal K$.

Since $s_6$ vanishes on $M_3$, it remains to consider
\[
 P_{a,b}=\sum_{s=0}^5a_sA_s+\sum_{s=0}^5b_sB_s.
\]
Adding a constant to all the $a_s$, or to all the $b_s$, does not change
this polynomial. Variable permutations act by the same permutation of
the coefficient indices and an overall sign.

First fix the five inputs in slots $1,\ldots,5$ to be
\[
 H,\ K,\ E_{12},\ E_{23},\ E_{31},
 \qquad H,K\text{ arbitrary traceless diagonal matrices}.
 \tag{C}
\]
The linear map in slot zero preserves every root space $KE_{ij}$.
Write $m_{ij}(H,K)$ for its multiplier. Expansion of the three
commutators, followed by alternation, gives the following exact
conditions for a multiplier to vanish identically in $H,K$:
\[
\begin{array}{c|l}
ij& m_{ij}\equiv0\text{ if and only if}\\\hline
12&a_0=a_3\\
23&a_0=a_4\\
31&a_0=a_5\\
13&a_1=a_2,\ b_1=b_2,\
 2a_0-a_2-a_3-a_4+a_5+3b_3-3b_4=0\\
21&a_1=a_2,\ b_1=b_2,\
 2a_0-a_2+a_3-a_4-a_5+3b_4-3b_5=0\\
32&a_1=a_2,\ b_1=b_2,\
 2a_0-a_2-a_3+a_4-a_5-3b_3+3b_5=0
\end{array}
\tag{C0}
\]
These are linear coefficient identities, not checks at a single choice
of $H,K$. For example, expand $H=h_1\operatorname{diag}(1,-1,0)
+h_2\operatorname{diag}(0,1,-1)$ and similarly $K$; each condition is
obtained by setting the four coefficients of $h_i k_j$ to zero.

Suppose the $a_s$ are not all equal. Select an $a$-value with minimum
multiplicity $r\le3$, put one of its indices in slot zero, and assign
the remaining indices to the five fixed slots as follows.
If $r=2$, put the other occurrence and an index with a different
$a$-value in slots $1,2$. All three remaining $a$-values differ from
$a_0$, and $a_1\ne a_2$; thus none of (C0) holds.
If $r=1$ and the five remaining pairs $(a_s,b_s)$ are not all equal,
put two different such pairs in slots $1,2$. Again no multiplier
vanishes. If those five pairs are equal, the last three equations
in (C0) reduce to $2(a_0-a_1)\ne0$.
If $r=3$, the $a$-values split into two triples. If $b$ is nonconstant
on either triple, choose the active index in that triple so that its
other two $b$-values differ, and put these in slots $1,2$. Otherwise
$b$ is constant on each triple; use the other two members of the
active triple in slots $1,2$. The last three equations in (C0) then
reduce to the difference of the two $a$-values, which is nonzero.
This covers every nonconstant $a$, with arbitrary $b$.

For constant $a$, remove it using $\sum A_s=0$ and fix instead
\[
 H,\ E_{12},\ E_{21},\ E_{23},\ E_{32}
 \quad\text{in slots }1,\ldots,5.
 \tag{P}
\]
For pure $B$ the four multipliers on $E_{12},E_{21},E_{23},E_{32}$
vanish identically precisely when, respectively,
$b_2=b_0$, $b_3=b_0$, $b_4=b_0$, $b_5=b_0$.
With $t=(b_0+b_1)/2$, the other two vanish precisely as follows:
\[
\begin{array}{c|l}
13&b_2+3b_3=4t,\quad b_4+3b_5=4t,\\
31&3b_2+b_3=4t,\quad3b_4+b_5=4t.
\end{array}
\tag{P0}
\]
Assume some $b$-value has multiplicity at most two and place it in
slot zero. If its multiplicity is two, put its other occurrence in
slot one; then $b_2,\ldots,b_5$ all differ from $b_0=t$.
If its multiplicity is one, choose slot one so that the other four
values are not all $t$: if an initial choice fails, interchange that
slot with one of the four equal values. In both cases the four
remaining values differ from $b_0$ and are not all $t$.

Among four numbers not all $t$, there are two, say $u,v$, with
$u+3v\ne4t$ and $3u+v\ne4t$. Indeed, subtract $t$. A zero and a
nonzero offset give such a pair. If all offsets are nonzero and
every pair failed, their ratios would all belong to $\{-3,-1/3\}$,
which is impossible already for three offsets in characteristic zero.
Put $u,v$ in slots $2,3$. All six multipliers are now nonzero
polynomials by (P0).

In either successful construction, choose diagonal parameters outside
the union of the six multiplier zero sets. Varying the single active
slot then realizes every hollow $3\times3$ matrix in one evaluation.
Every traceless matrix is similar to a hollow matrix: for a nonscalar
matrix choose independent vectors $v,Tv$ to make its first diagonal
entry zero, then continue on the remaining trace-zero compression;
a scalar trace-zero compression is zero. Conjugation equivariance therefore
gives every member of $\slm_3$ as an actual value of $P_{a,b}$.

The only coefficients left are constant $a$ and two different constant
$b$-values on complementary triples. Modulo constants and scaling,
these give ten lines, one for each unordered $3+3$ partition. All are
variable permutations, up to sign, of
\[
 G=\frac1{12}(B_1+B_2+B_3).
\]
They are settled by one explicit smooth point. At
\[
 (x_0,x_1,x_2,x_3,x_4,x_5)
 =(E_{31},E_{13},E_{21},E_{12},
       \operatorname{diag}(0,1,-1),E_{23}),
\]
one has $G=-5E_{23}$. Its differential has the following eight values;
the unlisted slots of each tangent vector are zero:
\[
\begin{array}{c|c|c}
\text{slot}&\text{variation}&dG\\\hline
0&E_{31}&-5E_{23}\\
0&E_{32}&-6E_{13}\\
1&\operatorname{diag}(1,-1,0)&-5E_{21}\\
1&E_{32}&-7E_{31}\\
2&E_{31}&\operatorname{diag}(4,-3,-1)\\
2&E_{32}&E_{12}\\
4&E_{32}&\operatorname{diag}(-2,4,-2)\\
5&E_{32}&7E_{32}
\end{array}
\tag{J}
\]
The six off-diagonal matrix units and two independent traceless
diagonals span $\slm_3$. Thus $dG$ has rank eight over a rank-one
square-zero value. Scaling and conjugation normalize that value to
$E_{12}$, and Corollary~\ref{w6draft:geometry-cert} completes these ten lines.
If both $a$ and $b$ are constant the polynomial is zero modulo $Ks_6$.
Together with the preceding proof outside $\mathcal K$, this proves
the size-three classification in Theorem~\ref{w6draft:W6-mixed}.

\subsubsection{A single collision in arbitrary size}
\label{w6draft:sec:allsizeK}
Continue the variable numbering $0,\ldots,5$. Let $\rho$ identify
slots zero and one, and retain the notation
$A_s,B_s$ of Section~\ref{w6draft:sec:residual3}. Alternation immediately gives
\[
 \rho P_{a,b}=(a_0-a_1)\rho A+(b_0-b_1)\rho B.
\]
The terms with distinguished index at least two vanish, and
$\rho A_1=-\rho A_0$, $\rho B_1=-\rho B_0$. After a variable
permutation some such collision is nonzero unless both coefficient
vectors are constant. A multiple of $s_6$ is killed by every collision.

For $U=[D,X]$, $V=[D,Y]$, $W=[D,Z]$, direct alternation gives
\[
 (aA+bB)(D,D,D^2,X,Y,Z)=-4Q_{a+3b,-a+3b}(D;U,V,W),
\]
where
\[
 Q_{r,s}(D;U,V,W)=\operatorname{Alt}_{U,V,W}
 \bigl(rDUVW+sUDVW-rUVDW-sUVWD\bigr).
 \tag{Q}
\]
One way to verify the identity without a long word expansion is to
follow a path through four vertices with diagonal entries $d_i,d_j,d_k,d_l$.
The coefficients of $A$ and $B$, after removing the three factors
$(d_i-d_j)(d_j-d_k)(d_k-d_l)$, are respectively
$-4(d_i-d_j-d_k+d_l)$ and $-12(d_i+d_j-d_k-d_l)$.
The change of coefficients $(a,b)\mapsto(r,s)=(a+3b,-a+3b)$ is invertible.

\begin{lemma}\label{w6draft:weighted-cubic}
For every $(r,s)\ne(0,0)$ and $n\ge4$, the actual values of (Q),
with $D$ regular diagonal and $U,V,W$ hollow, after simultaneous
conjugation, fill $\slm_n(K)$.
\end{lemma}
\begin{proof}
Every value is traceless. Indeed
\[
 Q_{1,0}=\sum_{\rm cyc}[D,[U,V]]W,\qquad
 Q_{0,1}=\sum_{\rm cyc}U[D,[V,W]],
\]
and cyclicity of trace reduces both traces to the Jacobi identity.

First suppose $rs\ne0$. Write $n=1+k$, index the lower block by
$1,\ldots,k$, and take
\[
 D=\operatorname{diag}(d_0,\ldots,d_k),\quad
 U=\sum_{j=1}^kE_{0j},\quad
 V=\sum_{i=1}^{k-1}E_{i,i+1},\quad
 W=\sum_{i=1}^{k-1}z_iE_{i+1,i}.
\]
Use $z_0=z_k=0$. The output has only its first row nonzero, with entries
\[
 N_{0j}=r\{z_j(d_0-d_{j+1})-z_{j-1}(d_0-d_{j-1})\}.
\]
An absent boundary term is omitted. All these entries are nonzero
for generic parameters, so $N$ is a rank-one square-zero matrix.
The $U$ derivative covers the first row and column: their respective
multipliers are the preceding expression and
\[
 s\{z_i(d_{i+1}-d_0)-z_{i-1}(d_{i-1}-d_0)\}.
\]

On the lower off-diagonal band $j-i=h$, the same derivative is
tridiagonal. Its diagonal, forward and backward coefficients are
\begin{align*}
 C_{ij}&=r\{z_j(d_i-d_{j+1})-z_{j-1}(d_i-d_{j-1})\}
       +s\{z_i(d_{i+1}-d_j)-z_{i-1}(d_{i-1}-d_j)\},\\
 A_{ij}&=-z_j\{r(d_i-d_{j+1})+s(d_{i+1}-d_j)\},\\
 B_{ij}&=z_{i-1}\{r(d_i-d_{j-1})+s(d_{i-1}-d_j)\}.
\end{align*}
For $h\ge2$, specialize $z_i=t^i$. Every diagonal coefficient except
the last has unique leading term $rz_{i+h}(d_i-d_{i+h+1})$; the last
has leading term $-rz_{k-1}(d_{k-h}-d_{k-1})$.
In a tridiagonal determinant every adjacent transposition has strictly
smaller $t$-degree than the corresponding diagonal pair. Thus the
leading diagonal product is unique and nonzero. Negative bands follow
by transposition and diagonal rescaling of the shifts, interchanging $r,s$.

On the first upper band the rows sum to zero, and its upper-left
$(k-2)$-minor is generically nonzero by the same leading-term argument.
Its rank is $k-2$. Both off-diagonals are nonzero, so both endpoints
of a left null vector are nonzero. The first lower band has the same
properties. Varying $V$ by $E_{k0}$ gives a hollow lower-block output
supported in its last row, whose $(k,k-1)$ entry is
$-s z_{k-1}(d_0-d_{k-1})\ne0$.
Varying $W$ by $E_{10}$ gives a hollow output in its first row, whose
$(1,2)$ entry is $s(d_0-d_2)\ne0$.
These fill the two remaining band cokernels. All hollow output
directions are therefore covered. Conjugation of $N$ supplies every
traceless diagonal direction modulo the hollow matrices. The saturated
derivative is onto $\slm_n$ over $N$, and Corollary~\ref{w6draft:geometry-cert} applies.

It remains to treat $rs=0$. Transposition interchanges $r,s$, and
nonzero scaling is harmless, so take $(r,s)=(1,0)$. Here a regular
\emph{zero} is available. Set
\[
 D=\operatorname{diag}(0,1,\ldots,k),\quad
 U=\sum_{i=1}^kE_{i0},\quad
 V=\sum_{i=1}^{k-1}E_{i,i+1},\quad W=V^{\mathsf T}.
 \tag{Z}
\]
Since $[V,W]$ is diagonal, (Q) is zero at this point.
We show that its derivative in hollow $U,V,W$ alone is onto $\slm_n$.
The $U$ derivative covers the entire first row: its multipliers are
$-2$ for $j<k$ and $k-1$ for $j=k$.
Lower-block variations of $V,W$ give only a first column, namely
\[
 [D,[\dot V,W]+[V,\dot W]]\mathbf1\,e_0^{\mathsf T}.
\]
They cover that column. In fact $\dot W=E_{12}$ gives $2e_1$,
$\dot V=E_{k,k-1}$ gives $2e_k$, and
$\dot V=E_{i,i+2}$ gives $-e_i+e_{i+1}$ for $1\le i\le k-2$.
This uses exactly $k\ge3$.

On each lower-block band of distance $h\ge2$, the $U$ derivative has
determinant $(h-1)^{k-h}$. For the upper band its tridiagonal matrix
has diagonal $(-2,\ldots,-2,h-1)$, superdiagonal $h+1$ and
subdiagonal $-(h-1)$; the determinant formula follows by the two-term
tridiagonal recurrence. Reversal gives the lower-band formula.
The first upper and lower bands each have rank $k-2$, with cokernel
coordinates respectively $(k-1,k)$ and $(2,1)$.

It remains to cover the $k$ lower diagonal entries and these two
coordinates; the top diagonal is determined by trace zero.
Write $\dot V=e_0v^{\mathsf T}$, $\dot W=e_0w^{\mathsf T}$.
Their lower-block output is
\[
 [D_-,\mathbf1v^{\mathsf T}]W-[D_-,\mathbf1w^{\mathsf T}]V
 +D_-(W\mathbf1v^{\mathsf T}-V\mathbf1w^{\mathsf T}),
 \quad D_-=\operatorname{diag}(1,\ldots,k).
\]
Its diagonal entries are
\[
 t_i=-\mathbf1_{i<k}v_{i+1}+i\mathbf1_{i\ge2}v_i
       -\mathbf1_{i\ge2}w_{i-1}-i\mathbf1_{i<k}w_i,
\]
and the two cokernel coordinates are $2(v_1-w_1)$ and
$(k-1)(v_k-w_k)$.
This map has rank $k+2$. To check it, let a linear relation have
diagonal coefficients $c_i$ and two further coefficients.
The coefficients of $v_1$ and $w_k$ first kill the latter two.
The coefficients of $w_1$ and $v_2$ then give
$c_2=-c_1$ and $c_1=2c_2$, hence $c_1=c_2=0$ in characteristic zero.
Successive coefficients give all other $c_i=0$.
Together these variations cover $\slm_n$ at the zero value (Z).
Smoothness gives an open image neighborhood of zero. The image is a
cone, so its intersection with every target line contains a nonzero
point; scaling gives the entire target space. This proves the boundary
case as well.
\end{proof}

Applying this lemma to a nonzero single collision proves the assertion
for every member of $\mathcal K\setminus Ks_6$, including an arbitrary
added multiple of $s_6$, for all $n\ge4$.
\subsubsection{The standard direction and compatible block construction}
\label{w6draft:sec:s6all}
It remains to treat $Ks_6$. We first compute minors in the base sizes
and then prove the result in arbitrary size by a block construction.
This argument does not use a general sextic inclusion theorem.

For $q=3,4,5$, use a hub indexed by zero and a lower block of size $q$.
Take
\[
 Y_0=\begin{pmatrix}1&\mathbf1^{\mathsf T}\\0&0\end{pmatrix},
 \qquad Y_j=0\oplus B_j\quad(1\le j\le5),
\]
with the five lower matrices listed below. Put $H_q=s_5(B_1,\ldots,B_5)$.
Multiplication of matrix units gives the exact identities
\[
\begin{array}{c|c|c|r|r}
q&(B_1,B_2,B_3,B_4,B_5)&\mathbf1^{\mathsf T}H_q&\det H_q&\text{Jacobian minor}\\\hline
3&(E_{12},E_{23},E_{31},E_{11},E_{22})&(-2,-2,-1)&-4&1024\\
4&(E_{12},E_{23},E_{34},E_{41},E_{11})&(2,1,1,1)&2&256\\
5&(E_{12},E_{23},E_{34},E_{45},E_{51})&(1,1,1,1,1)&1&-1
\end{array}
\]
The output is a nonzero rank-one square-zero matrix supported in the
hub row. The minors use row-major coordinates with the last diagonal
coordinate omitted, which are coordinates on $\slm_{1+q}$.
Section~\ref{sec:s6-triangular-paths} gives the column lists and a
triangular path proof of their nonzero determinants.
Thus local surjectivity, invertibility of $H_q$, and nonvanishing of a
chosen output coordinate are nonempty open conditions on the local
star parameters $(B_1,\ldots,B_5,r)$.

For arbitrary $n\ge4$, write $n-1=q_1+\cdots+q_t$ with
$q_i\in\{3,4,5\}$. On $K\oplus\bigoplus_iK^{q_i}$ use the one star
family
\[
 Y_0=\begin{pmatrix}
 1&r_1&\cdots&r_t\\
 0&0&\cdots&0\\
 \vdots&\vdots&&\vdots\\
 0&0&\cdots&0
 \end{pmatrix},\qquad
 Y_j=0\oplus B_{j,1}\oplus\cdots\oplus B_{j,t}\quad(1\le j\le5).
\]
There is an additional open condition for each directed rectangle
between two distinct lower blocks: the $Y_0$ derivative there must be
invertible. Its determinant is a nonzero polynomial. To see this,
set all five matrices on the left block to zero and use the displayed
base tuple on the right block. The rectangle map becomes
$T_{ab}(X)=XH_b$, whose determinant is $(\det H_b)^a\ne0$.
Interchange left and right to verify the reverse rectangle.
These specializations establish polynomial nonvanishing; they need
not themselves satisfy the local Jacobian conditions.

The full parameter space is affine and irreducible. The finite product
of the nonzero local-minor, $H_q$-determinant, rectangle-determinant and
output-coordinate polynomials is nonzero. Hence one actual input
satisfies \emph{all} requirements simultaneously. Its output is
\[
 N=e_0(r_1H_{q_1},\ldots,r_tH_{q_t}),
\]
again nonzero rank one and square zero.
At this same input, a trace-pairing annihilator of the full derivative
has its hub rectangles zero: the two $Y_0$ rectangle maps are
$w\mapsto wH_{q_i}$ and $v\mapsto-H_{q_i}v$.
The invertible lower rectangle maps then kill all off-diagonal lower
blocks of the annihilator. It remains $h\oplus C_1\oplus\cdots\oplus C_t$.
Embed the variations of the local $(1+q_i)$-dimensional Jacobian into
the global slots. The only additional output entries lie in rectangles
already annihilated; no other lower diagonal block receives a
contribution. Local surjectivity onto $\slm_{1+q_i}$ therefore forces
$h\oplus C_i$ to be scalar, so $C_i=hI_{q_i}$ for every $i$.
The entire annihilator is the scalar line. The global derivative is
onto $\slm_n$ over $N$.

Every $s_6$ value is traceless, since a cyclic word rotation reverses
its sign. Corollary~\ref{w6draft:geometry-cert} now proves
$\Val_n(s_6)=\slm_n$ for every $n\ge4$.
Together with the preceding subsection and the size-three argument,
this completes Theorem~\ref{w6draft:W6-mixed} on all of $W_6$.

\section{Traceful proper sextics on three by three matrices}
\label{m3draft:section}

Throughout this section $K$ is algebraically closed of characteristic zero.
All polynomials are ordinary noncommutative polynomials with coefficients in
$K$, multilinear in their indicated \emph{original} variables. The image
means the set of single values, not its linear span, its additive closure,
or its Zariski closure. A polynomial is proper if replacing any original
variable by the identity matrix makes it zero. Write $B=UT_3(K)$,
$N=E_{13}$, and $\mathfrak s=\mathfrak{sl}_3(K)$.

\begin{theorem}\label{m3draft:main}
If $f\in K\langle x_1,\ldots,x_6\rangle$ is proper and multilinear and
$\operatorname{tr}f$ is not identically zero on $M_3(K)^6$, then
\[
                         f(M_3(K)^6)=M_3(K).
\]
\end{theorem}

The proof separates actual original-slot arguments from full-differential
arguments. In particular, the rank of the full differential at a triangular
tuple is never used as the rank of an original slot. We first prove the
two original-slot results needed below. These results have no degree-six
or properness assumption.

\subsection{Division descent and an original slot of rank at least six}
\label{m3draft:division}

\begin{lemma}
\label{m3draft:generic-slot}
Let $h$ be ordinary multilinear, and select an original slot. Its generic
full rank and every nonempty Zariski-open condition on its actual
backgrounds can be transported to a degree-three, period-three division
algebra. After splitting, the transported background is still generic
in all of the original matrix entries. If $\operatorname{tr}h\ne0$, the
transported slot has nonzero reduced-trace row.
\end{lemma}
\begin{proof}
Put $F_0=K((s))((t))$, choose a primitive cube root $\zeta$, and take
\[
 D_0=(s,t)_3=F_0\langle u,v\mid u^3=s, v^3=t, vu=\zeta uv\rangle.
\]
The nine monomials $u^a v^b$, $0\leq a,b<3$, have distinct classes of
fractional values in the rank-two valuation group modulo $\mathbb Z^2$.
In a nonzero linear combination its term of least value is unique, and
least values add under multiplication. Thus there are no zero divisors.
The symbol algebra is central simple of dimension nine, so it is a
central division algebra of degree three. Its Brauer period divides
three and is not one, hence equals three.

Choose a basis $e_1,\ldots,e_9$ of $D_0$. For every frozen original
input use independent variables $z_{i\ell}$ and put
\[
 F=F_0(z_{i\ell}),\qquad D=D_0\otimes_{F_0}F,\qquad
 B_i=\sum_{\ell=1}^9z_{i\ell}e_\ell.
\]
Pure transcendental extension preserves division: the rational extension
embeds in an iterated formal Laurent series division ring over $D_0$,
and finite-dimensionality over its center then makes it division. In
particular $D$ still has period three.

Choose a finite splitting field $L_0/F_0$ before
adjoining the $z_{i\ell}$, for example by adjoining cube roots of $s,t$.
Over $L_0$, the matrices representing $e_\ell$ are a basis of $M_3(L_0)$.
Changing each block $(z_{i1},\ldots,z_{i9})$ to the corresponding nine
matrix entries is therefore an invertible linear substitution over
$L_0$, independent of the variables. It preserves whether a polynomial
minor is identically zero and takes the generic point to the generic
point. It also preserves a nonempty open background condition after
base change, including conditions imposed by projective incidence.
Finally, the trace row of the selected slot is nonzero whenever
$\operatorname{tr}h$ is a nonzero polynomial, by multilinearity in that
slot. The same change of coordinates proves the reduced-trace assertion.
\end{proof}

We use one standard Severi--Brauer fact in an explicit form: if a
central simple algebra has period three, every divisor on its
Severi--Brauer surface has geometric degree divisible by three. This
is the Picard--Brauer exact sequence: the obstruction to descending
$\mathcal O_{\mathbb P^2}(1)$ is the Brauer class. The opposite algebra
has the same period, so the choice of left or right ideals is immaterial.
A source is Colliot-Th\'el\`ene and Skorobogatov,
\emph{The Brauer--Grothendieck group}, Section 6.1, equation (6.1)~\cite{CTS}.

\begin{lemma}
\label{m3draft:evaluation-ranks}
Let $D/F$ be the division algebra just constructed, let $E$ be an
algebraic closure of $F$, and identify $D_E$ with $M_3(E)$. For an
$F$-subspace $T\subset D$ with basis $T_1,\ldots,T_k$ consider
\[
 M_T(x)=[T_1x\mid\cdots\mid T_kx],\qquad [x]\in\mathbb P^2_E.
\]
For $k=2$ this matrix has generic rank two and only finitely many
rank-drop points. For $k=3$ its generic rank is three. For $k=4$ its
generic rank is three and its rank-drop set is finite. If moreover
$1\in T$ and $k=4$, its rank is at least two everywhere.
\end{lemma}
\begin{proof}
A nonzero element of $D$ is invertible, so its evaluation column never
vanishes. If two independent columns were everywhere dependent, their
proportionality coefficient would be a global regular degree-zero
function on $\mathbb P^2$, hence constant. This contradicts independence.
The common divisorial part of their nonzero quadratic minors descends
to the Severi--Brauer surface: twisted Galois acts on all columns by one
common invertible semilinear left transformation and on $x$ by the
corresponding projective transformation. Thus it preserves the rank
ideal and its canonical codimension-one divisor. Its degree is at most
two, so the period-three fact forces that divisor to be empty. The
rank-drop locus is consequently finite.

For three columns choose two first. If the third were generically in
their span, its two uniquely determined coefficients would be regular
functions of degree zero away from the finite rank-drop locus. Normality
of $\mathbb P^2$ extends these functions across codimension two. They
are constant, again contradicting operator independence.

For four columns, generic rank three follows. If the four cubic maximal
minors had a nonconstant greatest common divisor $g$, its canonical
divisor would descend. Its degree must then be three. The signed
cofactor vector consequently has the form $g c$ for a constant nonzero
$c\in E^4$. The cofactor identity gives $M_T(x)c=0$ identically,
a constant relation among the four operators. This is impossible.
There is again no divisorial rank-drop locus.

Finally suppose $1\in T$ and evaluation had rank one at $[x]$.
Then $T_E x=Ex$. The unital $F$-subalgebra $A\subset D$ generated by
$T$ is itself a division algebra: an inverse of a nonzero element is
polynomial in that element by its minimal equation. Since $D$ is a
finite left $A$-vector space, $\dim_F A$ divides nine. It is at least
four, hence equals nine. Thus $A=D$, whereas $T_E$ would generate a
subalgebra preserving $Ex$. This contradicts $D_E=M_3(E)$.
\end{proof}

\begin{lemma}
\label{m3draft:rank-one-projection-four}
For a four-dimensional $F$-subspace $U\subset D$, the map
\[
 \{R\in M_3(E):\operatorname{rank}R=1\}\longrightarrow U_E^*,\qquad
 R\longmapsto\bigl(T\mapsto\operatorname{tr}(TR)\bigr)
\]
is surjective, including over the zero functional.
\end{lemma}
\begin{proof}
Write $R=xy^t$. Let $\Delta_i(x)$ be the four signed cubic maximal
minors of $M_U(x)$. For a prescribed nonzero functional
$d=(d_1,\ldots,d_4)$, at a rank-three point solvability of
$y^tT_i x=d_i$ is equivalent to
\[
                       \sum_i d_i\Delta_i(x)=0.
\]
If this cubic is zero identically, any full-rank point works. Otherwise
its projective zero set is a nonempty curve. By
Lemma~\ref{m3draft:evaluation-ranks}, this curve cannot be contained in
the finite rank-drop locus. At a rank-three point on it the linear
system is consistent; its solution has $y\ne0$ because $d\ne0$.
For $d=0$, the projective rank-one variety
$\mathbb P^2\times\mathbb P^2\subset\mathbb P^8$ has dimension four.
Four homogeneous linear conditions meet it by the projective dimension
theorem. Any representative gives a nonzero rank-one preimage of zero.
\end{proof}

\begin{theorem}
\label{m3draft:rank-six}\label{thm:original-slot-rank-six}
Let $h$ be ordinary multilinear of any degree on $M_3(K)$, with
$\operatorname{tr}h\ne0$. If one original full slot has generic rank
at least six, then $h(M_3(K)^m)=M_3(K)$. In particular one actual
background at which that full slot has rank at least six suffices.
\end{theorem}
\begin{proof}
Use Lemma~\ref{m3draft:generic-slot} and choose a six-dimensional
$F$-subspace $S$ of the division-slot image on which reduced trace is
nonzero. Put $P=S^\perp$ for the reduced-trace pairing. Then
$\dim P=3$, $1\notin P$, and $U=F1\oplus P$ has dimension four.
For any $\lambda,\mu\in E$ prescribe on $U_E$ the functional
\[
             d(1)=\mu,\qquad d(T)=-\lambda\operatorname{tr}(T)\quad(T\in P_E).
\]
Lemma~\ref{m3draft:rank-one-projection-four} supplies a nonzero rank-one
$R$ with $\operatorname{tr}R=\mu$ and $\lambda I+R\in S_E$.
Nonzero rank-one matrices of a fixed trace are similar: for
$\mu\ne0$ they are similar to $\operatorname{diag}(\mu,0,0)$, and
for $\mu=0$ they are rank-one square-zero matrices. Therefore the
conjugation saturation of $S_E$ contains every scalar plus a nonzero
rank-one matrix, including all translates of the rank-one nilpotent
orbit.

It remains to cover cyclic matrices. Set
$W=S\cap\ker\operatorname{Trd}$, so $\dim W=5$, and on $W$ put
\[
                       q(X)=\operatorname{Trd}(X^2),\qquad d(X)=\operatorname{Nrd}(X).
\]
The quadratic $q$ is not identically zero: after splitting, the trace
form on $\mathfrak{sl}_3$ is nondegenerate of dimension eight, and a
totally isotropic subspace has dimension at most four. The cubic $d$
is anisotropic over $F$ because $D$ is division. It is irreducible over
$F$: a reducible homogeneous cubic has a linear factor over $F$, whose
kernel in the five-dimensional $W$ has a nonzero $F$-point, contradicting
anisotropy. In characteristic zero its distinct geometric irreducible
factors form one Galois orbit. If the $F$-defined nonzero quadratic $q$
shared one, it would share all, forcing $d\mid q$. Thus $q,d$ are
geometrically coprime. They form a regular sequence on $W_E$, and their
common zero scheme is pure of dimension three. Since a trace-zero
$3\times3$ matrix has characteristic polynomial
$t^3-q(X)t/2-d(X)$, this is exactly the nilpotent section of $S_E$.

The rank-at-most-one part of this section has dimension at most one.
Indeed its nonzero members are $xy^t$ satisfying $y^tTx=0$ for
$T\in U_E$. The four-dimensional space $U$ contains $1$; its evaluation
rank is three outside finitely many $[x]$, and at least two everywhere,
by Lemma~\ref{m3draft:evaluation-ranks}. Each exceptional $[x]$ therefore
allows at most a one-dimensional vector space of $y$'s. Fixing a
representative $x$ gives a single vector line of matrices; there is no
additional scaling parameter for $x$. A finite union of such lines has
dimension at most one.

The three-dimensional nilpotent section consequently contains a regular
nilpotent $N_0$. Near it every nilpotent in the section is regular,
so the intersection with its orbit has local dimension three. Consider
\[
 \Phi:\operatorname{GL}_3(E)\times S_E\longrightarrow M_3(E),\qquad
 (g,s)\longmapsto gsg^{-1}.
\]
Its local fiber at $(I,N_0)$ has dimension $3+3=6$: projection to
$S_E\cap\mathcal O_{N_0}$ has fibers the three-dimensional centralizer
of a regular nilpotent. The source and target are smooth of dimensions
15 and 9. Miracle flatness~\cite{miracle} gives flatness at $(I,N_0)$, and openness
of a flat morphism of finite presentation~\cite{flatopen} gives an actual-image open
neighborhood of $N_0$. Each $E$-point of this open image has a nonempty finite-type fiber,
hence an $E$-point because $E$ is algebraically closed.

Conjugate this neighborhood to contain $J=E_{21}+E_{32}$. For any
companion matrix and $t\ne0$ one has
\[
 C=\begin{pmatrix}0&0&c_0\\1&0&c_1\\0&1&c_2\end{pmatrix},\qquad
 t\operatorname{diag}(1,t^{-1},t^{-2})C\operatorname{diag}(1,t,t^2)
 =\begin{pmatrix}0&0&t^3c_0\\1&0&t^2c_1\\0&1&tc_2\end{pmatrix}.
\]
The displayed curve has value $J$ at zero. Its inverse image of the
open neighborhood contains a nonzero parameter. The saturation of
$S_E$ is invariant under scalars and conjugation, so undoing these
operations puts $C$ itself in it. Every cyclic matrix is similar to
such a companion matrix. Every nonscalar noncyclic $3\times3$ matrix
has minimal polynomial of degree two and is scalar plus a nonzero
rank-one matrix: the two-root case has multiplicities two and one,
and the one-root case is a scalar plus a rank-one square-zero matrix.
Those cases were already covered.

Fix now any nonscalar target $T\in M_3(K)$. We have
$T=gsg^{-1}$ with $s\in S_E$ and $g\in\operatorname{GL}_3(E)$.
Since $S$ lies in one original-slot image, a free-slot input produces
$s$ at the same frozen division background. Split and conjugate the
\emph{whole original tuple} by $g$. This is one actual evaluation of
$h$ equal to $T$ over $E$. The affine equations
$h(X_1,\ldots,X_m)=T$ have coefficients in $K$ and a solution over $E$,
so their ideal is proper. The weak Nullstellensatz gives a solution
over $K$. This descends each complete fixed-target fiber; no
specialization of a chosen generic solution is asserted.

Finally traceful ordinary multilinearity supplies all scalars. In the
clock--shift basis $Z^aX^b$, $(a,b)\in(\mathbb Z/3\mathbb Z)^2$, each
basis tuple has its value in one homogeneous line, and only the
zero-grade line $KI$ has nonzero trace. Expanding a nonzero-trace tuple
multilinearly therefore yields a nonzero scalar value on a basis
tuple. Scaling one original input gives every scalar, including zero.
This proves the theorem.
\end{proof}

\subsection{A five-dimensional original-slot criterion}
\label{m3draft:rank-five-section}

\begin{theorem}
\label{m3draft:rank-five}
Suppose an ordinary multilinear $h$ has one actual original full-slot
image $S\subset M_3(K)$ such that
\[
 \dim S=5,\qquad I\notin S,\qquad
 S\cap\mathfrak{sl}_3(K)\text{ contains no nonzero rank-one matrix}.
\]
Then $h(M_3(K)^m)=M_3(K)$.
\end{theorem}
\begin{proof}
The hypotheses force tracefulness. Otherwise $\mathbb P(S)$, of
dimension four, would meet the projective rank-one nilpotent variety,
of dimension three, in $\mathbb P(\mathfrak{sl}_3)=\mathbb P^7$.
This contradicts the stated avoidance. The selected slot has generic
rank at least five. If it is at least six, apply
Theorem~\ref{m3draft:rank-six}. Otherwise it is exactly five.

On its rank-five background open set the images form a rank-five
subbundle of the trivial matrix bundle. Tracefulness is open. On the
traceful open, the trace-zero sections form a rank-four subbundle.
Identity exclusion is open, being the nonvanishing of the section of
the quotient bundle represented by $I$. Rank-one avoidance is also
open: the closed incidence of the projectivized rank-four bundle with
the fixed projective rank-one nilpotent variety has closed image under
its proper projection to the background base. The given actual
background lies in their common nonempty open set. Hence these
\emph{geometric} conditions hold at the generic background and transfer
by Lemma~\ref{m3draft:generic-slot} to a five-dimensional space
$S_D\subset D$. This does not assert that an arbitrary split five-space
has a division form.

Write $S$ for this division space, $P=S^\perp$, $U=F1\oplus P$, and
$W=S\cap\ker\operatorname{Trd}$; their dimensions are $5,4,5,4$,
respectively. Over $E$ consider the rank-at-most-one cone $C_1$ and
\[
 \rho:C_1\longrightarrow U_E^*,\qquad
 R\longmapsto\bigl(T\mapsto\operatorname{tr}(TR)\bigr).
\]
Its zero fiber is precisely $C_1\cap W_E=\{0\}$. The five homogeneous
linear projection coordinates form a homogeneous system of parameters
in the five-dimensional standard graded Segre cone ring: their common
zero is its vertex, so their quotient has finite dimension. Graded
induction makes that ring finite over the subalgebra generated by the
five coordinates. Equality of dimensions then makes these coordinates
algebraically independent. Thus $\rho$ is finite and surjective.
Every nonzero functional has a nonzero rank-one preimage, but the
zero functional has only the zero matrix.

Prescribe $d(1)=\mu$ and $d(T)=-\lambda\operatorname{tr}(T)$ for
$T\in P_E$. Since $1\notin S$, the restriction of trace to $P$ is
nonzero; hence this functional is zero exactly when
$\lambda=\mu=0$. The preceding projection consequently puts in the
saturation of $S_E$ every scalar-plus-rank-one class except the pure
rank-one nilpotent class. In particular, taking
$(\lambda,\mu)=(1,-3)$ gives $A=I+R\in W_E$ with
$R^2=-3R$, and therefore
\[
                           \operatorname{tr}(A^2)=3-6+9=6.
\]
Thus $q=\operatorname{Trd}(X^2)|_W$ is nonzero. The norm cubic on $W$
is anisotropic and irreducible over $F$, and geometrically coprime to
$q$, by the same linear-factor and Galois-orbit arguments as above.
The nilpotent section $q=d=0$ is pure of dimension two. Every nonzero
point is regular nilpotent because $W_E$ contains no nonzero rank-one
matrix. At any such point the saturation morphism
$\operatorname{GL}_3\times S_E\to M_3$ has local fiber dimension
$3+2=5=14-9$. Miracle flatness~\cite{miracle} and the companion contraction in the
proof of Theorem~\ref{m3draft:rank-six} give every cyclic matrix.
The degree-two-minimal-polynomial classification gives every other
nonscalar matrix except the pure rank-one nilpotent class. Nonzero
scalars are also missing from this fixed saturation because $1\notin S$.

These two missing classes are supplied by the original polynomial at
other backgrounds. A noncentral multilinear polynomial attains a
nonzero multiple of a matrix unit $E_{ij}$, $i\ne j$. Indeed conjugate
a nonscalar actual value until it has a nonzero off-diagonal entry,
and expand all inputs in matrix units. At least one matrix-unit tuple
has that off-diagonal output entry nonzero. A nonzero word on such a
tuple is a directed path; its total edge imbalance fixes its two
endpoints. Thus every nonzero word at that tuple has the same
ordered off-diagonal endpoints, and the entire value is a nonzero
multiple of $E_{ij}$. Scaling and conjugating supply the rank-one
nilpotent orbit. Noncentrality here follows from the five-dimensional
slot. The clock--shift argument supplies all scalars. For every fixed
remaining $K$-target, the extension-field evaluation descends by its
whole affine input fiber and the weak Nullstellensatz, exactly as in
Theorem~\ref{m3draft:rank-six}. No addition of values is involved.
\end{proof}

\subsection{The triangular symbol and differential ranks}
\label{m3draft:strong-seed-section}

Write $\Gamma_6$ for the proper multilinear sextic space and $W_6$
for the span of the ninety ordered products of three disjoint pair
commutators. We use the classical upper-triangular identity theorem:
$\operatorname{Id}(UT_r)$ is generated as a T-ideal by a product of
$r$ pair commutators. In particular $UT_3$ has no nonzero polynomial
identity of degree less than six. One precise reference is Gonzales
Gargate and de Mello, \emph{Images of multilinear polynomials on
$n\times n$ upper triangular matrices over infinite fields},
Theorem 2.1~\cite{UT}. Only this standard PI input is used in the next lemma.

\begin{lemma}
\label{m3draft:filtration}
There are scalars $c_s(f)$ such that for independent diagonal matrices
$D_i=\operatorname{diag}(d_{i1},d_{i2},d_{i3})$ and $a\ne b$,
\[
 f(D_1,\ldots,E_{ab},\ldots,D_6)
   =c_s(f)\prod_{i\ne s}(d_{ia}-d_{ib})E_{ab}.
\]
In particular $f(D,\ldots,X_s,\ldots,D)=c_s(f)\operatorname{ad}_D^5X$.
Moreover
\[
 \ker c=\Gamma_6\cap\operatorname{Id}(UT_2),\qquad
 \Gamma_6\cap\operatorname{Id}(UT_3)=W_6.
\]
If $c(f)=0$ and $f\notin W_6$, then on triangular tuples
\begin{equation}
 a_i=D_i+u_iE_{12}+v_iE_{23}+w_iE_{13},\qquad
 f(a)=u^tA(D)v\,E_{13},                              \label{m3draft:symbol}
\end{equation}
where $A$ is a nonzero $6\times6$ polynomial matrix with $A_{ii}=0$.
Its entries have degree four and do not depend on the diagonal
coordinates in either of their two occupied original slots.
\end{lemma}
\begin{proof}
Properness implies invariance under adding a scalar matrix to any
input. A word with the sole off-diagonal factor $E_{ab}$ visits only
vertices $a,b$. Its coefficient is multilinear in each pair
$(d_{ia},d_{ib})$ and invariant under simultaneous translation of that
pair. Each pair therefore contributes its difference, leaving a
scalar. Diagonal inputs all commute and their value is zero. This
proves the first assertions, including the full-slot formula by
linearity in $X$.

For inputs $D_i+z_iE_{12}$ in $UT_2$, terms with two strictly upper
factors vanish. The surviving expression is exactly the sum of the
one-exception formulas. It vanishes identically if and only if
$c=0$. The stated T-ideal theorem gives the $UT_3$ assertion: in
multilinear degree six a substituted product of three pair
commutators can have only linear substitutions and scalar outside
multipliers. Its component is exactly $W_6$.

If $c=0$, both adjacent $UT_2$ corner quotients vanish, so $f(B^6)$
lies in $KE_{13}$. A single $E_{13}$ factor gives zero by diagonal
rigidity. The only possible remaining upper path is $1\to2\to3$,
with an $E_{12}$ in one slot and an $E_{23}$ in another. This gives
\eqref{m3draft:symbol}, the zero diagonal, and independence from the
two occupied diagonal slots. Its matrix is nonzero because
$f\notin\operatorname{Id}(UT_3)$.
\end{proof}

\begin{lemma}\label{m3draft:tensor-lemmas}
Let all vector spaces in the following assertions be over an infinite
characteristic-zero field.
\begin{enumerate}
\item Suppose a bilinear map $T(u,v)$ takes values in a fixed
space $U\subset F^m$ of dimension at most two. Write its coefficients
as $\tau_{ijk}$, where $k$ is the output coordinate. If repeated-index
coefficients vanish and the nonzero support is cyclic,
\[
 \tau_{ijk}\ne0\ \Longleftrightarrow\ \tau_{jki}\ne0
                \ \Longleftrightarrow\ \tau_{kij}\ne0,
\]
then $T=0$.
\item Let $B:V\to Z$ and $C:U\to Z$ have the same rank $r\ge2$.
Assume $r\ge3$, or $r=2$ and $\operatorname{im}B\ne\operatorname{im}C$.
If a bilinear $T$ satisfies
$T(u,v)\in\operatorname{span}(Cu,Bv)$ generically, then
\[
                 T(u,v)=\beta(u)Bv+\alpha(v)Cu
\]
for fixed linear forms $\beta$ and $\alpha$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), let $t_{ij}\in U$ be the coefficient vector of $u_iv_j$.
If $\tau_{ijk}\ne0$, cyclic support makes the three coordinate
functionals $\epsilon_i,\epsilon_j,\epsilon_k$ nonzero on $U$.
In dimension one, $t_{ij}\ne0$ cannot be killed by $\epsilon_i$.
In dimension two, its annihilation by $\epsilon_i,\epsilon_j$ makes
these two nonzero functionals proportional. The functional
$\epsilon_k$, which does not kill $t_{ij}$, is not proportional to
them. But $\tau_{jki}\ne0$ similarly forces $\epsilon_j$ and
$\epsilon_k$ proportional, a contradiction.

For (2), quotient first by the line $FCu$ for generic $u$. The
induced map $B$ has rank at least two. Two linear maps which are
pointwise collinear, one of rank at least two, are scalar multiples:
the first vanishes on the second's kernel by perturbing with two
vectors having independent images; the induced endomorphism on the
image preserves every line and hence is scalar. Therefore
\[
                      T_u=\beta(u)B+(Cu)\alpha_u.
\]
Choose generic $u_1,u_2$ with $Cu_1,Cu_2$ independent and
$\operatorname{im}B$ not contained in their plane. Such pairs exist
under the stated hypotheses. Additivity of $T$ and reduction modulo
that plane give additivity of $\beta$ on generic pairs. Independence
of $Cu_1,Cu_2$ then gives
$\alpha_{u_1}=\alpha_{u_2}=\alpha_{u_1+u_2}$. Varying pairs gives a
fixed $\alpha$. Now $T_u-(Cu)\alpha$ is linear in $u$ and is a
scalar multiple of the fixed nonzero map $B$, so the scalar $\beta$
is linear. The polynomial identities extend from the dense open set.
\end{proof}

\begin{proposition}
\label{m3draft:strong-seed}
Suppose $f\in\Gamma_6$, $c(f)=0$, $f\notin W_6$, and
$\operatorname{tr}f\ne0$. On a nonempty open subset of $B^6$,
$f(a)=\lambda E_{13}\ne0$, the three full differential rows
\[
             (df)_{21},\qquad (df)_{32},\qquad d(\operatorname{tr}f)
\]
are independent, and the full differential has rank seven or eight.
Its output $31$ row vanishes identically on $B^6$.
\end{proposition}
\begin{proof}
Work over the field $F=K(d_{iq})$ and use the independent $u,v,w$
coordinates. Put $r=\operatorname{rank}_F A\ge1$ and let $I,J$ be
the nonzero row and column supports of $A$. Path weights show that
only input $E_{31}$ directions can produce output $21$ or $32$.
On their amplitude vector $z$ the two rows are
\[
 B(v)=v^t A_1,\qquad C(u)=(A_2u)^t,
\]
where $A_1,A_2$ are obtained from $A$ by cyclic permutations of the
three diagonal labels. These matrices have rank $r$ and exactly its
zero-entry pattern. The rows are generically independent: for
$r\ge2$ the independent parameters $u,v$ can give independent
vectors; for $r=1$, writing $A=\alpha\beta^t$, the zero diagonal
forces the nonempty supports $I,J$ to be disjoint, and the two row
supports are disjoint. The $31$ row is zero: a single negative-root
variation could give that weight only through an $E_{31}$ with all
other inputs diagonal, and that one-exception coefficient is zero.

At a nonzero value $\lambda E_{13}$, covariance supplies the
four-dimensional orbit tangent
\[
                 \langle E_{13},E_{12},E_{23},E_{11}-E_{33}\rangle
                    \subset\operatorname{im}df.
\]
It remains to show that trace is independent of the two negative
rows. Its full differential is nonzero generically on $B^6$:
cyclically rotate an original variable $x_s$ to the front in the
trace expression and delete it. The resulting cyclic derivative
$G_s$ is a nonzero degree-five ordinary polynomial when the cyclic
class of $f$ is nonzero. Tracefulness implies that nonzero cyclic
class. By the $UT_3$ identity theorem, $G_s$ cannot vanish on all
triangular backgrounds. The nondegenerate trace pairing detects it
by a full-matrix variation of $x_s$.

Suppose nevertheless that the trace row were generically in the
span of the $21,32$ rows. Its derivatives on $E_{21},E_{32}$ inputs
would be zero, since those two rows vanish there. Its derivatives on
upper inputs already vanish. On an $E_{31}$ input, the trace can
come either from one background $E_{13}$, or from one $E_{12}$ and
one $E_{23}$. Vertex permutation identifies the former coefficients
with the already vanishing two-vertex trace-cycle coefficients.
Thus its remaining row has the form
\[
 T_k(u,v)=\sum_{i,j}\tau_{ijk}(D)u_iv_j,\qquad T\ne0.
\]
Repeated-index coefficients are zero by ordinary multilinearity.
Cyclically permuting the matrix vertices preserves the nonzero
support of $\tau_{ijk}$ under $(i,j,k)\mapsto(j,k,i)$. The actual
coefficients are related by field automorphisms, not asserted equal.
Our assumption says $T(u,v)\in\operatorname{span}(B(v),C(u))$.

For $r=1$, or for $r=2$ with equal two-dimensional images of the
maps $B,C$, all coefficients of $T$ lie in one fixed space of dimension
at most two. Lemma~\ref{m3draft:tensor-lemmas}(1) gives $T=0$.
Otherwise its part (2) gives $T=\beta(u)B(v)+\alpha(v)C(u)$.
The coefficient of $u_kv_j$ in output $k$ is
$\beta_k(A_1)_{jk}$ because $(A_2)_{kk}=0$; hence $\beta_k=0$ for
$k\in J$. Similarly $\alpha_k=0$ for $k\in I$. A nonzero
$\tau_{ijk}$ must satisfy at least one of
\[
 \begin{array}{lll}
 \text{(a)}&i\notin J,&j\in I,\quad k\in J,\\
 \text{(b)}&i\in J,&j\notin I,\quad k\in I.
 \end{array}
\]
These patterns cannot persist through all cyclic orders. If (a)
holds for $(i,j,k)$, the next order must satisfy (b), forcing
$j\in J$, $k\notin I$, $i\in I$. The third order then satisfies
neither pattern. If no cyclic order satisfies (a), all three satisfy
(b), forcing an index simultaneously in and outside $I$. This again
gives $T=0$, a contradiction.

The three rows are therefore independent. They vanish on the four
orbit directions just displayed. Thus the full rank is at least
seven and at most eight. All nonvanishing and independence conditions
hold on one common nonempty open subset of the irreducible triangular
parameter space, which has $K$-points.
\end{proof}

\subsection{Normal Hessians and the fixed lower source space}
\label{m3draft:normal-setup}

The following calculations will be used in both generic-rank branches.
They are made over the generic triangular parameter field, and all
nonzero conditions can subsequently be realized on a common nonempty
open set of $K$-points. Put
\begin{equation}
 W_0=\{(x_iE_{21}+y_iE_{32})_{i=1}^6\},\qquad
 q_{31}(x,y)=\tfrac12(d^2f_a(x+y,x+y))_{31}
             =y^tA(D^{\rm rev})x,                  \label{m3draft:q31}
\end{equation}
where $D^{\rm rev}$ reverses vertices $1,3$. The equality follows
from the sole path $3\to2\to1$. No upper background factor can
occur in that quadratic, by root weight. Its bilinear matrix rank
is $r$, and its quadratic rank is $2r$.

There are forced symbol kernels. Conjugating a one-step tuple
$D_i+v_iE_{23}$ by $I+tE_{12}$, and then a tuple
$D_i+u_iE_{12}$ by $I+tE_{23}$, shows
\[
 (d_{i1}-d_{i2})_i^t A=0,\qquad A(d_{i2}-d_{i3})_i=0.
\]
The new $E_{13}$ entries cannot contribute. Consequently the two
fixed lower vectors
\begin{equation}
 \rho_{21}=((d_{i1}-d_{i2})E_{21})_i,\qquad
 \rho_{32}=((d_{i2}-d_{i3})E_{32})_i                 \label{m3draft:rhos}
\end{equation}
lie in the radical of $q_{31}$ on $W_0$. They are the lower parts
of simultaneous-conjugation tangents and satisfy, modulo $KE_{13}$,
\begin{equation}
                  df(\rho_{21})=\lambda E_{23},\qquad
                  df(\rho_{32})=-\lambda E_{12}.   \label{m3draft:rho-controls}
\end{equation}

We next check the correction terms in the normal quadratics. Since the $31$ row of the full differential vanishes
identically on the triangular family, differentiation in any triangular
direction gives
\begin{equation}
             (d^2f_a(b,\xi))_{31}=0
                    \quad(b\in B^6, \xi\in M_3^6).                 \label{m3draft:constant-normal}
\end{equation}
For a moving normal $\ell$ in a constant-rank triangular family,
differentiate $\ell(a)df_a(\xi)=0$ along $b\in B^6$. The result is
\[
 \ell(a)d^2f_a(b,\xi)+(d\ell)_a(b)df_a(\xi)=0.
\]
The second term vanishes when $\xi\in\ker df_a$, and only then is
it discarded. Thus
\begin{equation}
                \ell(a)d^2f_a(B^6,\ker df_a)=0.                    \label{m3draft:moving-normal}
\end{equation}
Also $df_a(B^6)=KE_{13}$, because its image is contained in that line
and scaling one input differentiates to $f(a)\ne0$. If a raw lower
vector $z$ satisfies $df_a(z)\in KE_{13}$, choose an upper $b$ so
$z+b\in\ker df_a$. Equations \eqref{m3draft:moving-normal} and
$f(B^6)\subset KE_{13}$ give
\[
              \ell d^2f_a(z,z)=\ell d^2f_a(z+b,z+b).
\]
The same holds for polarizations. Hence lower representatives compute
the quadratic terms on the full kernel, without unproved invariance
under arbitrary source corrections. Fixing independent output controls
and formally eliminating their source coordinates has these same
normal quadratic initial forms.

For later use define the two-cycle matrix $M$ by the output $11$
coefficient of $u_i x_j$ in the $E_{12},E_{21}$ corner, with all other
inputs diagonal. Set $\mathbf d_q=(d_{iq})_{i=1}^6$, the vector of diagonal entries
at vertex $q$. Path expansion gives
\begin{equation}
 M(\mathbf d_1,\mathbf d_2)=A(\mathbf d_1,\mathbf d_2,\mathbf d_1),\qquad M_{ii}=0,\qquad
 M_{22}=\sigma(M)^t,                               \label{m3draft:corner}
\end{equation}
where $M_{22}$ denotes the output $22$ coefficient matrix, and
$\sigma$ swaps diagonal labels $1,2$. Properness makes each entry of
$M$ a homogeneous degree-four polynomial in the differences
$d_{i1}-d_{i2}$. Therefore $\sigma(M)=M$ and $M_{22}=M^t$.
Every two-cycle diagonal jet is a vertex permutation of this one.

\subsection{Generic rank seven with vanishing two-cycle jets}
\label{m3draft:rank-seven-zero-section}

\begin{proposition}\label{m3draft:rank-seven-zero}
Under the hypotheses of Proposition~\ref{m3draft:strong-seed}, suppose
the generic triangular differential rank is seven and $M=0$.
Then $f$ is flat at a triangular point over a nonzero multiple of $E_{13}$.
\end{proposition}
\begin{proof}
Besides the constant $31$ normal, choose a second normal in the form
\[
 \ell(Y)=a(Y_{11}+Y_{33})+bY_{22}+cY_{21}+dY_{32}.
\]
The orbit directions force this form. Its coefficients can be chosen
in $F(u,v)$, independently of $w$. Indeed upper source directions
give only $E_{13}$; $E_{21},E_{32}$ directions have no non-upper
outputs because their two-cycle diagonal jets vanish; on $E_{31}$
directions the negative rows depend only on $u,v$. The possible
$w$-dependent diagonal terms are $13$ two-cycle jets, also zero by
vertex permutation. Thus the entire non-upper differential matrix is
independent of $w$, and so is its one-dimensional annihilator.
The independence of the trace row gives $\delta=a-b\ne0$: otherwise
$\ell$ would be a linear combination of the three independent rows
trace, $21$, and $32$.

Let $L_w=(df\bmod KE_{13})|_{W_0}$. Since $M=0$, its image is
$\langle E_{12},E_{23}\rangle$. By
\eqref{m3draft:rho-controls}, with
$R_0=\langle\rho_{21},\rho_{32}\rangle$, one has
\[
 W_0=\ker L_w\oplus R_0.
\]
Put $q_\ell(z)=\tfrac12\ell d^2f_a(z,z)$. Its coefficients have
$w$-degree at most one: two negative adjacent-root insertions can
contribute to a diagonal output using one $E_{13}$ or two adjacent
upper entries, and can contribute to outputs $21,32$ without any
$E_{13}$ factor.

We need the exact projection correction. For
$C_T=([T,a_i])_i$, differentiating covariance gives
\[
          \ell d^2f_a(C_T,z)=\ell[T,df_a(z)] .
\]
The omitted term is in $\operatorname{im}df_a$ and is killed by $\ell$.
For $T\in\langle E_{21},E_{32}\rangle$ and a raw
$z\in\ker L_w$, the right-hand side vanishes since
$df_a(z)\in KE_{13}$ and $[T,E_{13}]$ is strictly upper.
Writing $C_T=\rho_T+b_T$ with $b_T$ upper, and correcting $z$ by
an upper vector to the full kernel, equation
\eqref{m3draft:moving-normal} shows that the upper part contributes
zero as well. Hence $R_0$ and $\ker L_w$ are orthogonal for $q_\ell$.
For two conjugation directions, the same covariance identity and the
vanishing on two upper directions give
\[
 \begin{split}
 [sE_{21}+tE_{32},[sE_{21}+tE_{32},E_{13}]]
       &=st\operatorname{diag}(1,-2,1),\\
 q_\ell(s\rho_{21}+t\rho_{32})&=\lambda\delta st.
 \end{split}
\]
The upper parts do not change this calculation: their pairing with
$C_T$ equals $\ell[T,df(b_T)]$, which is zero since $df(b_T)$ is a
multiple of $E_{13}$.

Write $L_wz=p_w(z)E_{12}+q_w(z)E_{23}$. The projection to its kernel
along the \emph{fixed} complement is
\[
 \Pi_wz=z-\frac{q_w(z)}\lambda\rho_{21}
              +\frac{p_w(z)}\lambda\rho_{32}.
\]
Orthogonality and the preceding double bracket give the exact formula
\begin{equation}
 Q_{\ell,w}(z):=q_\ell(\Pi_wz)
       =q_\ell(z)+\frac\delta\lambda p_w(z)q_w(z),\qquad
 q_{31}(\Pi_wz)=q_{31}(z).                         \label{m3draft:schur}
\end{equation}
Both moving-kernel forms have now been pulled back to the same $W_0$.

The homogeneous $w$ part of $p_w$ is the path $1\to3\to2$,
a bilinear expression in $w$ and $y$; that of $q_w$ is the path
$2\to1\to3$, bilinear in $x$ and $w$. Their matrices are
vertex-permuted copies of $A$, so both are nonzero. Choose a generic
fixed $w_0$ for which both are nonzero and put $w=tw_0$. The coefficient
of $t^2$ in \eqref{m3draft:schur} is
\begin{equation}
                  \frac\delta\lambda
                    p^{(1)}_{w_0}(y)q^{(1)}_{w_0}(x),              \label{m3draft:leading-product}
\end{equation}
a nonzero product of two linear forms. There is no $t^2$ contribution
from $q_\ell$.

If $r\ge2$, the fixed $q_{31}$ has quadratic rank at least four and
is irreducible over the algebraic closure of the coefficient field.
It cannot be proportional to the product in
\eqref{m3draft:leading-product}. Therefore $Q_{\ell,tw_0}$ is not a
rational-function multiple of $q_{31}$: comparison of a nonzero
coefficient of $q_{31}$ would make that multiplier a polynomial in
$t$ of degree at most two, and its leading coefficient would force
the prohibited proportionality. The two quadrics are coprime.
For $r=1$, write $A=\alpha\beta^t$ with disjoint supports $I,J$.
The factors of $q_{31}$ involve respectively $y_I$ and $x_J$,
whereas the factors of \eqref{m3draft:leading-product} involve
$y_J$ and $x_I$. Neither factor of $q_{31}$ divides that product.
Divisibility over the rational function field in $t$ would force
divisibility of every polynomial coefficient, so coprimality holds
in this case too.

The pullback $W_0\to\ker L_w$ is surjective, hence the quadrics on
$\ker L_w$ are coprime. The same is true on the full differential
kernel: a common positive-degree homogeneous factor would restrict
either to a common positive-degree factor, or to zero and make both
nonzero restricted quadrics zero. Both alternatives are impossible.
Choose seven independent output controls. Their fixed-value local
fiber is smooth by the Jacobian criterion~\cite{smooth} of dimension $54-7=47$. Its two remaining equations
have these coprime normal quadratic initial forms by
Section~\ref{m3draft:normal-setup}. Coprime quadrics form a regular
sequence in the associated graded polynomial ring; the regular
initial-form criterion gives a regular sequence in the completed
local ring. Explicitly, for a germ with nonzero initial form in this
regular local ring, the associated graded quotient by the germ is the
polynomial ring modulo its initial form. Since the second initial
form is a nonzerodivisor in that quotient, its germ is a nonzerodivisor
as well; separation and completeness of the maximal-ideal filtration
justify passage from successive orders to the germs. Thus the full fiber has dimension $45=54-9$.
Miracle flatness~\cite{miracle} applies. Clearing denominators and taking the common
nonempty open set realizes all calculations at actual $K$-points.
\end{proof}

\subsection{Generic rank seven with nonzero two-cycle jets}
\label{m3draft:rank-seven-nonzero-section}

\begin{lemma}\label{m3draft:symmetric-corner}
Under the hypotheses of Proposition~\ref{m3draft:strong-seed}, if the generic triangular rank is
seven and $M\ne0$, then $M=M^t$.
\end{lemma}
\begin{proof}
The rows $u^tM,u^tM^t$ must be generically collinear. Otherwise the
$12$ corner supplies two independent diagonal directions, and the
orbit direction $E_{11}-E_{33}$ supplies a third. Along with the
three upper directions and the two independent negative-output rows,
they force full rank at least eight. A rank-one $M=ab^t$ cannot
satisfy collinearity: $M_{ii}=0$ makes the nonempty supports of $a,b$
disjoint, so $u^tM$ and $u^tM^t$ lie on two distinct lines.
Thus $\operatorname{rank}M\ge2$. The pointwise-collinearity argument
used in Lemma~\ref{m3draft:tensor-lemmas} gives $M^t=\rho M$ for
one scalar in $F$; transposition gives $\rho^2=1$.
If $\rho=-1$, the two adjacent corners give the two traceless
diagonal lines. Together with the three upper directions they fill
a five-dimensional subspace of the kernel of outputs $21,32$.
The image has dimension seven and those two rows are independent,
so that kernel is exactly this five-space and trace vanishes on it.
Trace would consequently be a linear combination of the $21,32$
rows, contrary to Proposition~\ref{m3draft:strong-seed}. Therefore
$\rho=1$.
\end{proof}

Choose original slots $i\ne j$ with $M_{ij}\ne0$. Then both
$A_{ij}$ and $A_{ji}$ are nonzero, since their closed-path
specializations are $M_{ij}=M_{ji}$. Keep precisely these two
original inputs free, $x_i=X,x_j=Y$, fixing the other four to diagonal
matrices. Diagonal parts of either free input give zero: the other
input is then the sole off-diagonal exception and $c=0$. Direct
word paths therefore give, for hollow $X,Y$ and distinct $r,s,t$,
\begin{equation}
 F(X,Y)_{rt}=a_{rst}X_{rs}Y_{st}+b_{rst}Y_{rs}X_{st},               \label{m3draft:weighted-offdiagonal}
\end{equation}
and for each unordered pair $\{r,s\}$ the diagonal contribution
\begin{equation}
       k_{rs}(X_{rs}Y_{sr}+Y_{rs}X_{sr})(E_{rr}+E_{ss}).           \label{m3draft:weighted-diagonal}
\end{equation}
Here the two equal endpoint coefficients use $M=M^t$ and
\eqref{m3draft:corner}. The off-diagonal coefficients are
vertex-permuted copies of $A_{ij},A_{ji}$, and the closed coefficients
are copies of $M_{ij}$. All belong to the \emph{same} polynomial ring
in the four frozen diagonal inputs; none depends on a diagonal
coordinate in the two occupied slots. Each is nonzero as a polynomial.
One actual choice off their finitely many zero loci makes every
$a_{rst},b_{rst},k_{rs}$ nonzero simultaneously. Equations
\eqref{m3draft:weighted-offdiagonal}--\eqref{m3draft:weighted-diagonal}
are then an exact restriction of $f$ on full $X,Y$, not just an equality
of triangular symbols. In particular $X=E_{12},Y=E_{23}$ gives a
nonzero rank-one nilpotent actual value.

\begin{proposition}
\label{m3draft:weighted-slot}
Any ordinary traceful multilinear polynomial with the exact actual
restriction \eqref{m3draft:weighted-offdiagonal}--\eqref{m3draft:weighted-diagonal},
with all displayed weights nonzero, has full image on $M_3$.
\end{proposition}
\begin{proof}
Fix hollow $Y$ with all six entries nonzero and write
$z_{rs}=X_{rs}/Y_{rs}$. The three pair-diagonal matrices
\[
 D_1=E_{11}+E_{22},\qquad D_2=E_{22}+E_{33},\qquad D_3=E_{33}+E_{11}
\]
are independent: their determinant in the diagonal basis is two.
Thus zero diagonal output is equivalent to $z_{sr}=-z_{rs}$.
With $x=z_{12},y=z_{23},z=z_{31}$, the forward off-diagonal
zero equations are
\[
 a_{123}x+b_{123}y=0,\qquad
 a_{231}y+b_{231}z=0,\qquad
 a_{312}z+b_{312}x=0.
\]
Together with the other three they are six equations whose coefficients
are independent of $Y$, after cancellation of its nonzero entry
products. The first two rows are independent, so their common kernel
has dimension at most one. Hence the original $X$-slot has rank five
or six. A rank-six instance is covered by
Theorem~\ref{m3draft:rank-six}.

In the remaining case the reduced six-equation matrix has rank two.
Its kernel vector $(h_{12},h_{23},h_{31})$ has every coordinate
nonzero, since a zero propagates through the three forward equations.
Set $h_{sr}=-h_{rs}$. For every $Y$ in the six-edge torus,
$F(H\mathbin{\odot}Y,Y)=0$, where $\odot$ is entrywise multiplication.
This is a polynomial identity, hence holds for every hollow $Y$.
The invertible input change gives an alternating bilinear map
\[
                         T(Z,Y)=F(H\mathbin{\odot}Z,Y).
\]
Its diagonal coefficients are
$\gamma_{rs}(Z_{rs}Y_{sr}-Y_{rs}Z_{sr})D_{rs}$, with
$\gamma_{rs}=k_{rs}h_{rs}\ne0$; its off-diagonal entries are
\[
               T(Z,Y)_{rt}=\eta_{rst}(Z_{rs}Y_{st}-Y_{rs}Z_{st}),
               \qquad \eta_{rst}=a_{rst}h_{rs}\ne0.
\]
The second equality of coefficients follows from
$a_{rst}h_{rs}+b_{rst}h_{st}=0$.

Orient the cycles as $(12,23,31)$ and $(21,32,13)$ and write
$Z=(x,y),Y=(u,v)$ accordingly. The opposite-cycle output is an
invertibly weighted copy of $x\times u$, and the other-cycle output
is an invertibly weighted copy of $y\times v$. The diagonal is
\[
                         \sum_{\ell=1}^3
                      \gamma_\ell(x_\ell v_\ell-u_\ell y_\ell)D_\ell.
\]
At $Y_0$ with $u=(1,1,1),v=0$, the image $S_{Y_0}$ is the direct
sum of all diagonals and a two-plane in the opposite directed cycle.
That plane contains no coordinate axis: its defining linear equation
has all coefficients nonzero, as does the plane perpendicular to
$(1,1,1)$ before the invertible coordinate weights.
It follows that $S_{Y_0}\cap\mathfrak{sl}_3$ contains no nonzero
rank-one matrix. In fact two nonzero diagonal entries of a rank-one
matrix force both opposite off-diagonal entries nonzero, while this
support permits only one. A traceless rank-one member therefore has
all diagonal entries zero. A matrix on one directed three-cycle has
rank equal to its number of nonzero entries. Rank one would then
require a coordinate axis, which the two-plane excludes.

To obtain identity exclusion, take $u,v$ with every coordinate nonzero.
Zero off-diagonal output forces $x=\alpha u,y=\beta v$, so the
diagonal output is
$(\alpha-\beta)\sum\gamma_\ell u_\ell v_\ell D_\ell$.
Since $I=(D_1+D_2+D_3)/2$, its membership in the image requires
\[
                   \gamma_1u_1v_1=\gamma_2u_2v_2=\gamma_3u_3v_3.
\]
It fails, for example, at
$u=(1,1,1)$, $v=(\gamma_1^{-1},2\gamma_2^{-1},3\gamma_3^{-1})$.
At this point the kernel is precisely $KY$, and the rank is five.

Because $T$ is alternating, every frozen map has rank at most five
(the zero background has rank zero). Thus the rank-five traceful
locus $\Omega$ is a nonempty open subset of the irreducible hollow
$Y$-space, containing $Y_0$ and the latter example. Its images form
a rank-five bundle and its trace-zero images a rank-four bundle.
Identity exclusion is a nonempty open condition. Rank-one avoidance
is another nonempty open condition by the proper projective-incidence
argument in Theorem~\ref{m3draft:rank-five}, witnessed by $Y_0$.
They intersect in this same irreducible $\Omega$, and that intersection
has an actual $K$-point. At that \emph{one} background the original
$X$-slot therefore satisfies all three hypotheses of
Theorem~\ref{m3draft:rank-five}. The theorem also handles the possibility
that its unrestricted generic rank, away from this diagonal chart,
is larger than five, by applying the rank-six theorem.
\end{proof}

\subsection{Generic rank eight and symbol rank at least two}
\label{m3draft:rank-eight-section}

\begin{proposition}\label{m3draft:rank-eight}
Under the mixed triangular setup, if the full differential has generic
rank eight and $r=\operatorname{rank}A\ge2$, the unique corrected
$31$ normal quadratic is nonzero at generic triangular points.
Consequently there is a flat point over a nonzero multiple of $E_{13}$.
\end{proposition}
\begin{proof}
Work first over $F=K(D)$ and then with independent $u,v,w$. On
$W_0=X\oplus Y$ let $q=q_{31}$ and let $T$ be the diagonal part of
the differential. Path weights give
\begin{equation}
                 T(x,y)=(p_u(x),h_u(x)+k_v(y),s_v(y)).             \label{m3draft:diagonal-controls}
\end{equation}
Here $p_u,h_u$ depend linearly on $u$, and $k_v,s_v$ linearly on
$v$, and no $w$ occurs. The two corner maps have the same generic
rank $c\in\{0,1,2\}$ by vertex permutation. The two vectors
\eqref{m3draft:rhos} lie in $\ker T$, are radical for $q$, and remove
the $12,23$ controls by \eqref{m3draft:rho-controls}. Every vector of
$\ker T$ can therefore be moved to $\ker(df\bmod KE_{13})|_{W_0}$
without changing $q$, and then corrected by an upper vector to the
full differential kernel, again without changing $q$ by
\eqref{m3draft:constant-normal}. It suffices to find a nonzero
restriction of $q$ to $\ker T$, unless an $E_{31}$ direction is
explicitly needed below.

Suppose first $r\ge3$. If $c\le1$, then $\operatorname{rank}T\le2$.
Restricting a quadratic form to codimension at most two lowers its
rank by at most four, so $\operatorname{rank}(q|_{\ker T})\ge2r-4>0$.
If $c=2$ and $q|_{\ker T}=0$, restrict to
$X_0\oplus Y_0=\ker p_u\oplus\ker s_v$. The restrictions
$h_0,k_0$ are both nonzero, and the pure bilinear quadratic $q_0$
vanishes on $h_0+k_0=0$. Hence
$q_0=(h_0+k_0)(a(x)+b(y))$. Its pure bidegree $(2,0)$ part
$h_0a$ and pure bidegree $(0,2)$ part $k_0b$ vanish. Therefore
$a=b=0$ and $q_0=0$. A bilinear form vanishing on
$\ker p_u\times\ker s_v$ has the form
\[
                         q=p_u B+C s_v,
\]
so its matrix rank is at most two, a contradiction. This proves the
assertion for $r\ge3$.

Now let $r=2$ and assume, seeking a contradiction, that the quadratic
vanishes on the \emph{entire} full differential kernel generically.
In particular it vanishes on $\ker T$. If the corner matrix $M$ is
zero, then $T=0$ and $q\ne0$, a contradiction. For $M\ne0$ the
endpoint rows $p_u,s_v$ are nonzero. If $c=2$, the same bidegree
argument shows
\begin{equation}
                         q|_{\ker p_u\times\ker s_v}=0.          \label{m3draft:bilinear-vanishing}
\end{equation}
If $c=1$, the middle rows are multiples of the endpoint rows and
$\ker T=\ker p_u\times\ker s_v$, so the same conclusion holds.

A fixed bilinear form of matrix rank two cannot satisfy
\eqref{m3draft:bilinear-vanishing} for independent generic $u,v$
unless the spans of the $p_u$ and the $s_v$ each have dimension one.
Indeed, fix generic $v$. For $y\in\ker s_v$, the functional
$q(\,\cdot\,,y)$ belongs to the line $Fp_u$ for every generic $u$.
If those lines span dimension at least two, their intersection is
zero, forcing $q(\,\cdot\,,\ker s_v)=0$ and matrix rank at most one.
The symmetric argument applies to $s_v$. This reasoning can be made
over independent transcendental parameter copies, so it is a generic
identity over $F$, not a choice of incompatible specializations.
It follows that $\operatorname{rank}M=1$.

Write $M=ab^t$, with disjoint nonempty supports
$I=\operatorname{supp}a$, $J=\operatorname{supp}b$, since $M_{ii}=0$.
The other corner row is obtained from $\sigma(M)^t$, so its fixed
support is $I$ while that of the first row is $J$. Thus both corner
jets actually have rank two. We may write
\begin{equation}
 p_u=\alpha(u)p,\qquad s_v=\delta(v)s,\qquad
 q(x,y)=p(x)B(y)+C(x)s(y),                         \label{m3draft:rank-two-decomposition}
\end{equation}
where $p,s,B,C$ are defined over $F$, $p$ has support $J$, $s$ has
support $I$, and $\alpha,\delta$ are nonzero. Since $q$ has matrix
rank two, $B$ is not proportional to $s$ and $C$ is not proportional
to $p$. The row $h_u$ is independent of $p$, and $k_v$ of $s$.
Consequently $T$ has rank three; its kernel projects onto all of
$\ker p$ in $X$ and all of $\ker s$ in $Y$.

Introduce the $E_{31}$ source amplitudes $z$. The two negative rows
on them are
\[
 \beta_v(z)=v^tA(D^{(2,3,1)})z,\qquad
 \gamma_u(z)=z^tA(D^{(3,1,2)})u.
\]
They are independent, since the full image at rank eight is precisely
the hyperplane with $31$ coordinate zero. Set
$Z=\ker\beta_v\cap\ker\gamma_u$, a codimension-two space over
$F(u,v)$, independent of $w$.

The following mixed equivariance identities hold for every
full source vector $\xi$:
\begin{equation}
 (d^2f_a(\rho_{21},\xi))_{31}=-(df_a\xi)_{32},\qquad
 (d^2f_a(\rho_{32},\xi))_{31}=(df_a\xi)_{21}.       \label{m3draft:mixed-equivariance}
\end{equation}
They follow by differentiating covariance with $E_{21}$ or $E_{32}$
and taking output $31$. The extra differential term has zero
$31$ coordinate; the upper part of the conjugation tangent contributes
nothing by \eqref{m3draft:constant-normal}. Thus both $\rho$ directions
are radical for the normal Hessian restricted to $W_0\oplus Z$.
They can remove upper controls without altering any pairing used
below. Subsequent upper source corrections also alter no such pairing.

For $z\in Z$, the diagonal part of $df_a(zE_{31})$ is affine-linear
in $w$. Its homogeneous $w$ part occurs only at endpoints $11,33$
and is the $13$ two-cycle jet. Write its vertex-relabeled rank-one
matrix as $M^{13}=a^{13}(b^{13})^t$ and let $\sigma_{13}$ swap
labels $1,3$. These two endpoint terms are
\begin{equation}
 \begin{split}
 d_1(w,z)&=(w^ta^{13})((b^{13})^tz),\\
 d_3(w,z)&=(w^t\sigma_{13}(b^{13}))
                          (\sigma_{13}(a^{13})^tz).
 \end{split}                                                     \label{m3draft:endpoint-jets}
\end{equation}
Their two $w$ forms have disjoint supports $I,J$ and are independent.
Their corresponding $z$ forms have supports $J,I$.

Choose a right inverse of the surjective map $T$ over $F(u,v)$,
independent of $w$, and solve
\[
                    T(x(w),y(w))=-\operatorname{diag}(df_a(zE_{31})).
\]
The solutions are affine-linear in $w$. Their homogeneous parts
$x_1,y_1$ satisfy
\[
 \alpha p(x_1)=-d_1(w,z),\qquad
 \delta s(y_1)=-d_3(w,z),\qquad h_u(x_1)+k_v(y_1)=0.
\]
After the control adjustments justified by
\eqref{m3draft:mixed-equivariance}, the direction
$zE_{31}+x(w)+y(w)$ is in the full kernel. Likewise each
$\kappa=(\kappa_x,\kappa_y)\in\ker T$, chosen independently of
$w$, has a full-kernel lift preserving the pairings.

By our contradiction assumption their polarized normal pairing is
zero. The raw pairing between $zE_{31}$ and $\kappa$ contains no
$w$: an $E_{31},E_{21}$ pair requires an $E_{12}$ background edge
to end at $31$, and an $E_{31},E_{32}$ pair requires an $E_{23}$.
Taking the homogeneous $w$ coefficient in the pairing and using
\eqref{m3draft:rank-two-decomposition} therefore gives
\begin{equation}
 0=p(x_1)B(\kappa_y)+C(\kappa_x)s(y_1)
   =-\frac{d_1(w,z)}\alpha B(\kappa_y)
    -\frac{d_3(w,z)}\delta C(\kappa_x).             \label{m3draft:w-pairing}
\end{equation}
Here $p(\kappa_x)=s(\kappa_y)=0$ explains the absent two polarized
terms. The control corrections vanish by
\eqref{m3draft:mixed-equivariance} and \eqref{m3draft:constant-normal}.
Independence of the $w$ forms in \eqref{m3draft:endpoint-jets}, the
surjective projections of $\ker T$, and the nonproportionality of
$B,s$ and $C,p$ show that both $b^{13}$ and
$\sigma_{13}(a^{13})$ annihilate $Z$. They are independent; hence
\begin{equation}
 \operatorname{span}(\beta_v,\gamma_u)
      =R:=\operatorname{span}(b^{13},\sigma_{13}(a^{13})),          \label{m3draft:fixed-plane}
\end{equation}
a fixed plane over $F$ with one nonzero $J$-supported vector and one
nonzero $I$-supported vector.

Pass to the quotient by this fixed plane. Since $\beta_v$ and
$\gamma_u$ depend linearly on independent variables, each coefficient
vanishes in the quotient. Their coefficient matrices have rank two,
so their row spaces equal $R$. Their path formulas, followed by the
inverse diagonal-label field automorphisms, show that both row and
column supports of $A$ lie in $I\cup J$, and its row space contains
both a nonzero $I$-supported vector and a nonzero $J$-supported vector.
Only preservation of zero coordinates under field automorphisms is
used; no invariance of the plane $R$ is assumed.
On the other hand reversing the path in
\eqref{m3draft:rank-two-decomposition} yields
\[
                             A=\eta V^t+U\theta^t,
\]
where $\eta$ has precisely support $I$ and $\theta$ precisely support
$J$. The zero diagonal forces $V_i=0$ for $i\in I$ and $U_j=0$
for $j\in J$. If $L$ is the complement of $I\cup J$, absence of
$L$-columns and $L$-rows forces $V_\ell=U_\ell=0$ for $\ell\in L$
(use any nonzero entry of $\eta$ or $\theta$). Thus $A$ is supported
only in $I\times J$. Its row space is wholly $J$-supported, contrary
to \eqref{m3draft:fixed-plane}. This contradiction proves the
nonvanishing of the full-kernel quadratic when $r=2$.

Finally choose the eight independent non-$31$ output controls.
Their local fixed-value fiber is smooth by the Jacobian criterion~\cite{smooth} of dimension $54-8=46$.
The remaining corrected equation has nonzero quadratic initial term,
so it is a nonzero nonunit in a regular local domain and cuts dimension
by one. The full fiber has the expected dimension $45$; miracle
flatness applies. All generic conditions hold on a common nonempty
open set, providing an actual triangular $K$-point as claimed.
\end{proof}

\subsection{Original slots for rank-one symbols}
\label{m3draft:rank-one-symbol-section}

\begin{proposition}\label{m3draft:rank-one-symbol}
If the mixed two-step symbol $A$ has rank one, one actual original
full slot has rank at least six. This conclusion is independent of
the generic triangular differential rank and of the two-cycle jets.
\end{proposition}
\begin{proof}
Write $A=\alpha\beta^t$ over $F$. Its zero diagonal forces disjoint
nonempty supports $I=\operatorname{supp}\alpha$ and
$J=\operatorname{supp}\beta$. Choose $i\in I,j\in J$. Then the
polynomial $A_{ij}$ is nonzero and $A_{ji}=0$ identically.
Keep precisely the original slots $x_i=X,x_j=Y$ free and fix the
other four to diagonal matrices. The polynomial $A_{ij}$ is
independent of diagonal coordinates in slots $i,j$. Thus all six
vertex-permuted coefficients
\[
          c_{rst}=A_{ij}(D^{(r,s,t)}),\qquad r,s,t\text{ distinct},
\]
are nonzero in the same polynomial ring of the other four diagonal
inputs. Their product is nonzero. Choose one actual background where
all six are nonzero simultaneously.

On hollow $X,Y$, a word path with off-diagonal output $(r,t)$ must
use the third vertex $s$ and the two free edges. Its reverse-order
coefficient is the corresponding permutation of $A_{ji}$, which
is zero. Hence the exact off-diagonal output is
\[
                         f(\ldots,X,\ldots,Y,\ldots)_{rt}
                                   =c_{rst}X_{rs}Y_{st}.
\]
Closed two-vertex paths contribute only to diagonal outputs.
Freeze this actual $Y$ to have all six hollow entries equal to one
and diagonal zero. On the six hollow matrix units of the original
$X$ slot, the hollow projection is
\[
 \begin{array}{lll}
 E_{12}\mapsto c_{123}E_{13},&E_{13}\mapsto c_{132}E_{12},&
 E_{21}\mapsto c_{213}E_{23},\\
 E_{23}\mapsto c_{231}E_{21},&E_{31}\mapsto c_{312}E_{32},&
 E_{32}\mapsto c_{321}E_{31}.
 \end{array}
\]
In the order $(12,13,21,23,31,32)$ its determinant is
\[
                          -c_{123}c_{132}c_{213}c_{231}c_{312}c_{321}\ne0.
\]
Therefore the \emph{full} original-slot map has rank at least six.
The hollow projection only certifies its rank; it is not substituted
for the full-slot map in Theorem~\ref{m3draft:rank-six}. Tracefulness
and that theorem give full actual image. Nothing here asserts
triangular flatness, which need not hold for rank-one symbols.
\end{proof}

\subsection{Proof of the image theorem in size three}
\label{m3draft:assembly-section}

\begin{lemma}
\label{m3draft:flat-to-image}
Let $h:M_3(K)^m\to M_3(K)$ be ordinary multilinear and traceful.
If it is flat at a point with value $\lambda E_{13}\ne0$, then its
actual image is all of $M_3(K)$.
\end{lemma}
\begin{proof}
The flat locus is open~\cite{flatlocus}, so restrict to a flat open
source neighborhood. A flat morphism of finite presentation is open~\cite{flatopen}, and its target-open image contains
$\lambda E_{13}$. Every $K$-point of this open image has a nonempty
finite-type fiber, hence a $K$-point by algebraic closedness.
Thus it is an actual-image neighborhood. The image is invariant under
scalar multiplication (scale one original input) and conjugation
(conjugate all inputs). Conjugating the open set, assume it contains
$E_{13}$.

For a nonscalar target $B_0$, choose $v$ with $v,B_0v$ independent;
otherwise every vector is an eigenvector and $B_0$ is scalar.
Use $B_0v$ as first basis vector and $v$ as third. The conjugate
$C$ has $C_{13}=1$. For $t\ne0$, put
\[
 \Gamma(t)=t^2\operatorname{diag}(t^{-1},1,t)
                       C\operatorname{diag}(t,1,t^{-1}).
\]
Its entry exponents are $2+e_i-e_j$ with $(e_1,e_2,e_3)=(-1,0,1)$;
they are nonnegative and only the $13$ exponent is zero. This
polynomial curve therefore has $\Gamma(0)=E_{13}$. Its inverse image
of the open neighborhood contains some nonzero $t_0$. Undoing the
scalar multiplication and conjugation gives $C$ and then $B_0$ as
actual values. This treats every nonscalar Jordan type, not just
cyclic matrices. The traceful clock--shift argument in the proof of
Theorem~\ref{m3draft:rank-six} supplies all scalars.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{m3draft:main}]
If $c(f)\ne0$, choose an original slot $s$ with $c_s\ne0$ and an
actual regular diagonal $D$. The slot
$c_s\operatorname{ad}_D^5:M_3\to M_3$ has exactly the six-dimensional
hollow image. Theorem~\ref{m3draft:rank-six} applies.

If $c(f)=0$ and $f\in W_6$, apply the arbitrary-$W_6$ traceful
classification, Theorem~\ref{w6draft:W6-mixed}. Its hypothesis of
nonzero cyclic class follows from $\operatorname{tr}f\ne0$.
This invokes the theorem for arbitrary simultaneous coefficients
across all ninety ordered products, not a sum of independently
attained values or a single-pairing special case.

Otherwise Lemma~\ref{m3draft:filtration} supplies a nonzero symbol
$A$. Proposition~\ref{m3draft:strong-seed} puts the generic full
triangular rank $R$ in $\{7,8\}$. If $r=1$, use
Proposition~\ref{m3draft:rank-one-symbol}, regardless of $R$.
For $R=7$ and $M=0$, Proposition~\ref{m3draft:rank-seven-zero}
and Lemma~\ref{m3draft:flat-to-image} apply. For $R=7$ and $M\ne0$,
Lemma~\ref{m3draft:symmetric-corner} and the exact two-free-slot
restriction yield Proposition~\ref{m3draft:weighted-slot}. Finally,
for $R=8$ and $r\ge2$, Proposition~\ref{m3draft:rank-eight} and
Lemma~\ref{m3draft:flat-to-image} apply. These alternatives exhaust
all possibilities. All conclusions concern actual $K$-valued
original tuples, with every extension-field target descended through
its full affine fiber.
\end{proof}

\section{Two free original inputs and the mixed proper-sextic layer}\label{sec:proper-mixed}
\label{mx:section}
Throughout this section $K$ is algebraically closed of characteristic zero,
$f\in K\langle x_1,\ldots,x_6\rangle$ is ordinary multilinear and proper,
and $f\in\operatorname{Id}(UT_2)$ but
$f\notin\operatorname{Id}(UT_3)$. Proper means that every original unit
substitution is the zero free polynomial. The standard triangular-identity
filtration identifies this layer with $c(f)=0$ and $f\notin W_6$.
Write $\mathcal H_n$ for the vector space of hollow $n\times n$ matrices.
All statements about images concern single actual evaluations over $K$.

\subsection{Local images and two-input restrictions}

\begin{lemma}\label{mx:actual-image}
Let $p$ be an ordinary multilinear polynomial. If its actual image contains
an open neighborhood of a nonzero rank-one square-zero matrix in $M_n$,
and $\operatorname{tr}p$ is not identically zero, then its image is $M_n$.
If $p$ is identically traceless and its image contains such a relative open
neighborhood in $\mathfrak{sl}_n$, its image is $\mathfrak{sl}_n$.
A smooth evaluation chart, or a flat point of the full evaluation map,
over that matrix supplies the required actual open neighborhood.
\end{lemma}
\begin{proof}
Conjugate and scale the neighborhood to contain $E_{12}$. For a nonscalar
matrix $A$, choose $v$ with $v,Av$ independent and a basis making the
$(1,2)$ entry of a conjugate $B$ equal to one. The curve
\[
 t^2\operatorname{diag}(t^{-1},t,1,\ldots,1)B
       \operatorname{diag}(t,t^{-1},1,\ldots,1)
\]
extends to $t=0$ with value $E_{12}$: all entry exponents are nonnegative
and only position $(1,2)$ has exponent zero. The inverse image of the
actual open neighborhood contains some nonzero $t$. Undoing conjugation
and absorbing the scalar into one original multilinear input gives $A$.
In the traceless case every nonzero target is nonscalar, and zero is
obtained by setting one original input to zero.

In the traceful case use the clock--shift homogeneous basis
$Z^aX^b$, $(a,b)\in(\mathbb Z/n)^2$. Expand a nonzero-trace evaluation
multilinearly in this basis. Some basis tuple has nonzero-trace output.
Every word has the same total grade, and only the degree-zero component
$KI$ has nonzero trace. Thus $p$ attains a nonzero scalar, and original-slot
scaling gives every scalar. Smooth maps and flat locally finitely
presented maps are open near the specified point. A nonempty finite-type
fiber over a $K$-point has a $K$-point, so this openness concerns actual
values, not only geometric image closures.
\end{proof}

The triangular restriction has the form
\[
 f(D_l+u_lE_{12}+v_lE_{23}+w_lE_{13})
       =u^{\mathsf T}A(D)vE_{13},\qquad A\ne0,
\]
and $A_{ii}=0$ by original multilinearity. Choose original slots $i,j$,
leave their inputs $X,Y$ free, and make the other four inputs diagonal.

\begin{lemma}\label{mx:chart}
The resulting actual map $F_D(X,Y)$ ignores the diagonal parts of $X,Y$.
For distinct matrix vertices its coordinates are
\begin{align}
 (F_D)_{rt}&=\sum_{s\ne r,t}
       \bigl(a_{rst}X_{rs}Y_{st}+b_{rst}Y_{rs}X_{st}\bigr),\label{mx:offdiag}\\
 (F_D)_{rr}&=\sum_{s\ne r}q_{rs}
       \bigl(\alpha X_{rs}Y_{sr}+\beta Y_{rs}X_{sr}\bigr),\label{mx:diag}\\
 q_{rs}&=\prod_{l\notin\{i,j\}}(d_{lr}-d_{ls})=q_{sr}.
\end{align}
Here $a_{rst},b_{rst}$ are vertex relabelings of $A_{ij},A_{ji}$.
Their closed-path coefficients are respectively
$\alpha q_{rs},\beta q_{rs}$. Each nonzero symbol gives nonzero
polynomials for all its distinct-vertex relabelings, and these may be
made nonzero simultaneously at one actual diagonal background.
\end{lemma}
\begin{proof}
If one free input is diagonal and the other is a matrix unit, every
surviving word visits at most two vertices. After relabeling this is a
$UT_2$ evaluation, hence zero. Linearity proves the first assertion.
Two off-diagonal factors can reach $(r,t)$ only along a path
$r\to s\to t$, in one of the two orders of the original free slots;
closed paths give the diagonal formula. There is no third off-diagonal
factor. Properness permits an independent scalar translation in each
passive diagonal input. Its closed coefficient is linear in that input's
two vertex entries and translation invariant, hence contains their
difference. Multiplying the four differences leaves constants
$\alpha,\beta$. Their number is even, giving $q_{rs}=q_{sr}$.
A distinct-vertex relabeling is an injective renaming of independent
coordinates. The finite product of the nonzero weights is nonzero in
one polynomial ring, so a common actual background exists.
\end{proof}

\begin{lemma}\label{mx:derangement}
An $m\times m$ matrix with zero diagonal and off-diagonal entries
$c_{rs}y_{rs}$, where every $c_{rs}\ne0$ and $m\ge2$, has nonzero
determinant as a polynomial in the independent $y_{rs}$.
\end{lemma}
\begin{proof}
A derangement exists. Its determinant term has nonzero coefficient,
and different permutations have different directed-edge monomials.
Thus that term cannot cancel.
\end{proof}

\subsection{Leading trace tensors and two low-degree detectors}

\begin{lemma}\label{mx:trace-fiber}
Let $h=\operatorname{tr}f$ and $g=f-hI/n$. Suppose an actual tuple $a$
has $f(a)=N$ nonzero rank-one square-zero. Suppose a source control
space $W$ maps onto $\mathfrak{sl}_n$ under $dg_a$. If, for some $r\ge1$,
all ambient derivatives $d^qh_a$ vanish for $q<r$ and the nonzero tensor
$C=d^rh_a$ annihilates $W$ in any argument, then $f$ is flat at $a$.
Consequently its image is $M_n$.
\end{lemma}
\begin{proof}
The tangent space is $\ker dg_a+W$, so $C$ remains nonzero on
$(\ker dg_a)^r$. The fiber $g^{-1}(N)$ is smooth of dimension
$6n^2-(n^2-1)=5n^2+1$. A formal parametrization is
$a+u+O(u^2)$ with $u\in\ker dg_a$. Since every lower ambient trace
jet vanishes, the leading corrected trace term is exactly
$C(u,\ldots,u)/r!$, which is nonzero in characteristic zero. Thus the
trace germ is a nonzerodivisor in the regular local ring of this fiber.
The full $f$-fiber has local dimension $5n^2$, the expected dimension.
Miracle flatness applies to the smooth ambient source and target.
Lemma~\ref{mx:actual-image} finishes the proof.
\end{proof}

\begin{lemma}
\label{mx:diagonal-detector}
Let $n\ge4$. Let $P$ be an ordinary multilinear polynomial of degree
five, with $k\ge2$ inputs arbitrary and the other $5-k$ inputs diagonal.
If all values of this restriction are diagonal, the restriction is zero.
\end{lemma}
\begin{proof}
First let $k<n$. Expand the arbitrary inputs in matrix units. A diagonal
word value requires a closed Euler trail on their $k$ labeled directed
edges and hence uses at most $k$ vertices. Fix an output vertex $r$ and
choose an unused vertex $t$. Partition the surviving word contributions
by their last arbitrary-input edge. If their sum is nonzero, one subtotal
is nonzero. Change the terminal vertex of that last edge from $r$ to $t$.
Any surviving path from $r$ to $t$ now uses that edge last, since $t$ has
no outgoing arbitrary-input edge. On identifying every passive diagonal
entry at $t$ with its entry at $r$, the resulting off-diagonal coefficient
is exactly the chosen subtotal. It is therefore nonzero, a contradiction.
This works for every matrix-unit tuple and output coordinate.

Only two situations remain. For $k=5$, all inputs are arbitrary;
diagonal-valuedness and equivariance force scalar values. Thus $[z,P]$
is an identity of degree six on $M_n$. Since $6<2n$, it vanishes freely;
the center of a free algebra is $K$, contradicting positive degree unless
$P=0$. For $n=4,k=4$, write the single diagonal input as $D$.
Diagonal-valuedness gives $[D,P(D,Y_1,\ldots,Y_4)]=0$ for diagonal $D$.
Conjugation and density extend this to all $D$, making it a degree-six
identity of $M_4$ and hence a free identity. The free centralizer of $D$
is $K[D]$, incompatible with positive degree in the $Y$ inputs.
\end{proof}

\begin{lemma}
\label{mx:row-detector}
Suppose that, for all $X,Y$ and independent diagonal $D_l$,
\[\operatorname{tr}f(X,Y;D_1,\ldots,D_4)=0.\] Expand all four passive inputs as
$D_l+tZ_l$, and let $H_r$ be the first nonzero trace coefficient.
For $n\ge4$, after possibly interchanging the two original active
slots, $H_r$ is nonzero on the family
\[
 X=\sum_{t=2}^nx_tE_{1t},\qquad Y=0\oplus W,
 \quad W\in\mathcal H_{n-1}.
\]
All diagonal backgrounds and perturbations remain variable.
\end{lemma}
\begin{proof}
Choose a nonzero component indexed by $r$ perturbed slots. There are
$k=r+2$ free labeled inputs and $6-k$ diagonal inputs. Rotate each trace
word to start at $X$. Group coefficients by the cyclic order $\sigma$
of the free letters and by the allocation of diagonal letters to its
$k$ gaps. Diagonal letters within a gap commute; let $P_\sigma$ be the
resulting polynomial in gap-vertex diagonal coordinates. If every such
polynomial were zero, every matrix-unit evaluation would be zero:
a closed word follows one such cyclic order and identifies some of its
gap vertices. Thus some $P_\sigma\ne0$.

A simple directed $k$-cycle, with its labeled edges in order $\sigma$,
has that unique cyclic Euler order and detects $P_\sigma$. Whenever
$k\le n$, use it. Of the distinct $X,Y$ edges, at least one choice of
row edge has a tail avoided by both endpoints of the other edge; otherwise
a cycle of length at least three would have just those two edges.
Relabel the row tail as vertex one.

For $n=4,k=5$, the single diagonal letter makes $P_\sigma$ a nonzero
linear form in five gap coordinates. Contract one of the three
$Z$-labeled edges to a loop. A directed four-cycle with one loop still
has a unique cyclic Euler order. This identifies the two gap coordinates
at that edge. A linear form vanishes on this identification precisely
when it is a multiple of their difference. The three permitted edges
give three distinct difference lines, whose intersection is zero.
At least one contraction preserves the coefficient. The $X,Y$ edges
remain distinct nonloop cycle edges and can be oriented as required.

For $n=5,k=6$, $P_\sigma$ is a nonzero constant, and contracting any
$Z$ edge to a loop suffices. For $n=4,k=6$, choose two nonadjacent edges
among the four $Z$ edges and contract them. The two loops lie at distinct
vertices of a directed four-cycle. Its cyclic Euler order is unique:
each loop must be traversed at the visit to its vertex before leaving
along the cycle. Starting at a loop vertex and traversing its loop last
only rotates the same order. Thus the same constant survives. Again
$X,Y$ remain nonloop cycle edges. These cases exhaust $k\le6$.
They prove polynomial nonvanishing on one of the asserted irreducible
row families; no claim that both orientations work is needed.
\end{proof}

\begin{lemma}
\label{mx:minimal-tensor}
In the situation of Lemma~\ref{mx:row-detector}, let an actual row seed
have $H_r\ne0$. Then every ambient trace derivative below order $r$
vanishes there, and $d^rh$ annihilates both original active-slot tangent
spaces and all simultaneous-conjugation tangents.
\end{lemma}
\begin{proof}
Every passive-slot derivative of smaller order is a coefficient of an
identically zero lower $H_q$. Varying an active slot differentiates such
a zero coefficient and uses still fewer passive variations. Repeated
variation of a single original slot is zero by multilinearity.
The same argument at order $r$ with one active-slot variation proves
the asserted annihilation. The nonzero value of $H_r$ makes $d^rh\ne0$.
For the conjugation field $v_C(x)=([C,x_l])_l$, differentiate the global
identity $dh_x(v_C(x))=0$ a total of $r-1$ times. Every term except
$d^rh(v_C(a),\ldots)$ contains a lower derivative of $h$ and vanishes.
This also covers $r=1$ directly.
\end{proof}

\subsection{Directional symbols and zero closed paths}

\begin{theorem}\label{mx:directional}
If $A_{ij}\ne0$ and $A_{ji}=0$, then every traceful $f$ in the mixed
layer has image $M_n$ for every $n\ge4$.
\end{theorem}
\begin{proof}
In the exact chart $b=0$. Choose all $a_{rst}\ne0$. For a fixed $Y$,
the hollow projection of the original $X$-slot acts separately in each
row $r$ by the $(n-1)$-square matrix
\[
 (B_r)_{st}=\begin{cases}a_{rst}Y_{st},&s\ne t,\\0,&s=t,\end{cases}
 \qquad s,t\ne r.
\]
Lemma~\ref{mx:derangement} and a common nonempty open make all $B_r$
invertible simultaneously. The original full slot then has rank
$n^2-n$, since it kills diagonal inputs. This rank alone is not used
as an unproved higher-size surjectivity criterion.

If $\alpha\ne0$, choose also every $q_{rs}\ne0$. Let
$\sigma(s)=s+2$ cyclically and set $Y_{s,\sigma(s)}=1$, all other
entries zero. Each source $X_{rs}$, $s\ne r$, controls just output
$(r,\sigma(s))$, with nonzero path coefficient. The only missing position
in row $r$ is $(r,\sigma(r))$. No diagonal or first-superdiagonal position
of an upper Jordan matrix is missing for $n\ge3$. Solve those coordinates
individually and put all unused source entries zero. This gives every
Jordan form exactly, and conjugation gives every target.

Now let $\alpha=0$. The chart has zero diagonal output. Write
$h=\operatorname{tr}f=\operatorname{tr}(XG)$ and expand the other four
passive inputs as $D_l+tZ_l$, leaving $Y$ arbitrary. The constant
$G_0$ is zero by the trace pairing, and some $G_r\ne0$, $1\le r\le4$,
since the top coefficient is the nonzero ordinary quintic cyclic
polynomial. By Lemma~\ref{mx:diagonal-detector}, after separating
perturbed-slot components, $G_r$ has a nonzero off-diagonal entry.
Its nonvanishing and all $\det B_r\ne0$ hold at a common point of the
same irreducible $(D,Y,Z)$ parameter space. Relabel so
$(G_r)_{b1}\ne0$. Choose $X$ on the first hollow row with
$\operatorname{tr}(XG_r)\ne0$ and with every entry of $F_D(X,Y)$ on
that row nonzero. Both are complements of finitely many proper linear
hyperplanes because $B_1$ is invertible.

The value $N$ is rank-one square-zero. The original $X$-slot supplies
all hollow directions and the orbit directions $[E_{t1},N]$ supply the
$n-1$ independent traceless diagonal directions. The minimality of
$r$ kills every lower ambient trace derivative, including derivatives
in $Y$, and the first tensor kills the $X$-slot and conjugation controls.
The same differentiation argument as Lemma~\ref{mx:minimal-tensor}
applies. Lemma~\ref{mx:trace-fiber} proves the assertion.
\end{proof}

\begin{lemma}\label{mx:weighted-hollow}
On an index set $B$ of size $m\ge2$, let all $a_{rst},b_{rst}$ for distinct
indices and all $c_{rt}$ for $r\ne t$ be nonzero scalars. For hollow
$W,H$ and vectors $x,z$ set
\[
 T_W(H)_{rt}=\sum_{s\ne r,t}
    (a_{rst}H_{rs}W_{st}+b_{rst}W_{rs}H_{st}),\qquad
 R_x(z)_{rt}=c_{rt}z_rx_t.
\]
On a nonempty open set of $(W,x)$ the map $(H,z)\mapsto T_W(H)+R_x(z)$
is onto $\mathcal H_m$.
\end{lemma}
\begin{proof}
For $m=2$, $T=0$ and $R$ is onto when both $x$ entries are nonzero.
Inductively write $B=B_0\cup\{v\}$ and specialize $W=W_0\oplus0$.
Old controls cover old outputs. The new row is independently controlled
by $H_{vs}$ through $(a_{vst}W_{st})_{s,t\in B_0}$, and the new column
by $H_{sv}$ through $(b_{rsv}W_{rs})_{r,s\in B_0}$. Their determinants
are nonzero by Lemma~\ref{mx:derangement}. These opens meet the old
surjectivity open in one irreducible parameter space. First prescribe
old outputs, then correct any new-row/column leakage using these cross
controls; the latter alter no old output. This exhibits a nonzero
maximal minor. Its nonvanishing is open for unrestricted $W$.
\end{proof}

\begin{theorem}\label{mx:zero-cycle}
Suppose $A_{ij}\ne0$ and both closed-path coefficients $\alpha,\beta$
are zero. If $f$ is traceful, its image is $M_n$ for every $n\ge4$.
\end{theorem}
\begin{proof}
The directional case is Theorem~\ref{mx:directional}. Otherwise choose
one diagonal background with all $a,b$ nonzero, and put
\[
 X=\sum_{t=2}^nx_tE_{1t},\qquad Y=0\oplus W,
 \qquad N_{1t}=\sum_{s\ne1,t}a_{1st}x_sW_{st}.
\]
The value has just its first row. Variations of that row of $X$ give its
entire first-row output through a generically invertible weighted hollow
matrix. Variations of the first column of $X$ give the entire first-column
output through $(b_{rs1}W_{rs})$. Both determinants are nonzero by
derangements. Hollow lower-block variations $H$ of $X$ and variations
$z_r=\delta Y_{r1}$ give lower hollow output
\[
 T_W(H)_{rt}+b_{r1t}z_rx_t,
\]
which is onto by Lemma~\ref{mx:weighted-hollow}. These variations create
no first row or column; possible closed-path diagonal terms are zero.
All minors and all $N_{1t}\ne0$ hold on one nonempty open. Thus the two
original slots give the whole hollow target at a rank-one row seed;
conjugation gives the remaining traceless diagonals.

The trace is identically zero on this two-input chart. Expand the four
passive slots and choose its first nonzero trace coefficient. By
Lemma~\ref{mx:row-detector} it is nonzero on one of these same row families.
Swap the active slots if necessary; both directional symbols remain
nonzero. Intersect this trace open with all rank and weight opens in
$(D,W,x,Z)$. At the resulting actual point,
Lemma~\ref{mx:minimal-tensor} and Lemma~\ref{mx:trace-fiber} apply.
\end{proof}

\subsection{Nonzero closed paths and a reduced-target induction}

At a row seed $X=\sum_{t\ge2}x_tE_{1t}$, $Y=0\oplus W$, write
$N=\sum_{t\ge2}p_tE_{1t}$. Variations of the first row and first column
of $X$ have only the corresponding first-row/column output, with
weighted hollow matrices as above. Let $Q_n$ be the quotient target
represented by all diagonal coordinates and the hollow lower
$(n-1)$-square block; let $Q_n^0$ be its trace-zero subspace.
Reduced source controls are hollow lower-block variations $H$ of $X$,
$z_r=\delta Y_{r1}$, and orbit directions $o_r=[E_{r1},N]$.
Their diagonal and lower-row contributions are
\begin{align*}
 z_r:&\quad q_{1r}x_r(\alpha E_{11}+\beta E_{rr}),
       \qquad (z_r)_{rt}=b_{r1t}x_t\quad(t\ne r,\ t\ge2),\\
 o_r:&\quad p_r(E_{rr}-E_{11}),
       \qquad (o_r)_{rt}=p_t\quad(t\ne r,\ t\ge2).
\end{align*}

\begin{lemma}\label{mx:quotient-induction}
Suppose both directional symbols are nonzero. If $\beta\ne0$ and a
nonempty open row-seed family has surjective reduced controls onto
$Q_d$ for some $d\ge3$, then such a family exists in every size $n\ge d$.
If $\alpha=-\beta\ne0$, the same assertion holds with $Q_n^0$.
In either case one may impose, at the same actual point, invertibility
of both first-row/column slot matrices and $p_t\ne0$ for every $t$.
\end{lemma}
\begin{proof}
Adjoin one lower vertex $v$ and specialize $W=W_0\oplus0$, with
$x_v\ne0$. Work only in the reduced target at this specialization.
Old controls cover all old reduced entries, possibly with leakage into
the new lower row or column. Those are independently controlled by
$H_{vs},H_{sv}$ through the two weighted hollow matrices
$(a_{vst}W_{st})$ and $(b_{rsv}W_{rs})$ on the old lower vertex set.
Its size is $d-1\ge2$, so both determinant polynomials are nonzero.
Their opens intersect the old reduced-surjectivity open. These cross
controls change neither old reduced entries nor any diagonal entry,
because the new row and column of $W$ vanish.

The control $z_v$ has nonzero new diagonal coefficient
$\beta q_{1v}x_v$. Its additional $11$ entry is absorbed by old controls
in the full-target case. In the trace-zero case its diagonal contribution
is traceless; after prescribing the new diagonal, the old remaining
diagonal target has trace zero and is covered by old controls. Cross
controls remove its other contributions. Thus the enlarged reduced
target is covered.

This gives a nonzero reduced maximal minor for unrestricted $W$.
This does not imply invertibility of the full first-row/column matrices
at $W_0\oplus0$. Each of those determinant polynomials is separately
nonzero by Lemma~\ref{mx:derangement}. Their opens, the reduced open,
and the open $p_t\ne0$ intersect in the same irreducible parameter
space. Thus the required conditions hold simultaneously in the next size.

For general diagonal-dependent symbols, perform the induction over the
rational-function field of all passive diagonal entries. An old nonzero
minor remains nonzero after adjoining the new vertex coordinates, and
all new relabeled weights are nonzero in that field. The final finite
open conditions specialize to a $K$-point. No possibly exceptional fixed
old background is presumed to extend automatically. For a monomial
common-$D$ chart with nonzero weights at $D_n=\operatorname{diag}
(0,1,\ldots,n-1)$, the same induction may instead keep that $D_n$ fixed.
\end{proof}

\begin{theorem}\label{mx:nonsymmetric}
If $\alpha\ne\beta$ for some original pair, every traceful $f$ has image
$M_n$ for all $n\ge4$. If $\alpha=-\beta\ne0$, the two-input chart has
a smooth rank-one value as a map to $\mathfrak{sl}_n$ already for $n\ge3$.
\end{theorem}
\begin{proof}
A zero directional symbol is covered by Theorem~\ref{mx:directional}.
Otherwise all distinct-vertex weights can be chosen nonzero. For the
base size three write
\[
 x_2=x,\quad x_3=y,\quad W_{23}=u,\quad W_{32}=v,
 \quad p=a_{132}yv,\quad q=a_{123}xu.
\]
In coordinates $(11,22,33,23,32)$ the two lower-$X$ directions are
nonzero multiples of
\[
 (0,\alpha,\beta,0,0),\qquad(0,\beta,\alpha,0,0).
\]
The $z_2,z_3$ and orbit controls are
\begin{align*}
 z_2&=(\alpha q_{12}x,\beta q_{12}x,0,b_{213}y,0),\\
 z_3&=(\alpha q_{13}y,0,\beta q_{13}y,0,b_{312}x),\\
 o_2&=(-p,p,0,q,0),\qquad o_3=(-q,0,q,0,p).
\end{align*}
If $\alpha^2\ne\beta^2$, the first two controls span $E_{22},E_{33}$.
Modulo them, $z_2,o_2$ span coordinates $(11,23)$ on a nonempty open:
their determinant is
\[
 \alpha q_{12}a_{123}x^2u+a_{132}b_{213}y^2v\ne0
\]
as a polynomial. Its monomials are distinct, and the second coefficient
is nonzero. Then $z_3$ supplies coordinate $32$. Hence $Q_3$ is covered.
After swapping the slots if necessary, $\beta\ne0$, and
Lemma~\ref{mx:quotient-induction} gives a smooth full-target rank-one
chart in every size. Lemma~\ref{mx:actual-image} applies.

If $\alpha=-\beta\ne0$, the lower controls give
$K(E_{22}-E_{33})$. Modulo that line in $Q_3^0$, the same determinant
and $z_3$ give the remaining three directions. The induction gives
smooth $\mathfrak{sl}_n$ controls for every $n\ge3$.
When the original polynomial $f$ is traceful, the chart trace still vanishes identically.
For $n\ge4$, Lemma~\ref{mx:row-detector} detects the first nonzero
passive trace jet on this same row family. Intersect its open with all
rank conditions and apply Lemmas~\ref{mx:minimal-tensor}
and~\ref{mx:trace-fiber}. No uncorrected higher derivative is used.
\end{proof}

\subsection{Equal nonzero closed coefficients: rigidity and a common base}

\begin{theorem}\label{mx:symmetric}
If $\alpha=\beta\ne0$ for an original pair, then the actual image of $f$
is $M_n$ for every $n\ge4$.
\end{theorem}
\begin{proof}
Both symbols $a,b$ are nonzero because their closed specializations are
nonzero. At a size-three row seed normalize one lower-$X$ control to
$(0,1,1,0,0)$. Put
\[
 U=\alpha q_{12}x,\quad V=\alpha q_{13}y,
 \quad C=b_{213}y,\quad E=b_{312}x.
\]
The five columns
\[
 (0,1,1,0,0),\ (U,U,0,C,0),\ (V,0,V,0,E),\
 (-p,p,0,q,0),\ (-q,0,q,0,p)
\]
have determinant
\begin{equation}
 2pq(CE-UV)=2pqxy(b_{213}b_{312}-\alpha^2q_{12}q_{13}).
 \label{mx:symmetric-det}
\end{equation}
If its last parenthesis is a nonzero polynomial, intersect its open
with the nonzero-weight and row-seed conditions. This gives a smooth
$M_3$ row chart. Lemma~\ref{mx:quotient-induction}, now with
$\beta=\alpha\ne0$, gives every larger size. Interchanging the two
original slots gives the identical test for $a$.

It remains that both tests vanish identically. For the path
$r\to s\to t$ put, for each of the four passive slots,
\[
 P_l=d_{lr}-d_{ls},\qquad Q_l=d_{ls}-d_{lt}.
\]
Independent scalar translations show $a,b\in K[P_1,Q_1,\ldots,P_4,Q_4]$,
separately homogeneous of degree one in each pair. These eight gap
variables are independent: adjoining the middle entries gives an
invertible linear change from the twelve diagonal coordinates.
Reversing endpoints sends $(P,Q)$ to $(-Q,-P)$ and hence, at total
passive degree four, to $(Q,P)$. Equation~\eqref{mx:symmetric-det}
therefore says
\begin{equation}
 a(P,Q)a(Q,P)=\alpha^2\prod_lP_lQ_l,
 \qquad b(P,Q)b(Q,P)=\alpha^2\prod_lP_lQ_l.
 \label{mx:ufd-identity}
\end{equation}
This is an identity in eight independent variables, not on a special
one-parameter set.

The polynomial ring is a UFD. Every irreducible factor of $a$ or $b$
must be one of the eight coordinate variables. Separate degree one
forces exactly one choice per pair. Closed specialization $Q=-P$
fixes the scalar. Thus, for subsets $S,T\subseteq\{1,2,3,4\}$,
\begin{align}
 a(P,Q)&=(-1)^{|S|}\alpha
         \prod_{l\in S}P_l\prod_{l\notin S}Q_l,\label{mx:ufd-a}\\
 b(P,Q)&=(-1)^{|T|}\alpha
         \prod_{l\in T}P_l\prod_{l\notin T}Q_l.\label{mx:ufd-b}
\end{align}

Neither subset is empty or full. To prove this, make all four passive diagonals have equal entries at
$r,s$. They commute with $E_{rs}+\varepsilon E_{rr}$, which is
semisimple for $\varepsilon\ne0$. These five commuting semisimple inputs
are simultaneously diagonalizable. With the sixth input arbitrary,
the $UT_2$ identity makes the evaluation zero. Polynomial dependence
allows $\varepsilon=0$. Taking the other active edge to be $E_{st}$
proves $a(P,Q)=0$ when all $P_l=0$. The analogous argument with the
other edge proves vanishing when all $Q_l=0$. The same holds for $b$.
Consequently $s=|S|,t=|T|$ belong to $\{1,2,3\}$.

Now set all four passive diagonal matrices equal to $D$. The entire
chart, including its diagonal entries, becomes exactly
\begin{equation}
 F_{s,t}(D,X,Y)=\alpha\bigl(
  (-1)^s\operatorname{ad}_D^s(X)\operatorname{ad}_D^{4-s}(Y)
 +(-1)^t\operatorname{ad}_D^t(Y)\operatorname{ad}_D^{4-t}(X)\bigr).
 \label{mx:nine-types}
\end{equation}
Indeed all distinct-vertex coefficients agree by
\eqref{mx:ufd-a}--\eqref{mx:ufd-b}, all closed coefficients agree by
specialization, and diagonal source parts vanish. Only two off-diagonal
factors are possible in this original chart, so these formulas include
every term of $f$.

Put $\mathcal A=\operatorname{ad}_D$ on the hollow matrices, where
$D=\operatorname{diag}(0,1,2,3)$. This operator is invertible on that
space. Make the invertible changes in the two original slots
\[
 U=(-1)^s\mathcal A^sX,\qquad
 V=\mathcal A^{4-s}Y,\qquad h=s+t-4.
\]
Their inverses are $X=(-1)^s\mathcal A^{-s}U$ and
$Y=\mathcal A^{s-4}V$.
After division by $\alpha$, equation~\eqref{mx:nine-types} becomes
\[
 \Phi_h(U,V)=UV+(-1)^h\mathcal A^h(V)\mathcal A^{-h}(U).
\]
We construct the required chart for every integer $h$.
For this calculation number the four vertices $0,1,2,3$, with $d_i=i$.
Indices in $\{1,2,3\}$ are read cyclically. Take
\[
 U=E_{01}+E_{02}+E_{03},\qquad V=E_{12}+E_{23}+E_{31}.
\]
Then $\Phi_h(U,V)=U=:N$, a nonzero rank-one square-zero matrix.
All hollow $U,V$ variations correspond to variations of the two
original slots. Orbit directions arise from simultaneous conjugation
of all six original inputs.

The first-row $U$ variations give the whole first row by multiplication
by the cyclic permutation matrix $V$. The first-column $U$ variations
give the whole first column by a weighted cyclic permutation whose
weights are
\[
 (-1)^h\left(\frac{d_i-d_{i+1}}{d_{i+1}}\right)^h\ne0.
\]
It remains to control the ten-dimensional quotient consisting of the
four diagonal entries and the hollow lower block.

The reverse-edge variations $\dot U=E_{i+1,i}$ give
$E_{ii}+E_{i+1,i+1}$. Their lower-diagonal coefficient matrix is the
unsigned incidence matrix of a triangle, with determinant $2$.
Hence all three lower diagonal entries can be prescribed independently.
Work modulo these directions, and put
\[
 e_i=d_i-d_{i+1},\qquad B_i=(-1)^h(e_i/e_{i+1})^h.
\]
The forward-edge variations $\dot U=\sum_i\xi_iE_{i,i+1}$ have
only reverse-edge lower output, with coefficients
\[
 (L_h\xi)_i=\xi_i+B_i\xi_{i+1},\qquad
 \det L_h=1+\prod_iB_i=1+(-1)^h.
\]
Write $z_i$ for the output of $\dot V=E_{i0}$ and
$o_i=[E_{i0},N]$. Direct multiplication gives
\[
 z_i=E_{00}+E_{ii}+\sum_{j\ne i}(d_i/d_j)^hE_{ij},\qquad
 o_i=-E_{00}+E_{ii}+\sum_{j\ne i}E_{ij},
\]
where both sums range over the lower vertices.
The $o_i$ independently prescribe the three forward-edge lower entries.
The combinations
\[
 K_i=z_i-(d_i/d_{i+1})^h o_i
\]
leave those entries unchanged. Modulo the lower diagonal entries,
$K_i$ has root-diagonal coefficient
$R_i=1+(d_i/d_{i+1})^h$ and one reverse-edge coefficient
\[
 C_i=(d_i/d_{i-1})^h-(d_i/d_{i+1})^h.
\]

If $h$ is even, $L_h$ is invertible and $R_1=1+2^{-h}\ne0$.
Thus $K_1$ prescribes the root diagonal, and $L_h$ removes its
reverse-edge output.

If $h$ is odd, $L_h$ has rank two: its first two rows and columns
have determinant one, and its left kernel is spanned by
$(e_1^{-h},e_2^{-h},e_3^{-h})$.
After using its image, the remaining coordinates are the root diagonal
and the reverse-edge functional $\sum_i e_i^{-h}r_i$.
On these coordinates $K_1,K_2$ have matrix
\[
 \begin{pmatrix}R_1&R_2\\ \ell_1&\ell_2\end{pmatrix},\qquad
 \begin{gathered}
 R_1=1+2^{-h},\quad R_2=1+(2/3)^h,\\
 \ell_1=2^{-h}-3^{-h},\quad \ell_2=(2/3)^h-2^h.
 \end{gathered}
\]
Its determinant $R_1\ell_2-R_2\ell_1$ is nonzero. Indeed $R_1,R_2$
are positive rational numbers. For $h>0$ we have
$\ell_1>0>\ell_2$, whereas for $h<0$ the signs reverse.
This proves nonvanishing in $\mathbb Q$, hence in every
characteristic-zero field.

The reduced controls therefore have rank ten for every integer $h$.
Together with the six first-row and first-column controls, they give
rank sixteen for the full original evaluation map at the same
rank-one square-zero value. These are variations of two original
slots together with simultaneous conjugation of the original inputs.

Apply Lemma~\ref{mx:quotient-induction} starting at size four.
For \eqref{mx:nine-types} keep
$D_n=\operatorname{diag}(0,1,\ldots,n-1)$; all its distinct-vertex and
closed weights are nonzero products of powers of distinct differences.
This supplies actual smooth rank-one charts for every $n\ge4$.
Lemma~\ref{mx:actual-image} proves the result. Tracefulness is automatic
here from the nonzero symmetric closed pair.
\end{proof}

\subsection{Images in the mixed layer}

\begin{theorem}
\label{mx:traceful-complete}
Let $f$ be ordinary multilinear proper of degree six, an identity of
$UT_2$ but not of $UT_3$, with nonzero cyclic projection. Then
$f(M_n^6)=M_n$ for every $n\ge4$.
\end{theorem}
\begin{proof}
The nonzero cyclic derivative has degree five, below $2n$, so $f$ is
traceful in each stated size. If every closed coefficient is zero,
choose a nonzero $A_{ij}$ and use Theorem~\ref{mx:zero-cycle}, including
its directional subcase. Otherwise choose $M_{ij}\ne0$.
If $M_{ij}\ne M_{ji}$ use Theorem~\ref{mx:nonsymmetric}; if they are equal
use Theorem~\ref{mx:symmetric}. The closed coefficients have the common
four-difference form, so these are exactly the alternatives
$\alpha\ne\beta$ and $\alpha=\beta\ne0$.
This proves the assertion in all cases.
\end{proof}

\begin{theorem}
\label{mx:traceless-complete}
Under the same proper and triangular hypotheses, if the cyclic
projection is zero, then $f(M_n^6)=\mathfrak{sl}_n$ for every $n\ge3$.
\end{theorem}
\begin{proof}
The whole polynomial is trace zero. Equation~\eqref{mx:diag} with
$X=E_{rs},Y=E_{sr}$ gives $\beta=-\alpha$ for every pair.
If $A_{ij}\ne0,A_{ji}=0$, then $\alpha=\beta=0$. Fix $X$ generically.
For each target column the map in the hollow entries of $Y$ has the
weighted hollow coefficient matrix $(a_{rst}X_{rs})_{r,s\ne t}$.
By derangements all these matrices are invertible simultaneously at
one actual background. Thus every hollow target is one chart value,
and every traceless target is its conjugate.

If both directions of a selected nonzero pair survive and its closed
coefficients vanish, the hollow-control proof of
Theorem~\ref{mx:zero-cycle} applies already in size three:
Lemma~\ref{mx:weighted-hollow} has base $m=n-1=2$.
The two original slots give all hollow directions at a rank-one row
seed; conjugation gives all traceless diagonals. No trace detector is
needed because the whole $f$ is traceless. If any closed coefficient
is nonzero, the skew branch of Theorem~\ref{mx:nonsymmetric} gives the
same smooth $\mathfrak{sl}_n$ conclusion, with its size-three base and
all-size induction. These cases exhaust the nonzero symbol.
Lemma~\ref{mx:actual-image}, applied relatively in $\mathfrak{sl}_n$,
proves equality.
\end{proof}

\subsection{Completion of the proper classification}
\begin{theorem}\label{thm:proper-sextic-classification}
Let $f\in\Gamma_6$ and $n\geq3$. If $f$ is not an identity of $M_n$,
then
\[
 \Val_n(f)=\begin{cases}\slm_n,&\pi f=0,\\M_n,&\pi f\ne0.\end{cases}
\]
The identity case is $f=0$ when $n\geq4$, and $f\in Ks_6$ when $n=3$.
\end{theorem}
\begin{proof}
The identity statements and the trace test are Proposition~\ref{trace-test}.
If $c(f)\ne0$, apply Theorem~\ref{higher-uniform}. If $c(f)=0$ and
$f\in W_6$, apply Theorem~\ref{w6draft:W6-mixed}, including its explicit
$M_3$ identity exception. Otherwise Proposition~\ref{filtration} puts
$f$ in the nonzero mixed layer. In the trace-zero case,
Theorem~\ref{mx:traceless-complete} applies for every $n\geq3$.
In the traceful case use Theorem~\ref{m3draft:main} for $n=3$ and
Theorem~\ref{mx:traceful-complete} for $n\geq4$.
These are all cases of the proper filtration. None of these results
uses a classification of nonproper sextics or of lower-degree images.
\end{proof}

\section{Nonproper sextics: unit restrictions and trace lifting}
\label{sec:nonproper-complete}

Throughout this section $n\geq3$. We use the notation and properness
convention of Section~\ref{sec:preliminaries}. We now apply Theorem~\ref{thm:proper-sextic-classification}, whose proof
is independent of this section and of lower-degree image classifications.

We use the standard minimum-degree facts that a nonzero polynomial identity
of $M_n$ has degree at least $2n$, and a nonzero polynomial identity of
$\operatorname{UT}_3$ has degree at least six. We also use that the centralizer
of a free generator $D$ in a free associative algebra is $K[D]$. The geometric
steps below use miracle flatness and openness of flat morphisms locally of
finite presentation. The only special $M_3$ image input is the preceding
original-slot theorem~\ref{thm:original-slot-rank-six}.

\subsection{Image-preserving Lie substitutions}

\begin{lemma}\label{np:padding}
Let $q$ be a nonzero proper multilinear polynomial of degree $d$, where
$2\leq d\leq5$. There is a proper ordinary multilinear sextic $Q$ such that
\[
 \operatorname{Val}_n(Q)=\operatorname{Val}_n(q)\qquad(n\geq2).
\]
Consequently, by Theorem~\ref{thm:proper-sextic-classification},
for $n\geq3$ this common image is $M_n$ if $q$ is traceful and is
$\mathfrak{sl}_n$ if $q$ has identically zero trace.
\end{lemma}
\begin{proof}
For $r\geq2$ use the explicit right-normed polynomial
\[
 L_r(z_1,\ldots,z_r)
 =[z_1,[z_2,\ldots,[z_{r-1},z_r]\ldots]].
\]
Its image is exactly $\mathfrak{sl}_n$. Indeed, every value is
traceless. Conversely, Lemma~\ref{lem:hollow} and
$L_r(D,\ldots,D,Z)=\ad_D^{r-1}Z$ realize every hollow target and
then every traceless target by simultaneous conjugation.

Set $r=7-d$ and replace, for example, the first slot of $q$ by $L_r$ on
fresh disjoint variables:
\[
 Q(z_1,\ldots,z_r,x_2,\ldots,x_d)
 =q(L_r(z_1,\ldots,z_r),x_2,\ldots,x_d).
\]
It is ordinary multilinear of degree $r+d-1=6$ and proper: a unit in a new
leaf kills the Lie word, and a unit in an untouched slot kills $q$.
One image inclusion is immediate from substitution. Conversely, for every
actual input tuple,
\[
 q(A_1,A_2,\ldots,A_d)
 =q\left(A_1-\frac{\operatorname{tr}A_1}{n}I,A_2,\ldots,A_d\right).
\]
Realize the displayed traceless first input as one $L_r$-value. This realizes
the original $q$-value as one $Q$-value, proving equality of actual sets.

For $n\geq3$, the free nonzero $q$ is an actual nonidentity since
$d\leq5<2n$. Image equality makes $Q$ an actual nonidentity too. In
particular, when $n=3$, $Q$ cannot fall into the degree-six identity line.
Tracefulness or trace-zero image is preserved. Applying the already proved
proper-sextic theorem to this nonidentity $Q$ gives the asserted alternatives.
No classification through degree five is being assumed here.
\end{proof}

\subsection{Local trace lifting}

\begin{lemma}\label{np:trace-lift}
Let $f:(M_n)^6\to M_n$ be ordinary multilinear and traceful, put
$h=\operatorname{tr}f$ and $g=f-(h/n)I$. Suppose that at an actual input
$a$ the value $N=f(a)$ is nonzero rank-one square-zero. Suppose also that
there is a linear control space $W$ in the source tangent space such that
$dg_a(W)=\mathfrak{sl}_n$, and an integer $r\geq1$ satisfying
\[
 d^s h_a=0\ (s<r),\qquad C=d^r h_a\ne0,
 \qquad C(W,-,\ldots,-)=0.
\]
Then $f$ is flat at $a$, and $\operatorname{Val}_n(f)=M_n$.
\end{lemma}
\begin{proof}
The map $g$ is submersive at $a$ and its fiber through $a$ is smooth of local
dimension $6n^2-(n^2-1)=5n^2+1$. Since the source tangent space is
$\ker dg_a+W$, the nonzero symmetric tensor $C$ restricts nontrivially to
$(\ker dg_a)^r$. In formal local coordinates on the smooth fiber, its
parametrization is $a+u+O(u^2)$, with $u\in\ker dg_a$. All lower ambient
trace derivatives vanish. Thus the first term of the corrected trace is
$C(u,\ldots,u)/r!$, which is nonzero in characteristic zero. The trace
therefore cuts the regular local fiber by one nonzerodivisor. The local
$f$-fiber has dimension $5n^2$, the expected dimension. Miracle flatness
makes $f$ flat at $a$.

Restrict to a flat source neighborhood. Flat openness supplies a
Zariski-open neighborhood of $N$ in the actual image. More precisely, a
$K$-point in this target open has a nonempty fiber of finite type over the
algebraically closed field $K$, hence an actual $K$-point. Conjugate the
neighborhood to contain $E_{12}$.

If $A$ is nonscalar, it has a conjugate $B$ with $B_{12}=1$: choose a vector
$v$ for which $v,Av$ are independent and take these as the second and first
basis vectors. For $e=(-1,1,0,\ldots,0)$, the curve
\[
 t^2\operatorname{diag}(t^{e_i})B\operatorname{diag}(t^{-e_i})
\]
extends polynomially to $t=0$ with value $E_{12}$; every other entry has a
strictly positive power of $t$. Its inverse image of the target open
contains some nonzero $t$. Ordinary multilinearity makes the value set a
cone, and simultaneous conjugation preserves it, so undoing these operations
gives $A$ itself as an actual value.

For completeness, scalar values are obtained independently. Choose a
primitive $n$th root of unity and the clock--shift homogeneous basis
$U^aV^b$, $(a,b)\in(\mathbb Z/n)^2$, of $M_n$. Each homogeneous component
is one-dimensional; only its degree-zero component $KI$ has nonzero trace.
Expand a nonzero-trace evaluation of $f$ in this basis. Multilinearity gives
a homogeneous-basis tuple whose output has nonzero trace. Its output belongs
to the degree-zero component and is a nonzero scalar. Scaling an original
slot gives every scalar, including zero. Hence the whole actual image is
$M_n$.
\end{proof}

The tensor hypotheses in Lemma~\ref{np:trace-lift} will arise as follows.
Select one or two original active slots, and keep the other original slots
at diagonal or unit base values. Expand \emph{all} passive original slots,
including every unit slot, by arbitrary matrix perturbations. If $r$ is the
first nonzero trace coefficient on this parameter family, every ambient
trace derivative of order below $r$ vanishes at its base tuples. Indeed,
a derivative in an active slot differentiates an identically zero lower
coefficient, and multilinearity separates the subsets of passive slots.
The order-$r$ tensor annihilates every active-slot direction for the same
reason. It also annihilates every simultaneous-conjugation tangent:
differentiate the identity $dh_x(v_H(x))=0$ a total of $r-1$ times. All terms
involving lower trace derivatives vanish, leaving only
$C(v_H(a),-,\ldots,-)=0$. These are statements about the full original
source, not a source with its unit slots removed.

\subsection{Two elementary trace detectors}

\begin{lemma}\label{np:diagonal-output}
Let $n\geq4$. Restrict an ordinary multilinear polynomial of total degree
at most five by leaving at least two inputs arbitrary and making all others
diagonal or equal to $I$. If every restricted value is diagonal, then the
restricted polynomial is zero.
\end{lemma}
\begin{proof}
Delete the fixed unit letters. Let $k$ be the number of arbitrary inputs.
First suppose $k<n$. Expand these inputs into labeled matrix units. A
nonzero diagonal output requires a closed directed Euler walk with $k$
labeled edges, hence uses at most $k$ vertices. Choose an unused vertex $t$.
For a nonzero output at $(s,s)$, partition its word contributions by the
labeled arbitrary edge used last. Some subtotal is nonzero. Redirect the
end of that last edge from $s$ to $t$. In any surviving path from $s$ to $t$
this modified edge must be last, because $t$ has no outgoing arbitrary
edge. After setting each fixed diagonal entry at $t$ equal to its entry at
$s$, the resulting off-diagonal coefficient is exactly that nonzero
subtotal. This contradicts the assumed diagonal-valuedness.

It remains that $k\geq n$. If all retained inputs are arbitrary,
equivariance forces every value to be scalar. The commutator with a fresh
letter is then a matrix identity of degree at most six, less than $2n$.
It vanishes freely, forcing the original polynomial into the center $K$
of the free algebra, impossible in positive degree unless it is zero.
The only other case is $n=4$, $k=4$, with one diagonal letter $D$.
Diagonal output gives $[D,P(D,Y_1,\ldots,Y_4)]=0$ for diagonal $D$.
Equivariance extends this to diagonalizable $D$, then density to all $D$.
It is a degree-at-most-six identity of $M_4$, hence a free identity.
The free-generator centralizer is $K[D]$, incompatible with positive
multilinear degree in the $Y_i$. Thus this restriction is zero too.
\end{proof}

\begin{lemma}\label{np:three-vertex-detector}
Consider a linear combination $H$ of \emph{single traces} of ordinary
multilinear words, with $k$ distinct arbitrary letters, including selected
$X,Y$, and $j$ distinct diagonal letters, where
$3\leq k\leq6$ and $k+j\leq6$. Fixed unit letters have been deleted.
Each retained letter occurs exactly once in every word; products of traces
are not included. If $H$ is not identically zero on the indicated arbitrary/diagonal
input space, then, after possibly interchanging
$X,Y$, its restriction to
\[
 X=\sum_{t\ne1}x_tE_{1t},\qquad Y=0\oplus W,
 \qquad W\in\mathcal H_{n-1},
\]
is nonzero for every $n\geq3$.
\end{lemma}
\begin{proof}
Rotate each trace word to start with $X$ and group by its cyclic order
$\sigma$ of the $k$ arbitrary letters. Allocating the diagonal letters among
the $k$ gap vertices gives a polynomial $P_\sigma$, separately linear in
the coordinate set of each diagonal letter. Some $P_\sigma$ is nonzero:
otherwise every matrix-unit evaluation, which identifies some gap vertices
of one such cyclic walk, would vanish.

Number the free edges in order by $0,\ldots,k-1$, with $X$ edge zero and
$Y$ edge $y$. For a partition $a=(a_0,\ldots,a_{k-1})$ with
$a_i\in\{0,1,2\}$, give edge $i$ the matrix unit
$E_{a_i,a_{i+1}}$, cyclically. We use partitions for which $X,Y$ are
nonloops, one of their tails is avoided by both endpoints of the other,
and the only directed labeled Euler circuit beginning at edge zero is
$(0,1,\ldots,k-1)$. The tail-avoidance condition gives precisely one of the
required row/lower-block orientations. Euler uniqueness isolates
$P_\sigma$, with its gap coordinates identified according to $a$.

For $k=3$, use $012$. The following lists suffice for the other values:
\[
\begin{array}{c|c|l}
k&y&\text{vertex partitions}\\\hline
4&1&0120,\ 0121,\ 0122\\
4&2&0112,\ 0120,\ 0121\\
4&3&0102,\ 0112,\ 0122\\\hline
5&1&01210,\ 01220,\ 01221\\
5&2&01120,\ 01122,\ 01210\\
5&3&01120,\ 01220,\ 01221\\
5&4&01022,\ 01102,\ 01122\\\hline
6&1&012210\\
6&2&011220\\
6&3&012210\\
6&4&011220\\
6&5&011022
\end{array}
\]
Each graph is a directed triangle with loops, or two directed two-cycles
sharing a vertex, with the displayed loops. Its circuit is unique: a loop
must be traversed before the last departure from its vertex; at a shared
vertex, taking the edge which closes the current outer cycle before its
other excursion would leave unused edges unreachable. This also verifies
the listed edge order directly. Inspection of the two designated edges
gives the required tail-avoidance orientation in each case.

We show that these restrictions detect every coefficient.
For $k=3$, no gap vertices are identified. For $k=4$, the three single-pair
identifications are respectively the edges of the trees
\[
 \{03,13,23\},\qquad \{12,03,13\},\qquad \{02,12,23\}
\]
on the four gap vertices. In each diagonal-variable set, the three tree
edge differences are linearly independent. The kernel of restriction along
an edge $e$ is the ideal generated by that edge difference in each of the
$j$ diagonal-variable sets. After an invertible linear change to tree
coordinates, the three edge ideals use disjoint sets of variables.
Their intersection is their product, which has no nonzero term of total
degree below three. But $P_\sigma$ has total degree $j\leq2$.
It cannot vanish under all three restrictions.

For $k=5$, the only nonconstant possibility is
$P_\sigma=\sum_{i=0}^4c_i d_i$. The following five available class sums,
for the four successive positions of $Y$, have determinants
$1,1,-1,-1$ in the coefficients $c_0,\ldots,c_4$:
\[
\begin{array}{c|lllll}
y&\multicolumn{5}{c}{\text{class sums}}\\\hline
1&c_0+c_4&c_1+c_3&c_2&c_1&c_0\\
2&c_0+c_4&c_1+c_2&c_3&c_0&c_1+c_3\\
3&c_0+c_4&c_1+c_2&c_3&c_1&c_0\\
4&c_0+c_2&c_1&c_3+c_4&c_0+c_3&c_1+c_2
\end{array}
\]
Thus simultaneous vanishing forces every $c_i$ to be zero. For $k=6$,
$P_\sigma$ is constant and any listed graph preserves it. Constants in the
smaller cases are preserved as well.

This argument uses at most three vertices. In size $n>3$, use the same
matrix units on three vertices, with zero arbitrary inputs outside that
corner. Every word contains arbitrary edges, so other vertices contribute
nothing. Thus the very same trace-coefficient detection works in every
$n\geq3$. This is a direct evaluation of the trace expression in size $n$,
not an inference from an $M_3$ image theorem.
\end{proof}

\paragraph{Restriction matrices.}
The restrictions in the preceding proof can also be written as matrices.
Index the coefficients of
$P_\sigma$ by gap assignments $(t_1,\ldots,t_j)\in\{0,\ldots,k-1\}^j$.
For every listed partition $a$ and output monomial
$v\in\{0,1,2\}^j$, the restriction matrix entry is
\[
 R_{(a,v),(t_1,\ldots,t_j)}
 =\prod_{\ell=1}^j{\bf1}_{a_{t_\ell}=v_\ell}.
\]
It has column rank $k^j$. At maximal $j$, actual square-minor determinants
are $1,1$ for $(k,j)=(3,3)$, $1,-1,1$ for $(4,2)$,
$1,1,-1,-1$ for $(5,1)$, and five copies of $1$ for $(6,0)$.
The thirty cases, including smaller $j$, comprise eight, nine, eight and
five cases for $k=3,4,5,6$. These integer minors express the independence of the class sums and
the unique labeled Euler orders used in the proof.
The passage to arbitrary $n$ is the explicit three-vertex construction in
the proof, and the passage from the detector to a full image uses the
separate controls and trace lift below.

\subsection{The two-free-slot trace-zero charts}

Let $q$ be a nonzero proper trace-zero unit restriction of $f$, of degree
$d\leq5$. If all one-edge coefficients of $q$ vanish, then
$q\in\operatorname{Id}(\operatorname{UT}_2)$. It is not an identity of
$\operatorname{UT}_3$, by the degree bound, so it has a nonzero two-step
symbol. Choose two original surviving slots $X,Y$ with directional
coefficient $C\ne0$, and denote the opposite coefficient by $E$.
Freeze all other surviving inputs at independent diagonal matrices and
retain the deleted original inputs at $I$. The resulting actual chart
ignores the diagonal parts of $X,Y$. Indeed a term involving only one
arbitrary off-diagonal edge is an upper-triangular two-vertex evaluation
and vanishes by the $\operatorname{UT}_2$ identity. For distinct vertices,
its exact off-diagonal formula is
\begin{equation}\label{np:two-path}
 F(X,Y)_{rt}=\sum_{s\ne r,t}
 \bigl(a_{rst}X_{rs}Y_{st}+b_{rst}Y_{rs}X_{st}\bigr).
\end{equation}
Every $a_{rst}$ is a relabeling of the same nonzero polynomial $C$ in the
remaining diagonal entries; the $b_{rst}$ are relabelings of $E$.
Because $q$ is trace zero, the closed contribution of $X_{rs}Y_{sr}$ is
\begin{equation}\label{np:closed-pair}
 k_{rs}(E_{rr}-E_{ss}).
\end{equation}
This follows by taking the trace of that single matrix-unit evaluation.
It holds in every degree: no even-degree sign convention is imposed.
Either all $k_{rs}$ vanish polynomially, or all are nonzero relabelings.
A finite product in the common diagonal-background polynomial ring shows
that all nonzero path coefficients can be made nonzero simultaneously at
one actual background. If $E=0$, trace zero forces all $k_{rs}=0$.

\begin{lemma}\label{np:weighted-hollow}
Let $B$ have size $m\geq2$, with all displayed coefficients nonzero.
For hollow $W,H$ and vectors $x,z$ on $B$, put
\[
 T_W(H)_{rt}=\sum_{s\ne r,t}
 (a_{rst}H_{rs}W_{st}+b_{rst}W_{rs}H_{st}),\qquad
 R_x(z)_{rt}=c_{rt}z_rx_t\quad(r\ne t).
\]
Generically in $(W,x)$, $(H,z)\mapsto T_W(H)+R_x(z)$ is onto
$\mathcal H_m$.
\end{lemma}
\begin{proof}
For $m=2$, $R_x$ alone is onto if both entries of $x$ are nonzero.
For induction write $B=B_0\cup\{v\}$ and specialize $W=W_0\oplus0$.
The old outputs are the smaller map. The new row is controlled by
$H_{vs}$ through the weighted hollow matrix with entries
$a_{vst}W_{st}$, and the new column by $H_{sv}$ through the matrix with
entries $b_{rsv}W_{rs}$. Each determinant is nonzero: a derangement exists
on $B_0$, and different permutations give different monomials in the
independent entries of $W_0$. Their opens meet the old surjectivity open
in the same irreducible space. Prescribe old outputs first using old $H,z$,
then correct the new row and column independently by these cross $H$
entries. Such corrections do not change old outputs. This gives one
surjective specialization; a nonzero maximal minor gives the asserted open
for unrestricted $W$.
\end{proof}

\begin{lemma}\label{np:bidirectional-control}
Suppose both $C$ and $E$ are nonzero in \eqref{np:two-path}, with the
trace-zero closed terms \eqref{np:closed-pair}. There is a nonempty open
of actual row seeds
\[
 X=\sum_{t\in B}x_tE_{1t},\qquad Y=0\oplus W,
 \qquad B=\{2,\ldots,n\},\quad W\in\mathcal H_{n-1},
\]
at which $N=F(X,Y)$ has every first-row off-diagonal entry nonzero, and
the two original slot spaces together with simultaneous conjugation
map onto $\mathfrak{sl}_n$. The assertion holds in either orientation
of the two selected slots.
\end{lemma}
\begin{proof}
The value is a single hollow row:
\[
 N_{1t}=\sum_{s\in B\setminus\{t\}}a_{1st}x_sW_{st}.
\]
The matrix taking $x$ to this row is generically invertible by the
derangement argument. The first-row and first-column variations of $X$
likewise give all first-row and first-column outputs on a common nonempty
open; the latter matrix has entries $b_{rs1}W_{rs}$.

If every $k_{rs}=0$, lower-block variations $H$ of $X$ and first-column
variations $z_r=\delta Y_{r1}$ give the hollow lower block
\[
 T_W(H)_{rt}+b_{r1t}z_rx_t.
\]
Lemma~\ref{np:weighted-hollow} makes this onto. These controls do not
create first-row or first-column output. Thus the two slots give all
hollow directions. The conjugation directions $[E_{t1},N]$ have diagonal
parts $N_{1t}(E_{tt}-E_{11})$, supplying the missing traceless diagonals.

Now suppose the $k_{rs}$ are nonzero. Work modulo the already controlled
first row and column. The target consists of trace-zero diagonals and
hollow lower-block entries. The controls are lower hollow $H$, first-column
$z$, and the conjugation directions $E_{r1}$. Start with $n=3$, writing
\[
\begin{gathered}
 X=xE_{12}+yE_{13},\qquad W=uE_{23}+vE_{32},\\
 N=pE_{12}+q_0E_{13},\quad p=a_{132}yv,\quad q_0=a_{123}xu.
\end{gathered}
\]
The lower $H$ controls give the line $K(E_{22}-E_{33})$.
Modulo this line, $z_2$ and the $E_{21}$ conjugation direction have
coordinates on $(11,23)$ respectively
\[
 (k_{12}x,b_{213}y),\qquad(-p,q_0).
\]
Their determinant is
\[
 k_{12}a_{123}x^2u+a_{132}b_{213}y^2v\ne0
\]
as a polynomial, since the monomials are distinct and both coefficients
are nonzero. The $z_3$ direction then supplies coordinate $32$ through
$b_{312}x\ne0$, its other coordinates being removable by the preceding
controls. This proves the reduced surjectivity in size three.

For induction add a lower vertex $v$ and specialize $W=W_0\oplus0$.
The old controls supply the old reduced target. Cross $H$ entries give
the new hollow row and column through the two invertible weighted
hollow matrices from the preceding induction; they change neither old
outputs nor diagonals. The control $z_v$ contributes
$k_{1v}x_v(E_{11}-E_{vv})$, nonzero modulo the old diagonal space.
Absorb its remaining old trace-zero diagonal part with old controls and
its hollow part with cross controls. This adds exactly the required
new diagonal direction. The reduced map is therefore onto at one
specialization and on a nonempty open for unrestricted $W$.

Finally intersect this open with the first-row/column determinant opens
and with the open where all entries of $N$ in its row are nonzero. All
are nonempty opens in the same irreducible parameter space. Since both
directional coefficients are nonzero, the argument is unchanged on
interchanging the original slots.
\end{proof}

\subsection{The original-input trace lift}

\begin{proposition}\label{np:unit-trace-lifting}
Let $f$ be an ordinary multilinear traceful sextic on $M_n$, $n\geq3$.
Suppose it has a nonzero proper trace-zero unit restriction $q$ of degree
$2\leq d\leq5$. Then $\operatorname{Val}_n(f)=M_n$.
\end{proposition}
\begin{proof}
Every unit slot below remains an original input, and all its tangent and
higher-jet directions are retained.

\paragraph{A nonzero one-edge coefficient.}
Properness gives the exact two-vertex formula
\[
 q(D_\ell+u_\ell E_{12})
 =\sum_s c_su_s\prod_{\ell\ne s}(d_{\ell1}-d_{\ell2})E_{12}.
\]
Indeed each passive diagonal variable enters linearly, and its unit
substitution kills the coefficient; hence its scalar-coordinate polynomial
is divisible by that variable's two-vertex difference. Suppose $c_s\ne0$.
Keep its original slot $X$ free, take every other surviving input equal
to a common regular diagonal $D$, and retain the deleted inputs at $I$.
The exact original $X$-slot is, up to a fixed harmless sign,
$c_s\operatorname{ad}_D^{d-1}$, an isomorphism on $\mathcal H_n$.
For $n=3$ this is an original full-slot minor of rank six, so
Theorem~\ref{thm:original-slot-rank-six} finishes the proof.

For $n\geq4$ write $h=\operatorname{tr}f=\operatorname{tr}(XG)$, with
$G$ multilinear of degree five in the other original inputs. Expand all
five of those inputs about their $D$ or $I$ base values as base $+tZ$.
The constant coefficient $G_0$ is zero, since $\operatorname{tr}q=0$
for every full $X$. The top coefficient is the original nonzero cyclic
gradient, so let $r\geq1$ be the least nonzero coefficient $G_r$.
It has an off-diagonal value for some regular diagonal $D$. Otherwise
$[D,G_r]=0$ for diagonal $D$, hence for every diagonalizable $D$ by
covariance and for every $D$ by density. This is a polynomial identity
of degree at most six, less than $2n$, and is therefore zero freely.
But the centralizer of $D$ is $K[D]$, whereas every component of $G_r$
has positive degree in the independent $Z$ variables. This forces
$G_r=0$, a contradiction. Components with different perturbed-slot
subsets can be separated by their $Z$ multidegrees.

Choose one actual regular $D$ and perturbation tuple for this
nonvanishing, and relabel so that $(G_r)_{b1}\ne0$ for some $b\ne1$.
Choose a hollow first-row $X$ avoiding the trace hyperplane
$\operatorname{tr}(XG_r)=0$ and the finitely many hyperplanes on which
one output row entry vanishes. Then $N=f(a)$ is a full nonzero hollow
row. The original $X$-slot gives all hollow controls, and conjugation
gives all traceless diagonal controls. The minimal-jet argument preceding
Lemma~\ref{np:diagonal-output} supplies exactly the tensor hypotheses of
Lemma~\ref{np:trace-lift}, proving full image.

\paragraph{No one-edge coefficient: a one-direction pair.}
Then $q\in\operatorname{Id}(\operatorname{UT}_2)$ but not
$\operatorname{Id}(\operatorname{UT}_3)$, so the two-step chart described
above exists. Suppose first that $C\ne0$ and $E=0$. All closed terms vanish
by trace zero. For fixed hollow $Y$, the original hollow $X$-slot acts
row by row through matrices
\[
 B_r=(a_{rst}Y_{st})_{s,t\ne r},\qquad (B_r)_{ss}=0.
\]
Each determinant is nonzero as a polynomial in $Y$: derangements exist
since $n-1\geq2$, and distinct permutations give distinct monomials.
The product of all these determinants is nonzero, so one actual $Y$
makes the slot an isomorphism of $\mathcal H_n$ onto itself. When $n=3$
this gives an original rank-six minor, and the rank-six theorem applies.

For $n\geq4$, again write $h=\operatorname{tr}(XG)$, now retaining $Y$
arbitrary and expanding the other four original slots, including the
unit slots, about their independent diagonal or unit backgrounds.
Let $r\geq1$ be the first nonzero coefficient $G_r$. Each component has
at least the two arbitrary letters $Y$ and one perturbed slot, and after
deleting fixed unit letters has total degree at most five.
Lemma~\ref{np:diagonal-output} implies that $G_r$ has a nonzero
off-diagonal value. This nonvanishing open intersects all the determinant
opens in the same irreducible $(D,Y,Z)$ space. Choose a row $X$ with
$\operatorname{tr}(XG_r)\ne0$ and every output row entry nonzero. The
original slot and orbit again give $\mathfrak{sl}_n$ controls. Minimality
kills all lower ambient trace jets, including those varying $Y$ or an
original unit input, and makes the first tensor annihilate the control
space. Lemma~\ref{np:trace-lift} applies.

\paragraph{A bidirectional pair.}
Finally suppose $C,E\ne0$. Use the row family from
Lemma~\ref{np:bidirectional-control}. On the full two-free-slot chart,
$h(X,Y;D,I)=\operatorname{tr}q=0$ for all full $X,Y$. Expand \emph{all four}
passive original inputs, including the unit inputs. Let $r\geq1$ be the
least nonzero trace coefficient $H_r$. It exists because the fourth
coefficient is the original trace with all passive slots arbitrary.
Take a nonzero perturbed-slot component, and delete its unperturbed unit
letters. It has $k=r+2\geq3$ arbitrary letters, including $X,Y$, and
$j\leq6-k$ actual diagonal letters. Lemma~\ref{np:three-vertex-detector}
shows that $H_r$ is nonzero on one of the two row orientations.
Both orientations have the smooth-control open of
Lemma~\ref{np:bidirectional-control}. On that same irreducible parameter
family, intersect the nonzero trace coefficient, the control minor,
and the conditions that all output row entries are nonzero. This gives
one actual tuple $a$ satisfying every requirement simultaneously.

Let $W$ be the sum of the two active-slot tangent spaces and the orbit
space. Its image under $dg_a$ is $\mathfrak{sl}_n$. Minimality of $r$
gives every lower ambient trace derivative zero and a nonzero order-$r$
tensor annihilating both original active slots and every orbit tangent.
In particular this is a statement on all $6n^2$ source coordinates,
including the inputs whose base value was $I$. Apply
Lemma~\ref{np:trace-lift}. This exhausts the cases.
\end{proof}

\subsection{Completion of the nonproper classification}

\begin{theorem}\label{np:classification}
Let $f$ be a nonproper ordinary multilinear sextic over $K$.
For every $n\geq3$,
\[
 \operatorname{Val}_n(f)=
 \begin{cases}
 M_n,&\operatorname{tr}f\not\equiv0,\\
 \mathfrak{sl}_n,&\operatorname{tr}f\equiv0.
 \end{cases}
\]
\end{theorem}
\begin{proof}
Choose an inclusion-maximal set $S$ of original slots whose unit deletion
leaves a nonzero \emph{free} polynomial $q$. Nonproperness provides a
nonempty such set. If all six slots are deleted, the coefficient sum
$c$ is nonzero; setting all but one original input to $I$ gives $cX$,
so the image is full. Otherwise maximality makes $q$ proper of positive
degree at most five. Degree one is impossible, since a nonzero linear
polynomial has nonzero unit deletion. Thus $2\leq d\leq5$.
The minimum matrix-identity degree separately shows that this free
nonzero $q$ is an actual nonidentity of every $M_n$, $n\geq3$.

If $q$ is traceful, Lemma~\ref{np:padding}, applied only after the proper
sextic theorem, gives $\operatorname{Val}_n(q)=M_n$. Every such value
is an actual value of $f$ by the chosen unit substitution.
If $f$ is trace zero, then $q$ is trace zero, and the same lemma gives
\[
 \mathfrak{sl}_n=\operatorname{Val}_n(q)
 \subseteq\operatorname{Val}_n(f)\subseteq\mathfrak{sl}_n.
\]
These are inclusions of actual values, not spans. The only remaining
case is traceful $f$ with trace-zero $q$, exactly
Proposition~\ref{np:unit-trace-lifting}.
\end{proof}

\subsection{The ordinary sextic theorem and small sizes}
\begin{theorem}\label{thm:ordinary-sextic}
The degree-six classification in Theorem A holds for every $n\geq3$.
\end{theorem}
\begin{proof}
For proper polynomials this is Theorem~\ref{thm:proper-sextic-classification}.
Every nonproper polynomial is covered by Theorem~\ref{np:classification}.
Proposition~\ref{trace-test} identifies the trace condition with the cyclic
projection and specifies the identity exception in each size.
\end{proof}
\begin{lemma}\label{lem:product-padding}
Let $1\leq d\leq e$ and $f\in P_d$. Set
\[
 F(x_1,\ldots,x_e)
 =f(x_1,\ldots,x_{d-1},x_d x_{d+1}\cdots x_e).
\]
Then $F\in P_e$ and $\Val_n(F)=\Val_n(f)$ for every $n\geq1$.
Moreover, $F=0$ as a free polynomial if and only if $f=0$.
\end{lemma}
\begin{proof}
Every value of $F$ is a value of $f$, by multiplying its last $e-d+1$
inputs. Conversely set $x_{d+1},\ldots,x_e$ equal to the identity.
This gives every value of $f$ as one value of $F$. Expanding a word of
$f$ replaces its unique $x_d$ by the fixed ordered block
$x_d\cdots x_e$. Different words give different expanded words, so the
coefficient map is injective. This proves the final assertion.
\end{proof}

\begin{corollary}\label{cor:degrees-four-five}
Let $d\in\{4,5\}$ and $f\in P_d$. For every $n\geq3$,
\[
 \Val_n(f)=\begin{cases}
 \{0\},&f=0,\\
 \mathfrak{sl}_n(K),&f\ne0\text{ and }\pi f=0,\\
 M_n(K),&\pi f\ne0.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:product-padding} with $e=6$, after
Theorem~\ref{thm:ordinary-sextic}. If $f\ne0$, then $f$ is not an
identity on $M_n$, because $d<2n$. Equality of actual value sets
therefore makes $F$ a nonidentity too; in particular $F\notin Ks_6$
when $n=3$. Tracefulness is preserved by the same equality.
Proposition~\ref{trace-test} identifies it with the nonvanishing of the
cyclic class in each degree. Apply the ordinary sextic classification
to $F$ and transfer its value set back to $f$.
\end{proof}

\begin{corollary}\label{cor:small-sizes}
Let $d\in\{4,5,6\}$ and $f=\sum_{\sigma\in S_d}a_\sigma x_{\sigma(1)}\cdots x_{\sigma(d)}$.
For $n=1$ put $c=\sum_{\sigma\in S_d}a_\sigma$, the total word coefficient
of $f$. Its image is $\{0\}$ when $c=0$ and is $K$ otherwise.
For $n=2$, the image is $\{0\}$ for an identity, $KI_2$ for a nonidentity
central polynomial, $\slm_2$ for a noncentral trace-zero polynomial, and
$M_2$ for a noncentral traceful polynomial.
\end{corollary}
\begin{proof}
The size-one evaluation is $c x_1\cdots x_d$. The size-two assertions
are the published ordinary multilinear image theorem of
Kanel-Belov, Malev and Rowen~\cite[Theorem 2]{KMR}, whose field hypotheses
are satisfied here. Its alternatives are distinguished by the actual
identity, centrality and trace conditions. The free cyclic projection
alone cannot replace those conditions on $M_2$: for example,
$s_4(x_1,x_2,x_3,x_4)x_5x_6$ is an identity of $M_2$ although its cyclic
class is nonzero. In degree four the equivalence
$\tr f\equiv0\Longleftrightarrow\pi f=0$ still holds on $M_2$:
in Proposition~\ref{prop:trace-all-degrees}, $h_f$ has degree three,
below the identity bound four. This does not decide identity or
centrality. In degrees five and six even the trace equivalence fails;
$x_5s_4$ gives the corresponding degree-five example.
\end{proof}

\section{Further lifting results}\label{sec:short-tools}
In this section, we give several lifting results applicable in arbitrary
degree. We use the notation of Section~\ref{sec:preliminaries}. These
results are independent of the proof of
Theorem~\ref{thm:proper-sextic-classification}.

\subsection{Root-space lifting and cyclic compatibility}\label{sec:general-lifting}
\begin{proposition}
Let $\Phi(D,A,Z)$ be a word polynomial linear in $A$. For diagonal
$D,C$, write $\Phi(D,E_{ij},C)=m(d_i,d_j;c_i,c_j)E_{ij}$, $i\ne j$.
If $m$ is a nonzero polynomial, then some nonempty open set of
regular diagonal pairs makes this map an automorphism of $\mathcal H_n$.
\end{proposition}
\begin{proof}
The product of the finitely many multipliers and the eigenvalue
differences is a nonzero polynomial in the diagonal coordinates.
Its nonvanishing gives the assertion. This only controls root-space
coordinates; diagonal equations must be solved separately.
\end{proof}
\begin{proposition}
\label{prop:cycle-monodromy}
Let $r\ge2$, with indices modulo $r$, and let
$(Lz)_i=\alpha_i z_i+\beta_i z_{i-1}$, where all
$\alpha_i,\beta_i$ are nonzero.  Put
$h=\prod_i(-\beta_i/\alpha_i)$.
If $h\ne1$, then $L$ is invertible.  If $h=1$, then
$\rank L=r-1$, and $Lz=t$ is solvable exactly when
\[
 \sum_i\ell_i t_i=0,
 \qquad \ell_{i+1}=-\frac{\alpha_i}{\beta_{i+1}}\ell_i,
\]
where $\ell$ is any nonzero solution of this recurrence.
In the constant-coefficient case $L=pI+qS$, with
$(Sz)_i=z_{i-1}$, its eigenvalues are $p+q\omega$ for
$\omega^r=1$.  Thus it is invertible exactly when
$p^r\ne(-q)^r$, including cases in which one coefficient is zero.
\end{proposition}

\begin{proof}
The homogeneous equations give
$z_i=(-\beta_i/\alpha_i)z_{i-1}$.  Going once around the cycle
gives $z_0=hz_0$.  If $h\ne1$, the kernel is zero.  If $h=1$,
one nonzero initial coordinate determines a nonzero kernel vector,
so the kernel is one-dimensional.  The equations for the left
kernel are $\ell_i\alpha_i+\ell_{i+1}\beta_{i+1}=0$.
They likewise have a one-dimensional solution space, and
orthogonality to this space is necessary and sufficient for
membership in $\im L$.
Finally, $S$ has the $r$ distinct $r$th roots of unity as eigenvalues
in characteristic zero.  Alternatively, the identity
\[
 (pI+qS)\sum_{k=0}^{r-1}p^{r-1-k}(-q)^k S^k
       =(p^r-(-q)^r)I
\]
gives its inverse whenever the scalar is nonzero.
\end{proof}
\begin{lemma}
\label{lem:adjoint-transversality}
Let $F:M_n(K)^r\to M_n(K)$ be a polynomial map equivariant for
simultaneous conjugation, and put $T=F(a)$. With orthogonal complements
taken for the trace pairing, one has
\[
 [M_n,T]\subseteq\im dF_a,\qquad
 dF_a\text{ is surjective}\ \Longleftrightarrow\
 Z(T)\cap(\im dF_a)^\perp=0.
\]
If $T$ is regular, meaning its minimal polynomial has degree $n$, then
surjectivity is equivalent to the existence of tangent vectors
$v_1,\ldots,v_n$ such that
\[
 \det\bigl(\tr(T^{i-1}dF_a(v_j))\bigr)_{1\le i,j\le n}\ne0.
\]
No semisimplicity assumption on $T$ is required. Surjectivity implies
that the image of $F$ contains a Zariski-open neighborhood of $T$.
\end{lemma}
\begin{proof}
Differentiating conjugation equivariance gives
\[
 dF_a([X,a_1],\ldots,[X,a_r])=[X,T].
\]
Moreover, $\tr(Y[X,T])=\tr((TY-YT)X)$, so nondegeneracy of trace
gives $[M_n,T]^\perp=Z(T)$. If $W=\im dF_a$, then
$W^\perp\subseteq Z(T)$, and the first criterion follows.

For regular $T$, choose a cyclic vector $v$. Every commuting matrix is
determined by its value on $v$, which is uniquely $p(T)v$ with
$\deg p<n$. Thus $Z(T)=K[T]$. Trace induces a perfect pairing
between $M_n/[M_n,T]$ and $Z(T)$. The functionals
$[Y]\mapsto\tr(T^{i-1}Y)$ therefore identify that quotient with $K^n$.
Since $W$ already contains $[M_n,T]$, its image in the quotient is full
exactly when the displayed determinant is nonzero for some directions.
Finally a surjective differential between these affine spaces makes
$F$ smooth near $a$ by the Jacobian criterion; openness of smooth
morphisms gives the asserted neighborhood \cite[Tags 00T6, 00T7 and 056G]{Stacks}.
\end{proof}

For a regular nonsemisimple $T$ the argument uses the quotient pairing,
not the generally false direct-sum identity
$M_n=[M_n,T]\oplus K[T]$. In particular it applies to a regular
nilpotent matrix.

\begin{remark}
The existence of an open subset of values does not prove
$F(M_n(K)^r)=M_n(K)$.  Scalar matrices and exceptional Jordan classes
still require exact constructions.  Even containment of all traceless
matrices would not settle a traceful image, for which every traceful
target must also be attained.  The criterion alone therefore does not establish a full-image theorem.
\end{remark}

\subsection{Cycle supports in arbitrary degree}\label{sec:general-cycle}
For $q\ge0$, let
\[
 \Phi(D,A,Z)=\sum_{a+b+c=q}
 (r_{abc}D^aAD^bZD^c+s_{abc}D^aZD^bAD^c),
\]
and put $R(x,y,z)=\sum r_{abc}x^ay^bz^c$ and
$S(x,y,z)=\sum s_{abc}x^ay^bz^c$.
\begin{lemma}\label{lem:generalcycle}
Let $D=\diag(d_1,\ldots,d_n)$, let $\sigma\in S_n$, and choose
$a_i\in K^\times$ for $1\le i\le n$. Put
$A=\sum_{i=1}^n a_iE_{i,\sigma(i)},y_{ij}=a_iZ_{\sigma(i),j},
\tau(i,j)=(\sigma(i),\sigma(j))$.
For every \(i,j\), $\Phi(D,A,Z)_{ij}
=\alpha_{ij}y_{ij}+\beta_{ij}y_{\tau^{-1}(i,j)}$,
where $\alpha_{ij}=R(d_i,d_{\sigma(i)},d_j)$
and $\beta_{ij}
=\frac{a_{\sigma^{-1}(j)}}{a_{\sigma^{-1}(i)}}
S(d_i,d_{\sigma^{-1}(j)},d_j)$.
On a \(\tau\)-orbit \(\mathcal O\) the determinant is
\[
\Delta_{\mathcal O}
=\prod_{e\in\mathcal O}\alpha_e
+(-1)^{|\mathcal O|-1}\prod_{e\in\mathcal O}\beta_e.
\]
\end{lemma}

\begin{proof}
For an \(A\)-before-\(Z\) word, $(D^aAD^bZD^c)_{ij}
=d_i^ad_{\sigma(i)}^bd_j^cy_{ij}$.
For a \(Z\)-before-\(A\) word, $(D^aZD^bAD^c)_{ij}
=\frac{a_{\sigma^{-1}(j)}}{a_{\sigma^{-1}(i)}}
d_i^ad_{\sigma^{-1}(j)}^bd_j^c
y_{\tau^{-1}(i,j)}$.
Summing gives the entry formula.  Ordering the variables cyclically on
\(\mathcal O\) produces a cyclic bidiagonal matrix, whose determinant is the
displayed two-product expression.
\end{proof}
If every orbit determinant is nonzero, $Z\mapsto\Phi(D,A,Z)$ is
surjective onto $M_n(K)$, since $Z\mapsto(y_{ij})$ is an invertible
coordinate change. On an orbit of length at least two with nonzero
coefficients, Proposition~\ref{prop:cycle-monodromy} gives the exact
compatibility condition when the determinant vanishes. The determinant
formula itself also allows zero coefficients and singleton orbits; for
a singleton it reads $\alpha+\beta$.

\subsection{Scalar values and smooth unit-deletion lifting}
\begin{theorem}\label{thm:smooth-unit}
Let $f$ be multilinear and let $\mathcal I$ be a nonempty set of $r$
active slots. Assume that $f_J$ is identically traceless on $M_n(K)$
for every nonempty $J\subseteq\mathcal I$, where $f_J$ sets exactly
those slots equal to the identity. Put $g=f_{\mathcal I}$. Suppose an actual tuple
$Y^0$ for the remaining slots satisfies
\[
 g(Y^0)=N\ne0,\quad N^2=0,\quad\rank N=1,\quad
 \operatorname{im}(dg)_{Y^0}=\mathfrak{sl}_n(K),
\]
and the multilinear scalar function
$H(X_{\mathcal I})=\tr f(X_{\mathcal I},Y^0)$ is nonzero.
Then $f(M_n(K))=M_n(K)$.
\end{theorem}
\begin{proof}
Scalar targets follow from the scalar-value argument of Lemma~\ref{local}.
For a nonscalar target choose a similar representative
$T=\left(\begin{smallmatrix}a&b\\c&D\end{smallmatrix}\right)$ with $b\ne0$.
This is possible because a nonscalar transpose has a non-eigenvector.
For $S_t=\operatorname{diag}(t^{-1},I_{n-1})$ put
\[
 R(\epsilon)=\epsilon^r S_{\epsilon^r}T S_{\epsilon^r}^{-1}
 =\begin{pmatrix}\epsilon^ra&b\\\epsilon^{2r}c&\epsilon^rD\end{pmatrix}.
\]
The value at zero is a nonzero rank-one square-zero matrix. Conjugate
$Y^0$ so $g(Y^0)=R(0)$. The complete translated evaluation
\[
 F(\epsilon,X,Y)=f((I+\epsilon X_i)_{i\in\mathcal I},Y)
\]
satisfies $F(0,X,Y)=g(Y)$ and
$\tr F(\epsilon,X,Y)=\epsilon^r\tr f(X,Y)$: every other term has a
nonempty deletion inside $\mathcal I$. No mixed matrix term is discarded.

Fix all but one active input so that $H$ is a nonzero linear functional
in that input. Choose $X^0$ with $H(X^0)=\tr T$ and $d_XH\ne0$.
Writing $\pi_0(Z)=Z-\tr(Z)I_n/n$, consider
\[
 \pi_0(F(\epsilon,X,Y)-R(\epsilon))=0,\qquad
 \tr f(X,Y)=\tr T.
\]
At $(0,X^0,Y^0)$ their Jacobian in $X,Y$ has rank $n^2$: the first
equations have surjective $Y$-differential $dg$ and zero $X$-differential,
while the last equation has nonzero $X$-differential.
Choose a nonzero $n^2$-minor of this relative Jacobian. On its
nonvanishing locus the solution scheme is standard smooth over the
$\epsilon$-line. Its image is open and contains zero, hence contains
some $\epsilon\ne0$ \cite[Tags 00T6, 00T7 and 056G]{Stacks}.
Algebraic closedness supplies an actual $K$-point in this nonempty fibre.
The trace identity recovers the full equation $F=R(\epsilon)$.
Scale one input by $\epsilon^{-r}$ and conjugate all inputs to obtain $T$.
\end{proof}

\begin{corollary}\label{cor:one-active}
Let $g(Y)=f(I,Y)$ be identically traceless. If $g(Y^0)$ is nonzero
rank-one square-zero, $dg_{Y^0}$ is onto $\mathfrak{sl}_n$, and
$X\mapsto\tr f(X,Y^0)$ is nonzero, then $f$ is surjective on $M_n(K)$.
No conditions on the other unit deletions are needed.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:smooth-unit} with the singleton active set.
\end{proof}

\subsection{Kernel sections and compatibility}
\begin{lemma}\label{E:lem:local-section}
Let $M(t)$ be a matrix of rational functions regular at $t=0$, with
constant rank $r$ on a Zariski neighborhood of zero. Set
$k=\dim\ker M(0)$. If a constant linear map $N$ to $K^k$ restricts
to an isomorphism on $\ker M(0)$, then, after shrinking the neighborhood,
each $b\in K^k$ determines a unique rational section $x(t)$ satisfying
$M(t)x(t)=0$ and $Nx(t)=b$. It is regular at zero. The same assertion
applies to the left kernel by using $M(t)^T$.
\end{lemma}
\begin{proof}
Select $r$ independent rows of $M(0)$ and append the $k$ rows of $N$.
The resulting square matrix is invertible at zero: its kernel is
$\ker M(0)\cap\ker N=0$. Its inverse is regular wherever its determinant
is nonzero. Solve these selected equations with right side $(0,b)$.
The selected $r$ rows span the full row space wherever the rank remains
$r$, so the solution satisfies every row equation. This also proves
uniqueness. In particular, if $M(-t)$ is obtained by conjugating input
and output coordinates by involutions, and the normalization is fixed
by the input involution, uniqueness gives the corresponding parity of
$x(t)$.
\end{proof}

\section{Matrix-unit identities and parameter coverage}\label{sec:checks}
We collect the algebraic rules behind the finite-dimensional arguments.
Matrix-unit paths determine the coefficient and differential matrices;
polynomial common factors describe the exceptional parameters. The
extension to arbitrary matrix size is furnished by the block and band
arguments proved in the preceding sections.

\subsection{Word paths and differential coordinates}
\label{w6draft:finite-data}
For an associative word, matrix multiplication gives
\begin{equation}\label{eq:unit-path-rule}
 E_{i_1j_1}\cdots E_{i_rj_r}
 =\left(\prod_{s=1}^{r-1}\delta_{j_s,i_{s+1}}\right)E_{i_1j_r}.
\end{equation}
Thus an entry of a word evaluation is the sum of the weights of its
composable labeled paths. Its trace is obtained by retaining the closed
paths. These statements follow by induction from
$E_{ij}E_{kl}=\delta_{jk}E_{il}$.

For a polynomial map $G$ in $m$ matrix inputs, order its outputs and each
input in row-major order, and order the inputs as $X_0,\ldots,X_{m-1}$.
Define
\[
 J_G(X)_{in+j,\,\ell n^2+an+b}
 =[t]\,G(X_0,\ldots,X_\ell+tE_{a+1,b+1},\ldots,X_{m-1})_{i+1,j+1},
\]
where $0\le i,j,a,b<n$ and $0\le\ell<m$.
Here the matrix-unit subscripts are one based, whereas row and column
labels of $J_G$ are zero based. If the output is traceless, we delete
row $n^2-1$. The remaining coordinates identify $\mathfrak{sl}_n$
with $K^{n^2-1}$: the omitted diagonal entry is the negative sum of
the other diagonal entries.

Every column is determined by the product rules
\begin{equation}\label{eq:product-differential-rule}
 \dot{(UV)}=\dot U V+U\dot V,\qquad
 \dot{[U,V]}=[\dot U,V]+[U,\dot V].
\end{equation}
For example, for the four-parameter family one first forms
\[
\begin{gathered}
 \dot P=[\dot D,E]+[D,\dot E],\quad
 \dot Q=[\dot D,A]+[D,\dot A],\quad
 \dot R=[\dot E,B]+[E,\dot B],\\
 \dot S=[\dot D,B]+[D,\dot B],\quad
 \dot T=[\dot E,A]+[E,\dot A],\quad
 \dot Z=[\dot A,B]+[A,\dot B].
\end{gathered}
\]
One then differentiates the displayed expressions for $L,C$ and
$\mathcal T$ by \eqref{eq:product-differential-rule}. In particular,
\[
 d(aPL+bLP+C)=a(\dot P L+P\dot L)
             +b(\dot L P+L\dot P)+\dot C.
\]
Together with \eqref{eq:unit-path-rule}, this specifies every entry
of the matrices used below using additions and multiplications in
$\mathbb Q[x]$.

\begin{lemma}\label{lem:minor-parameter-coverage}
Let $J_1(x),\ldots,J_s(x)$ be polynomial matrices with $r$ rows.
Choose finitely many $r\times r$ minors among these matrices, and let
$g(x)$ be their greatest common divisor in $\mathbb Q[x]$.
At every $\xi\in K$ with $g(\xi)\ne0$, at least one $J_i(\xi)$ has
rank $r$. In particular, $g=1$ gives coverage of every parameter.
\end{lemma}
\begin{proof}
Write the chosen minors as $d_1,\ldots,d_t$. The Euclidean algorithm
gives polynomials $u_j\in\mathbb Q[x]$ with
$g=\sum_j u_jd_j$. If every selected minor vanished at $\xi$, then
$g(\xi)=0$. Conversely, every zero of $g$ is a common zero of all $d_j$,
since $g$ divides each $d_j$. These identities remain valid
in every characteristic-zero field. No restriction to rational
parameters is involved.
\end{proof}
\subsection{Boundary parameters for the three-coefficient family}
\label{sec:boundary-factors}
Let $F=aPL+bLP+C$. We use the size-four and size-five tuples
in Section~\ref{w6draft:four:w6draft:four-family}, without the two
size-five modifications unless they are explicitly mentioned.
Write $J_n(a,b)$ for the full Jacobian of $F$ at the indicated tuple.
The following identities give the boundary coverage used there.
All column labels are zero based. In each paragraph a common set
$C_*$ and the additional sets $U_1,\ldots,U_r$ are displayed.
Put $C_j=C_*\cup U_j$, in increasing order, and
\[
 d_j(x)=\det J_n(a(x),b(x))[:,C_j].
\]
The notation $p\doteq q$ means $p=cq$ for some
$c\in\mathbb Q^\times$. Such constants have no effect on a common
zero set. Thus the factorizations below retain exactly the information
needed for the rank assertion. They follow by substituting the tuples
in the product rule above and expanding the specified determinants.
Their common factors follow by the Euclidean algorithm in
$\mathbb Q[x]$.
\paragraph{Size 4: $(a,b)=(x,1)$.}
\[C_*=\{2,4,5,6,7,8,18,37,38,46,50,52,62\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{1,20,55\}\\
2&\{11,34,36\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (x - 1)(3 x - 2)(x + 2)^{2}(3 x + 1)^{2}\\
d_2&\doteq x(x + 2)(3 x + 2)(x^{3} - 2 x^{2} + x - 1)\\
\end{aligned}\]
The common factor is $x + 2$, up to a nonzero scalar.
\paragraph{Size 4: $(a,b)=(x,1 - x)$.}
\[C_*=\{1,2,5,6,7,8,37,38,46,50,52,55,62\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{4,18,20\}\\
2&\{11,20,36\}\\
3&\{4,11,34\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (x - 1)(2 x - 1)(2 x + 1)(4 x + 1)\\
d_2&\doteq x(2 x - 1)(2 x + 1)\\
d_3&\doteq (x - 1)x(8 x^{3} - 20 x^{2} + 9 x - 3)\\
\end{aligned}\]
The common factor is $1$, up to a nonzero scalar.
\paragraph{Size 4: $(a,b)=(x,3 x - 1)$.}
\[C_*=\{1,2,4,5,6,7,37,38,46,50,52,62\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{11,20,34,36\}\\
2&\{8,11,34,55\}\\
3&\{8,18,34,36\}\\
4&\{8,11,36,39\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (2 x - 1)(3 x - 2)x^{2}(12 x^{2} + 6 x - 1)\\
d_2&\doteq (3 x - 2)(x - 1)^{2}x^{2}(12 x^{2} + 6 x - 1)\\
d_3&\doteq (x - 1)x(2 x - 1)(12 x^{2} + 6 x - 1)\\
d_4&\doteq (x - 1)x(2 x - 1)(3 x - 2)(6 x - 1)(84 x - 25)\\
\end{aligned}\]
The common factor is $x$, up to a nonzero scalar.
\paragraph{Size 4: $(a,b)=(x,- 3 x)$.}
\[C_*=\{4,5,6,7,8,11,37,38,46,50,52,62\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{1,20,36,45\}\\
2&\{1,2,34,55\}\\
3&\{2,18,34,36\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (2 x - 1)(2 x + 1)(3 x + 1)(6 x - 1)(9 x + 2)\\
d_2&\doteq (x - 1)(3 x + 1)(22 x - 7)x^{2}(2 x - 1)^{2}\\
d_3&\doteq (2 x - 1)(2 x + 1)(3 x + 2)(22 x - 7)x^{2}\\
\end{aligned}\]
The common factor is $\frac{2 x - 1}{2}$, up to a nonzero scalar.
\paragraph{Size 5: $(a,b)=(x,0)$.}
\[C_*=\{1,6,7,8,9,10,14,15,55,56,57,62,\,
 63,66,67,72,77,78,80,92,97\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{5,30,71,83\}\\
2&\{2,30,79,83\}\\
3&\{2,5,52,79\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (x - 2)(x - 1)(x + 1)(x + 3)(x + 4)(3 x - 1)(4 x + 1)\\
d_2&\doteq (x - 2)x(x + 1)(3 x - 1)(4 x + 1)(2 x^{2} + 11 x + 16)\\
d_3&\doteq (x - 2)(x - 1)(x + 1)(x + 3)x^{2}(2 x^{2} - 3 x - 1)\\
\end{aligned}\]
The common factor is $(x - 2) (x + 1)$, up to a nonzero scalar.
\paragraph{Size 5: $(a,b)=(x,- 4 x)$.}
\[C_*=\{1,5,6,7,8,9,10,14,15,56,57,62,\,
 67,72,77,78,80,83,92,97\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{30,55,63,66,71\}\\
2&\{2,52,58,66,79\}\\
3&\{2,52,55,58,79\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (x - 2)(x + 4)(3 x - 1)(3 x + 1)(6 x + 1)(7 x - 1)(11 x + 3)\\
 &\qquad {}\cdot (16 x + 3)(4 x + 1)^{2}\\
d_2&\doteq (3 x - 1)(6 x + 1)(37 x - 13)(4 x + 1)^{2}x^{3}\\
 &\qquad {}\cdot (48 x^{3} + 55 x^{2} - 26 x - 7)\\
d_3&\doteq (3 x - 1)(3 x + 1)(37 x - 13)(4 x + 1)^{2}x^{3}\\
 &\qquad {}\cdot (2 x^{2} + 9 x + 2)\\
\end{aligned}\]
The common factor is $\frac{(3 x - 1) (4 x + 1)^{2}}{48}$, up to a nonzero scalar.
\paragraph{Size 5: $(a,b)=(x,1)$.}
\[C_*=\{1,2,5,6,7,8,9,10,15,27,56,57,\,
 58,62,66,67,72,77,78,79,80,92,97\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{30,83\}\\
2&\{52,55\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (x - 1)(x + 2)(3 x - 2)(4 x + 1)^{3}(4 x^{2} + 13 x - 4)\\
d_2&\doteq x(x + 2)(2 x + 1)(4 x + 1)^{2}(8 x^{3} - 12 x^{2} + 9 x - 8)\\
\end{aligned}\]
The common factor is $\frac{(x + 2) (4 x + 1)^{2}}{16}$, up to a nonzero scalar.
\paragraph{Size 5: $(a,b)=(x,\frac{2}{3})$.}
\[C_*=\{1,2,5,6,7,8,9,10,14,15,56,57,\,
 58,62,67,72,77,78,79,80,84,92,97\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{30,83\}\\
2&\{52,55\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (3 x + 5)(4 x + 1)(6 x + 1)(9 x - 5)\\
 &\qquad {}\cdot (702 x^{3} + 2115 x^{2} - 1449 x - 1294)\\
d_2&\doteq (3 x - 1)(3 x + 5)(6 x^{2} + 3 x + 2)\\
 &\qquad {}\cdot (108 x^{3} - 162 x^{2} + 33 x - 47)\\
\end{aligned}\]
The common factor is $\frac{3 x + 5}{3}$, up to a nonzero scalar.
\paragraph{Size 5: $(a,b)=(x,1 - x)$.}
\[C_*=\{1,2,6,7,8,9,10,15,56,57,62,67,\,
 72,77,78,79,80,92,97\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{5,27,30,58,66,83\}\\
2&\{14,30,55,63,66,83\}\\
3&\{5,14,52,58,66,83\}\\
4&\{5,14,30,58,83,84\}\\
5&\{5,14,30,58,66,84\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (2 x - 1)(3 x - 1)(3 x + 1)(4 x + 1)(5 x + 1)(x - 1)^{2}\\
 &\qquad {}\cdot (15 x^{2} + 47 x - 4)\\
d_2&\doteq (x - 2)x(2 x - 1)(3 x - 1)(3 x + 1)(4 x + 1)\\
 &\qquad {}\cdot (15 x^{2} + 47 x - 4)\\
d_3&\doteq x(3 x - 1)(4 x + 1)(x - 1)^{2}(15 x^{2} + 47 x - 4)\\
 &\qquad {}\cdot (10 x^{3} - 23 x^{2} + 13 x - 4)\\
d_4&\doteq x(2 x - 1)(3 x + 1)(4 x + 1)(x - 1)^{2}\\
 &\qquad {}\cdot (65 x^{2} + 189 x + 14)\\
d_5&\doteq x(2 x - 1)(3 x - 1)(3 x + 1)(x - 1)^{2}\\
 &\qquad {}\cdot (60 x^{3} + 179 x^{2} + 56 x + 7)\\
\end{aligned}\]
The common factor is $1$, up to a nonzero scalar.
\paragraph{Size 5: $(a,b)=(x,\frac{2 x}{5} + \frac{6}{5})$.}
\[C_*=\{1,2,5,6,7,8,9,10,15,56,57,62,\,
 67,72,78,79,80,92,97\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{14,30,55,58,66,84\}\\
2&\{14,30,55,63,66,83\}\\
3&\{27,30,55,58,66,83\}\\
4&\{14,30,55,58,77,83\}\\
5&\{14,30,58,66,77,83\}\\
6&\{14,52,55,58,66,83\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (x + 3)(3 x + 4)(7 x + 1)(7 x + 11)(11 x + 3)(13 x - 11)\\
 &\qquad {}\cdot (2 x + 1)^{3}\\
d_2&\doteq (2 x + 1)(3 x + 4)(4 x + 1)(7 x + 1)(7 x + 11)(11 x + 3)\\
 &\qquad {}\cdot (13 x - 11)(x - 2)^{2}\\
d_3&\doteq (x - 2)(x + 3)(3 x + 4)(4 x + 1)(7 x + 1)(7 x + 11)(9 x + 2)\\
 &\qquad {}\cdot (11 x + 3)(13 x - 11)\\
d_4&\doteq (x - 2)(x + 3)(2 x + 1)(4 x + 1)(5 x - 2)(7 x + 1)(7 x + 11)\\
 &\qquad {}\cdot (11 x + 3)(13 x - 11)\\
d_5&\doteq (x - 2)(x + 3)(2 x + 1)(3 x + 4)(4 x + 1)(7 x + 11)\\
 &\qquad {}\cdot (11 x + 3)(13 x - 11)(87 x^{2} + 82 x - 337)\\
d_6&\doteq (x - 2)(x + 3)(2 x + 1)(3 x + 4)(4 x + 1)(7 x + 1)(7 x + 11)\\
 &\qquad {}\cdot (592 x^{3} - 197 x^{2} + 334 x - 741)\\
\end{aligned}\]
The common factor is $\frac{7 x + 11}{7}$, up to a nonzero scalar.
\paragraph{Size 5: $(a,b)=(x,3 x - 1)$.}
\[C_*=\{1,2,5,6,7,8,9,15,56,57,62,67,\,
 72,77,78,79,80,92,97\}.\]
\[\begin{array}{c|l}
 j&U_j\\\hline
1&\{14,30,52,55,58,66\}\\
2&\{10,14,52,58,66,83\}\\
3&\{10,27,52,55,58,66\}\\
4&\{10,14,52,55,63,66\}\\
5&\{10,14,52,55,58,83\}\\
6&\{10,14,55,58,59,66\}\\
\end{array}\]
\[\begin{aligned}
d_1&\doteq (2 x - 1)(3 x - 2)(3 x - 1)(7 x - 1)(9 x - 5)(13 x - 11)\\
 &\qquad {}\cdot x^{2}(22 x^{2} - 5 x + 1)\\
d_2&\doteq (x - 1)x(3 x - 2)(3 x - 1)(4 x + 1)(9 x - 5)\\
 &\qquad {}\cdot (22 x^{2} - 5 x + 1)(53 x^{3} - 38 x^{2} - 67 x + 48)\\
d_3&\doteq (x - 1)x(x + 3)(2 x - 1)(3 x - 1)(7 x - 1)(9 x - 5)\\
 &\qquad {}\cdot (13 x - 11)(22 x^{2} - 5 x + 1)\\
d_4&\doteq (x - 2)(x - 1)x(2 x - 1)(3 x - 2)(7 x - 1)(9 x - 5)\\
 &\qquad {}\cdot (13 x - 11)(22 x^{2} - 5 x + 1)\\
d_5&\doteq (x - 1)x(2 x - 1)(3 x - 2)(3 x - 1)(4 x + 1)\\
 &\qquad {}\cdot (15 x^{2} + 31 x - 38)(22 x^{2} - 5 x + 1)\\
d_6&\doteq (x - 1)x(2 x - 1)(3 x - 2)(3 x - 1)(9 x - 5)(13 x - 11)\\
 &\qquad {}\cdot (152 x - 45)(7 x - 1)^{2}\\
\end{aligned}\]
The common factor is $x$, up to a nonzero scalar.

For size four, these common factors vanish only where $a+b+1=0$.
For size five, their zeros with $a+b+1\ne0$ are exactly
$(a,b)=(2,0)$ and $(-1/4,1)$. The replacement
$E'=J_5+E_{35}+E_{15}$ and the two nonzero determinants displayed
in Section~\ref{w6draft:four:w6draft:four-family} cover those points.
Together with the generic minors there, these identities cover every
parameter with $a+b+1\ne0$.
\subsection{The traceful and trace-zero pencils}\label{sec:two-normalized-pencils}
Let $\Gamma_n(x)=xPL+(1-x)LP$ and
$Z_n(x)=xPL-(x+1)LP+C$. The seeds for these pencils are those displayed
in Lemmas~\ref{w6draft:four:gamma-zero} and~\ref{w6draft:four:tracezero}, respectively.
For $\Gamma_n$ the seed index $\varepsilon=0,1$ selects the first or
second displayed seed of size $n$. For $Z_n$ use the unique seed of that
size. For a column list $I$ let $\Delta_I$ be the corresponding maximal
minor, retaining all output rows for $\Gamma_n$ and omitting the last
diagonal output coordinate for $Z_n$.
The notation $f\doteq g$ means $f=cg$ for some $c\in\mathbb Q^\times$.
Only these nonzero constant factors are suppressed below.
Every determinant is specified by the displayed inputs and columns,
so the product rule above determines it without auxiliary data.

\paragraph{The traceful pencil.}
The following two minors for each size are coprime. Put
\[
\begin{split}
 q_2(x)&=1176x^2-1709x+605,\\
 q_4(x)&=5066718429x^4-7630938514x^3\\
       &\qquad{}+2738274885x^2-52653960x+340216.
\end{split}
\]

\smallskip\noindent\textit{Size 3.}
\[
\begin{gathered}
\varepsilon=0,\qquad I_{G31}=\bigl(0,3,4,5,6,15,18,19,24\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{G31}}&\doteq x(2x+1)(5x-1)(7x-6)(7x-3)(5x-4)^{2}.
\end{split}
\]
\[
\begin{gathered}
\varepsilon=1,\qquad I_{G32}=\bigl(0,1,3,4,6,15,18,19,24\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{G32}}&\doteq (x-1)(3x-2)(3x+1)(6x-5)(9x-5)(9x-4)^{2}.
\end{split}
\]
\smallskip\noindent\textit{Size 4.}
\[
\begin{gathered}
\varepsilon=0,\qquad I_{G41}=\bigl(0,1,2,4,5,8,9,10,12,13,24,28,32,\\
\hfill 36,37,40\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{G41}}&\doteq (2x+1)(2x+3)(2x+5)(4x-3)(4x-1)(4x+1)(10x-9)(10x-1)\\
&\quad{}\cdot(14x-9)x^{3}q_2(x).
\end{split}
\]
\[
\begin{gathered}
\varepsilon=1,\qquad I_{G42}=\bigl(0,1,2,4,5,6,8,9,12,13,28,32,36,\\
\hfill 38,40,56\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{G42}}&\doteq (2x+19)(4x+19)(5x-4)(5x-1)(5x+2)(12x+7)(15x-14)\\
&\quad{}\cdot(15x-1)(17x-19)(17x+2)(47x-28)(x-1)^{2}.
\end{split}
\]
\smallskip\noindent\textit{Size 5.}
\[
\begin{gathered}
\varepsilon=0,\qquad I_{G51}=\bigl(0,1,2,3,4,7,9,10,12,14,28,29,50,\\
\hfill 51,52,53,54,55,56,57,58,59,60,61,79\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{G51}}&\doteq (2x-7)(2x-5)(2x-3)(2x+3)(2x+5)(4x-7)(4x-5)(4x+3)\\
&\quad{}\cdot(6x-7)(15x+1)(17x-16)(17x-9)(17x-1)(19x-16)\\
&\quad{}\cdot(21x-16)(23x-16)q_4(x).
\end{split}
\]
\[
\begin{gathered}
\varepsilon=1,\qquad I_{G52}=\bigl(0,1,2,3,4,7,9,10,11,12,28,29,50,\\
\hfill 51,52,53,54,55,56,57,58,59,60,61,79\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{G52}}&\doteq (5x-7)(12x-19)(12x+7)(17x-19)(18x-37)(18x+19)\\
&\quad{}\cdot(30x-37)(30x+7)(35x-37)(35x+2)(63x+2)(67x-65)\\
&\quad{}\cdot(67x-2)(72x-65)(84x-65)(102x-65)(134x-69)\\
&\quad{}\cdot(10797x-130)(x-1)^{2}.
\end{split}
\]
In each size the rational roots of the displayed linear factors in the
first minor are disjoint from those in the second. The only nonlinear
factors in the first minors are $q_2$ and $q_4$, and neither has a rational
root. Indeed the discriminant of $q_2$ is $74761$, strictly between
$273^2$ and $274^2$. Modulo $5$, $q_4$ becomes $-x^4+x^3+1$,
whose values at $0,1,2,3,4$ are respectively $1,1,3,2,4$.
Its leading coefficient is a unit modulo $5$, so a rational root would
have denominator prime to $5$ and would reduce to a root modulo $5$.
Thus the two minors have no common zero over $\overline{\mathbb Q}$.
B\'ezout's identity over $\mathbb Q[x]$ shows that they have no common
zero in any characteristic-zero field. This proves the required
surjectivity for every parameter, including the zero-output parameters.

\paragraph{The trace-zero pencil.}
For the same output coordinates, the following minors suffice:

\smallskip\noindent\textit{Size 3.}
\[
\begin{gathered}
I_{Z31}=\bigl(1,2,5,9,11,13,27,29\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{Z31}}&\doteq (x+1)(3x-1).
\end{split}
\]
\[
\begin{gathered}
I_{Z32}=\bigl(0,1,2,5,9,11,29,31\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{Z32}}&\doteq x(2x+3).
\end{split}
\]
\smallskip\noindent\textit{Size 4.}
\[
\begin{gathered}
I_{Z41}=\bigl(1,2,4,5,6,7,8,11,34,36,37,38,46,\\
\hfill 52,62\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{Z41}}&\doteq (x+2)(2x+1)(4x^{2}-x+1).
\end{split}
\]
\[
\begin{gathered}
I_{Z42}=\bigl(1,2,4,5,6,7,8,18,20,36,37,38,46,\\
\hfill 52,62\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{Z42}}&\doteq x(2x-1)(4x+3).
\end{split}
\]
\smallskip\noindent\textit{Size 5.}
\[
\begin{gathered}
I_{Z51}=\bigl(1,2,5,6,7,8,9,10,14,15,30,55,56,\\
\hfill 57,62,63,66,67,72,78,79,80,92,97\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{Z51}}&\doteq (x-2)x(3x+5)(x+2)^{2}(3x-1)^{2}.
\end{split}
\]
\[
\begin{gathered}
I_{Z52}=\bigl(1,2,5,6,7,8,9,10,15,27,30,55,56,\\
\hfill 57,58,62,66,67,77,78,79,80,92,97\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{Z52}}&\doteq (x-1)x(x+1)(3x+5)(5x+3)(3x-1)^{2}.
\end{split}
\]
\[
\begin{gathered}
I_{Z53}=\bigl(1,2,5,6,7,8,9,10,14,15,52,55,56,\\
\hfill 57,58,62,66,67,72,78,80,83,92,97\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{Z53}}&\doteq (x+1)(x+4)(3x+5)(4x+1)(x+2)^{2}(10x^{3}+3x^{2}-1).
\end{split}
\]
\[
\begin{gathered}
I_{Z54}=\bigl(1,2,5,6,7,8,9,10,14,15,30,55,56,\\
\hfill 57,58,62,67,72,77,78,79,80,92,97\bigr),
\end{gathered}
\]
\[
\begin{split}
\Delta_{I_{Z54}}&\doteq x(x+1)(x+2)(3x-1)^{2}(2x^{2}+3x+4).
\end{split}
\]
For size three, the roots of the two displayed minors are disjoint.
For size four, the second minor has roots $0,1/2,-3/4$, and the first
is nonzero at each of them. In size five the common roots of the first
two minors are exactly $0,1/3,-5/3$. The third minor is nonzero at
$0$ and $1/3$, and the fourth is nonzero at $-5/3$.
Consequently the displayed minors have no common zero in any
characteristic-zero field, again by B\'ezout's identity over
$\mathbb Q[x]$. These calculations prove all three trace-zero base
sizes. The block arguments in the text, rather than any further finite
calculation, supply every larger size.
\subsection{A kernel calculation for the size-four alternating map}
\label{sec:psi-four-kernel}
For $\Psi(D,E,A)=s_3(P,Q,R)$, where
$P=[D,E]$, $Q=[D,A]$ and $R=[E,A]$, the product rule gives
\begin{align*}
 d_D\Psi(X)&=s_3([X,E],Q,R)+s_3(P,[X,A],R),\\
 d_E\Psi(X)&=s_3([D,X],Q,R)+s_3(P,Q,[X,A]),\\
 d_A\Psi(X)&=s_3(P,[D,X],R)+s_3(P,Q,[E,X]).
\end{align*}
We prove surjectivity at the size-four tuple displayed in the proof of
Lemma~\ref{w6draft:four:delta-bases} by solving a homogeneous system.
Use the ordered Jacobian columns
\[
 (0,1,5,8,9,13,29,32,33,34,35,37,40,41,42,43)
\]
and let $v_0,\ldots,v_{15}$ be their coefficients in a linear relation.
Index output rows from zero in row-major order.  The displayed
product-rule identities and $E_{ab}E_{cd}=\delta_{bc}E_{ad}$ give the
following successive consequences of vanishing output:
\[
\begin{array}{c|l}
\text{output row(s)}&\text{equation after the preceding relations}\\\hline
9,13&-v_8-4v_{13}=0,\quad -v_8+v_{13}=0\\
12&v_{12}=-v_{14}\\
15&v_9=0\\
14&v_7=0\\
1&v_{11}=v_{14}\\
8&v_5=0\\
0&v_{10}=v_{15}\\
5&v_6=v_{14}\\
10&3v_{14}=0\\
2,11&v_1+2v_{15}=0,\quad v_1+v_{15}=0\\
3&v_4=0\\
4&v_3=0\\
7&2v_2=0\\
6&v_0=0
\end{array}
\]
The first pair gives $5v_{13}=0$, hence $v_8=v_{13}=0$.
The next eight rows give the displayed substitutions and then
$v_{14}=0$.  The pair of rows $2,11$ gives $v_1=v_{15}=0$.
All sixteen coefficients therefore vanish.  Thus the selected columns
are independent and $d\Psi$ is onto $M_4$.  This establishes exactly
the full-rank fact used in the proof, by integer equations alone.

For completeness the determinant value can be recovered from the same
elimination.  Order rows as
\[
(9,13,12,15,14,1,8,0,5,10,2,11,3,4,7,6)
\]
and order the sixteen coefficient positions as
\[
(8,13,12,9,7,11,5,10,6,14,1,15,4,3,2,0).
\]
The first block has determinant $-5$.  Eliminating it and each subsequent
pivot gives scalar pivots
\[
(-1,-1,1,-1,-1,1,-2,-3,1,1,-1,-1,2,1).
\]
Their product with $-5$ is $-60$.  Both the row permutation and the
column permutation are even, so the original minor is $-60$.

\paragraph{The normal cubic in size three.}
At the tuple $a$ and along the curve $a+tu+t^2v$ of
Lemma~\ref{w6draft:four:delta-three}, the normal functional is
$h(Y)=\Psi(Y)_{21}+\Psi(Y)_{23}$. The same multiplication rule gives
\[
 h(a+tu+t^2v)=t^3+\frac{31}{16}t^4-\frac{75}{16}t^5
                      +\frac{975}{256}t^6.
\]
In particular its first nonzero term is cubic. The differential has
rank eight, not nine. The eight tangent directions and the formal
correction in that lemma show that the cubic remains nonzero on the
smooth fiber of the other eight target coordinates. The ensuing
local-dimension and flatness argument, rather than a maximal-minor
assertion, gives the open neighborhood of actual size-three values.
\subsection{Collision kernels and cyclic coefficients}
The ranks used for $W_6$ are consequences of the module decomposition
and the cyclic-path description, rather than additional size tests.
There are fifteen pair partitions and six orders of each triple of
commutators. Their ninety products have disjoint supports of eight
associative words, so they are linearly independent. By
Proposition~\ref{w6draft:repetition:dominance}, the double-collision
kernel is
\[
 \mathcal K\simeq2S^{(2,1^4)}\oplus S^{(1^6)},\qquad
 \dim\mathcal K=2\cdot5+1=11.
\]
Consequently the stacked collision map has rank $90-11=79$.

For the cyclic projection, the thirty products modulo cyclic
permutation of their three factors form the vertices of the signed
incidence graph described in the proof of
Theorem~\ref{w6draft:W6-mixed}. Each cyclic word belongs to the two
vertices obtained from the two parities of adjacent pair cuts.
Connectedness leaves a one-dimensional kernel, generated by $s_6$.
The cyclic rank is therefore $30-1=29$.
Its irreducible constituents have shapes
$(3,3),(2,2,1,1),(3,1,1,1),(2,2,2)$, all of which dominate
$(2,2,1,1)$. Thus double collisions detect every nonzero cyclic class,
and the joint cyclic-collision kernel is exactly the cyclic kernel.
In particular $\pi\mathcal K=0$.

The residual alternants $A_s,B_s$ satisfy the two relations
$\sum_sA_s=\sum_sB_s=0$. Each orbit affords $S^{(2,1^4)}$;
the coefficients at $012345$ and $120345$, displayed in
Section~\ref{w6draft:sec:residual3}, distinguish the two copies.
Their joint span has dimension ten, and adjoining $s_6$ gives dimension
eleven. At the exceptional $3+3$ point, the six off-diagonal values
in (J) have nonzero coefficients, and its two diagonal values are
independent because
\[
 \det\begin{pmatrix}4&-2\\-3&4\end{pmatrix}=10\ne0.
\]
This proves the asserted rank eight directly.

The same path rule also explains the single-trace detector.
A diagonal letter contributes the coordinate of the vertex at which
it is inserted. Identifying vertices therefore replaces gap variables
by their class sums. For four gaps, the three tree-edge ideals have
product of degree at least three, whereas only two diagonal letters
are available. For five gaps the five displayed class sums have
nonzero determinant, and for six gaps there are no diagonal variables.
These are exactly the three cases proved in
Lemma~\ref{np:three-vertex-detector}. They concern polynomial
identities in all diagonal parameters; the use of a three-vertex corner
then works unchanged in every larger matrix algebra.
\subsection{Triangular path matrices for the standard direction}
\label{sec:s6-triangular-paths}
We give a finite matrix-unit proof of the three base cases used in
Section~\ref{w6draft:sec:s6all}.  It involves only triangular matrices
and one four-by-four determinant.

For an ordered set $I=\{i_1<\cdots<i_r\}\subseteq\{0,\ldots,5\}$,
write $S_I=s_r(Y_{i_1},\ldots,Y_{i_r})$ and $S_\varnothing=I_n$.
The following two identities determine every matrix entry needed below:
\begin{align}
 S_I&=\sum_{j=1}^r(-1)^{j-1}Y_{i_j}S_{I\setminus\{i_j\}},
 \label{eq:s6-subset-recursion}\\
 d_k s_6(X)&=\sum_{A\sqcup B=\{0,\ldots,5\}\setminus\{k\}}
 \epsilon(A,k,B)S_A X S_B.
 \label{eq:s6-path-derivative}
\end{align}
In the second sum both $A$ and $B$ are written increasingly, and
$\epsilon(A,k,B)$ is the sign of their concatenation $(A,k,B)$.
The first identity groups alternating words by their first letter;
the second groups them by the letters before and after the varied
letter.  Thus they follow directly from the definition of $s_6$.
For matrix units, they can equivalently be read from the path rule
\[
 E_{a_1b_1}\cdots E_{a_rb_r}
 =\left(\prod_{j=1}^{r-1}\delta_{b_j,a_{j+1}}\right)E_{a_1b_r}.
\]
These formulas give both the zero entries and the signs below.

Use precisely the three tuples $Y$ in
Section~\ref{w6draft:sec:s6all}.  The closed paths in the five lower
matrix units give
\[
 H_3=\operatorname{diag}(-2,-2,-1),\qquad
 H_4=\operatorname{diag}(2,1,1,1),\qquad H_5=I_5.
\]
For example, in the five-cycle case there is one cyclic traversal
starting at each vertex; all five cyclic rotations have positive sign.
In the four-cycle case the loop at vertex $1$ gives two traversals
starting there and one at each other vertex.  In the three-cycle case
the loops at vertices $1$ and $2$ give respectively two, two and one
traversals, all of negative sign.  Since $Y_0$ is a hub row, a nonzero
six-letter path must start with $Y_0$.  Consequently
\[
 s_6(Y)=\begin{pmatrix}0&\mathbf1^{\mathsf T}H_q\\0&0\end{pmatrix}.
\]

Let $J_n$ be the Jacobian at this tuple, with the last diagonal output
row deleted.  The row and column labels are those of
Section~\ref{w6draft:finite-data}.  In this subsection the full matrix
coordinates are numbered $0,\ldots,n-1$, with the hub at $0$.
In particular, a column label
$kn^2+an+b$ means the variation $E_{a+1,b+1}$ in slot $k$.
The following lists $R_n,C_n$ are ordered lists, not sets.  Applying
the path rule to $J_n[R_n,C_n]$ gives upper triangular matrices for
$n=4,5$:
\[
\begin{aligned}
R_4={}&(9,12,13,14,0,8,11,4,5,6,1,2,3,7,10),\\
C_4={}&(24,12,28,36,40,8,20,4,72,68,1,2,3,52,84),\\
\operatorname{diag}J_4[R_4,C_4]={}&
(2,1,1,2,-1,2,1,2,2,2,-2,-2,-1,2,2).
\end{aligned}
\]
\[
\begin{aligned}
R_5={}&(17,11,23,12,18,20,21,22,0,5,8,10,13,15,\\
 &\hspace{10mm}1,2,3,4,6,7,9,14,16,19),\\
C_5={}&(65,35,80,18,12,20,45,70,90,5,8,10,85,15,\\
 &\hspace{10mm}1,2,3,4,130,55,105,30,16,60),\\
\operatorname{diag}J_5[R_5,C_5]={}&
(-1,-1,-2,-1,1,-1,-1,-1,1,-2,-2,-1,-1,-1,\\
 &\hspace{10mm}2,1,1,1,-2,-2,-2,-1,2,-1).
\end{aligned}
\]
For $n=6$, take
\[
\begin{aligned}
R_6={}&(7,14,21,28,13,20,27,34,30,31,32,33,0,12,15,16,\\
 &\hspace{10mm}18,19,22,24,25,26,1,2,3,4,5,6,8,9,10,11,17,23,29),\\
C_6={}&(21,28,14,7,48,90,132,174,30,66,102,138,168,12,120,156,\\
 &\hspace{10mm}18,54,162,24,60,96,1,2,3,4,5,6,78,114,150,186,42,84,126).
\end{aligned}
\]
The matrix is block upper triangular.  Its first diagonal block is
\[
 B=\begin{pmatrix}
 1&-1&-1&0\\-1&1&0&1\\0&-1&1&-1\\1&0&-1&1
 \end{pmatrix},\qquad \det B=-1,
\]
and its other diagonal blocks are one by one, in order
\[
 \begin{gathered}(-1,-1,-1,-1,-1,-1,-1,-1,1,-1,-1,-1,-1,-1,-1,-1,\\
 -1,-1,1,1,1,1,1,-1,-1,-1,-1,-1,-1,-1,-1).\end{gathered}
\]
For clarity, the assertion of triangularity means that each derivative
in a column of $C_n$ has zero coordinates in all subsequent rows of
$R_n$, apart from the displayed first four-by-four block when $n=6$.
It follows by retaining only composable paths in
\eqref{eq:s6-path-derivative}; no row operation or division is involved.
The four-by-four determinant follows, for instance, by replacing
row two by row two plus row one and row four by row four minus row one,
then expanding in the first column.  The remaining three-by-three
matrix is
$\left(\begin{smallmatrix}0&-1&1\\-1&1&-1\\1&0&1\end{smallmatrix}\right)$,
whose determinant is $-1$.

The products of these diagonal blocks are respectively
$1024,-256,1$.  The signs of the row permutations are $+,-,-$,
and the signs of the column permutations relative to their increasing
orders are all $+$.  Hence the minors in increasing row and column
order are $1024,256,-1$.  In particular all three differentials have
rank $n^2-1$.  This proves the finite base cases; the compatible hub
argument in Section~\ref{w6draft:sec:s6all} proves every larger size.

\end{document}